\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks,hyperfootnotes=false,bookmarksnumbered=true,pdftitle={The Typical Number of Nash Equilibria in Gaussian Bimatrix Games at Correlation -9/20},pdfauthor={Tohid Atashbar}]{hyperref}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\newcommand{\paperversion}{1.1}
\newcommand{\paperdate}{18 December 2026}
\newcommand{\repourl}{https://github.com/tatashbar/typical-number-nash-equilibria-correlation-minus-9-20}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,#1}}
\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\renewcommand*{\l@section}[2]{\vskip4pt\@dottedtocline{1}{0pt}{2.15em}{#1}{#2}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\allowdisplaybreaks[1]
\newcommand{\contentsgroup}[1]{\par\addvspace{10pt}\noindent{\bfseries #1}\par\nobreak}
\newcommand{\groupmark}[1]{\addtocontents{toc}{\protect\contentsgroup{#1}}}
\title{The Typical Number of Nash Equilibria\\ in Gaussian Bimatrix Games\\ at Correlation $-9/20$}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version \paperversion, \paperdate}
\begin{document}
\maketitle
\begin{abstract}
We study the number $N_n(r)$ of pure and mixed Nash equilibria in
an $n$ by $n$ game with independent Gaussian payoff pairs of
within-cell correlation $r$. At $r_0=-9/20$ we prove, with computer
assistance, that the exponential growth rate in a game drawn from
its original distribution is the value $S$ of a stationary
solution: for every prescribed deterministic sequence $r_n\to r_0$,
\[
 \frac{\log N_n(r_n)}{n}\longrightarrow S
 \quad\text{almost surely},\qquad
 .1981269210<S<.1981269238 .
\]
At $r_0$ the support share of a uniformly chosen equilibrium in a
game drawn first converges in probability, on each side, to a limit
$p$ with $.33469910<p<.33469922$. The same exponent holds along every
sequence of support sizes whose fraction tends to $p$.
The lower bound verifies a strict information inequality for
couplings of two copies of the stationary law. For the upper bound
we keep a pair of competing conditional laws fixed and vary the
Gaussian observations used to test them. An affine observation
places every potential maximizer inside an ellipsoid. A uniform
inequality prevents contact with its moving boundary until the
observations reach a region of strict local comparison. This
argument allows unequal laws on the two sides. Compactness and
strict local bounds extend the identification to an open interval
about $r_0$, with no numerical width for this interval.
The proof uses computer-assisted results of our payoff-correlation
text, listed in Section~\ref{in10:var}, and finite interval and
integer computations whose arithmetic assumptions are stated with
them.
The text belongs to a series with our texts ``The Typical Number
of Nash Equilibria in Gaussian Bimatrix Games'' (version 1.5,
doi:10.5281/zenodo.25341317), ``Finite-Variance Universality for
the Typical Number of Nash Equilibria'' (version 1.3,
doi:10.5281/zenodo.25362771), ``Payoff Correlation and the Typical
Number of Nash Equilibria'' (version 1.4,
doi:10.5281/zenodo.25363143), ``Concentration of the Number of
Nash Equilibria in Gaussian Bimatrix Games Across the Full
Correlation Range'' (version 1.2, doi:10.5281/zenodo.25365353) and
``The Dimension Limit for the Number of Nash Equilibria in Gaussian Bimatrix Games''
(version 1.0, doi:10.5281/zenodo.25400153). The
paper has not yet been peer reviewed.
\end{abstract}

\clearpage
\tableofcontents
\medskip
\paragraph{Reading the proof.}
Theorem~\ref{in10:count} is the count result.
Theorem~\ref{cert:count} proves one tail by comparing two copies.
Theorem~\ref{in10:global} proves the other by bounding all admissible
conditional laws. Section~\ref{cl10:sec} connects these two conclusions.
Theorem~\ref{persist:thm} treats a neighborhood of the certified point.
The finite checks have different roles. The $6{,}993$ lower tests
bound vertices after a reduction of the coupling problem.
The $1{,}024$ upper tests cover a continuous family of ellipsoid
boundaries. The interval for $S$ accounts for numerical error in
evaluating a single integral. The two comparisons meet at that integral
before it is rounded.
\clearpage
\groupmark{I \quad Statement and inputs}
\section{The typical count and its support sizes}\label{in10:sec}

Let $X$ and $Y$ be independent $n\times n$ matrices of independent
standard normals. At each outcome give the row and column players
the corresponding entries of
\[
                    A=X,\qquad B=rX+\sqrt{1-r^2}\,Y .
\]
A pair of probability vectors $(\sigma_1,\sigma_2)$ is a Nash
equilibrium if every action used by player one maximizes
$A\sigma_2$ and every action used by player two maximizes
$B^\top\sigma_1$. Write $N_n(r)$ for the number of equilibria,
counting every pure and mixed pair once. Almost surely the two
supports have the same size and each support pair determines at
most one equilibrium. Indeed a rectangular support with more
row than column actions would require the column strategy to lie
in the kernel of a full column-rank matrix of payoff differences.
The reverse inequality is excluded by the other payoff matrix.
On equal supports the indifference equations and normalization
have a unique solution almost surely. There are finitely many
supports and the separate Gaussian marginals suffice.

Let $Z_{n,k}(r)$ be the count at common support size $k$.
Equilibrium existence \cite{nash} and the support bound give, almost surely,
\[
 1\le N_n(r)=\sum_{k=1}^n Z_{n,k}(r)
      \le\binom{2n}{n}\le4^n .
\]
We use natural logarithms with $\log 0=-\infty$ and set
\[
 L_n(r)=n^{-1}\log N_n(r),\quad a_n(r)=\mathbb E L_n(r),
 \quad r_0=-9/20 .
\]
Probabilities refer to a game drawn from its original distribution.
When an equilibrium is sampled we then choose uniformly from that
game. For a property with count $Z$, this gives probability
$\mathbb E(Z/N_n)$. Pooling the equilibria of many games instead
gives the ratio $\mathbb E Z/\mathbb E N_n$. An estimate of the
latter can be dominated by games with unusually large counts.

\begin{theorem}[Typical growth of the total and support counts, computer assisted]\label{in10:count}
Assume the inputs listed in Section~\ref{in10:var}, several of which are
computer-assisted results of \cite{payoff} (with the arithmetic hypotheses of
their certificates there), and the arithmetic hypotheses
stated in Sections~\ref{cert:real}, \ref{fi8:sec}, \ref{mom10:tab} and~\ref{it10:sec}.
Let $S,p$ be the stationary value and activity defined in
Section~\ref{in10:var} at $r_0$. Then
\[
 .1981269210<S<.1981269238,\qquad .33469910<p<.33469922 .
\]
For every prescribed deterministic sequence $r_n\to r_0$,
\[
   a_n(r_n)\longrightarrow S,\qquad
   L_n(r_n)\longrightarrow S
   \quad\text{almost surely and in every finite }L^a .
\]
For any deterministic $k_n/n\to p$ with integer $1\le k_n\le n$,
\[
           n^{-1}\log Z_{n,k_n}(r_n)\longrightarrow S
                  \qquad\text{almost surely}.
\]
At $r_0$, for any fixed tolerance the proportion of equilibria
whose support fraction differs from $p$, or either unit-direction tie
from $\nu/\sqrt{1+q}$ (with $\nu,q$ as in Section~\ref{in10:var}),
by that tolerance or more is exponentially
small with probability tending to one.
\end{theorem}

A unit-direction tie is the highest payoff against the opponent's
strategy after rescaling that strategy to Euclidean norm one.
The almost sure statements allow any coupling across dimensions.
The event of probability one may depend on the prescribed sequences.
Theorem~\ref{persist:thm} establishes identification in a neighborhood
of $r_0$, with no numerical claim about its length.

\subsection{Relation to previous results}
Berg and Weigt \cite{bw} studied how payoff correlation changes
the number and properties of equilibria using an average count.
Berg \cite{berg} treated the logarithm by the replica method, with a
replica-symmetric saddle point, and assumed self-averaging in
evaluating a determinant. These calculations give predictions for
payoffs and sizes of supports as well as counts, at every
correlation. A numerical evaluation of the replica-symmetric
saddle-point equations of \cite{berg} at $r_0$ agrees with $S$ and
$p$ to the digits computed, so Theorem~\ref{in10:count} confirms that
prediction at $r_0$; Berg prints no number at this correlation.
For zero-sum games Berg and Engel \cite{be} obtained the value and the
support fraction by replicas. The distinction between the two orders of
averaging is material here. McLennan and Berg \cite{mb} derived
the independent-game mean exponent, approximately $.281644$,
and the pooled support share, approximately $.315915$.
Rinott and Scarsini \cite{rs} studied dependence for pure
equilibria. The present count ranges over all mixed supports
as well.

For Gaussian payoffs our text \cite{gaussian} treats the
independent case, and our text \cite{univ} compares independent
payoffs from a general law of finite variance with the Gaussian case.
Our correlation text \cite{payoff} establishes
exponential growth and a strict separation from the mean exponent
for fixed $r>-1$. It identifies the typical rate near zero sum, at
each fixed correlation of an interval $(-1,-1+\epsilon_0)$ whose
length the proof does not give \cite[Theorem~2]{payoff}, and at $r_0$
its Part~XI gives partial comparison bounds, among them the upper
bound $.202618$ for $\limsup_n a_n(r_0)$ \cite[Corollary~113]{payoff};
the present text completes these comparisons at $r_0$. Its computer-assisted Theorem~82
continues a locally unique stationary solution, and its
computer-assisted Proposition~84 supplies local curvature
at three parameters including $r_0$. Those tests allow a distant
competitor. Our concentration text \cite{concentration}
controls fluctuations about $a_n$ for a prescribed sequence of
correlations. Identifying the limit of the means still requires
an argument across dimensions or a pair of matching bounds.
Our text \cite{dimension} proves conditions that any failure of
convergence of the means $a_n(r)$ must satisfy; it does not prove
convergence, and whether the limit exists at every correlation
remains open.

Here the two bounds have different origins. For the lower tail
we fix the candidate law and show that every nonzero system of
cross moments costs more information than it earns in the
two-copy comparison. For the upper tail we must bound an
optimization over an entire pair of conditional laws. We vary
the observations used to test a fixed competitor, starting with
linear Gaussian observations and ending with the stationary
functions. The intervening boundary estimate is what excludes
a competitor far from the stationary pair. No symmetry of a
maximizing pair is imposed.

\paragraph{Why this correlation.}
At $r_0$ the two-field covariance is nonsingular, the activity is
strictly between zero and one, and the earlier branch calculation
supplies a small root enclosure. The global tests below are evaluated
at this precise rational parameter. The two sides of the proof use
the same stationary solution. No inference from a fitted count, a
small-correlation expansion or a simulated support profile enters
the identification.
\section{The stationary law and the two count comparisons}\label{in10:var}

We state the inputs taken from our text \cite{payoff}; all statement
numbers refer to its version 1.2. Several of these inputs are computer
assisted there: Theorem~82, Propositions~84, 85, 109 and~110, Lemma~106,
Theorem~107 (through which the strict form of Proposition~108 is computer
assisted as well) and the extreme-overlap estimates of Section~50.1.
The six root intervals and the $78$ covariance intervals in
\path{code/local/r2_anchor.txt} are the first $85$ lines of the record
\path{results/dual/dual_intervals.txt} of \cite{payoff}, computed there with
GNU MPFR. Our results are conditional on those certificates and their
arithmetic hypotheses, in addition to the arithmetic hypotheses stated here.
A later version of that text applies the results proved here; we use
none of its conclusions about the typical rate at or near $r_0$.

\subsection{The stationary law on two rays}
In the fixed-parameter comparisons take $r=r_0$. For the
root coordinates $(s,t_*,\nu,\lambda,\chi,\eta)$ of the
computer-assisted \cite[Theorem~82]{payoff} put
\[
 q=s^2,\quad \mu=\lambda t_*^2,\quad
 \theta=r\chi,\quad L^2=\lambda+\theta^2,\quad
 p=\lambda(1+q-t_*^2)-\theta(\chi+2\eta).
\]
Let $z=(c,h)$ be centered Gaussian with variances $q,\mu$ and
covariance $r\eta$. A binary label $J$ and amplitude $v>0$
specify a strategy coordinate $x=Jv$ and score $y=\nu-(1-J)v$.
Thus a positive strategy attains the tie $\nu$. On the inactive
ray the score falls short of the tie by $v$. With counting measure
times Lebesgue measure the reference density is
\begin{equation}\label{in10:pi}
 \pi_{c,h}(J,v)=K(c,h)^{-1}p^{J/2}
         \exp(hx-\lambda x^2/2)\,\varphi(y-c-\theta x).
\end{equation}
Here $\varphi$ is the standard normal density and $K$ is the
normalizing integral. Write
\[
 m=\mathbb E_\pi x,\quad g=\mathbb E_\pi y,\quad
 \psi=g-c-\theta m,\quad S=2\mathbb E\log K(c,h).
\]
The subscript $\pi$ indicates conditioning on the fields.
The stationary branch input includes positive precisions,
nonsingular field covariance and the identities
\begin{align*}
 \mathbb E(m^2,m\psi,\psi^2,\psi)&=(q,\eta,\mu,0),&
 \mathbb E\mathbb E_\pi J&=p,\\
 \mathbb E\partial_{(c,h)}(m,\psi)&=
       \begin{pmatrix}\chi&1\\-\lambda&\chi\end{pmatrix},&
 \lambda(1+q)&=p+\mu+2\theta\eta+\theta\chi.
\end{align*}
The original six-coordinate enclosure is in \path{code/lower/anchor.txt}.
We use the covariance enclosures in \cite[Section~37]{payoff}, made in the
proof of the computer-assisted \cite[Proposition~84]{payoff},
and evaluate the exponent and activity in Proposition~\ref{cert:value}.
The root is specified without assuming uniqueness of remote solutions.

\subsection{Lower transfer and fluctuations}
For a fixed correlation the lower transfer of
\cite[Propositions~85--86]{payoff} uses bounded approximations
to this law with the input field correlation fixed. It incorporates
the strict transfer condition and the central comparison on this
branch. If the gain for two copies with common fields is strictly
smaller than their total information cost for every nonzero feasible
cross-moment vector at interior overlaps, then, for every deterministic
$k_n/n\to p$ and each $\delta>0$,
\[
           \Pr\{Z_{n,k_n}(r)\ge\exp(n(S-\delta))\}\to1 .
\]
Sections~\ref{lbd:sec}--\ref{cert:real} prove the required inequality.
The hypotheses include the bounded approximation, determinant
and probability transfer arguments of the cited propositions.
The copies used to prove the inequality are auxiliary variables.
Their overlaps need not describe two uniform draws from the same game.

For the interior concentration input \cite[Theorem~18 and
Corollary~20]{payoff}, on any compact interior interval the means
$a_n$ are equicontinuous and, at any fixed positive tolerance,
the probabilities of deviations of $L_n(r)$ from $a_n(r)$ are
$O_M(n^{-M})$ for every $M>0$, uniformly in $r$ on that interval and,
for marked counts, uniformly in the marks. The same statements apply to
$n^{-1}\log(1+Z_{n,k})$ centered at its own mean, using support
marks fixed when changing correlation. The full-range result
\cite{concentration} also suffices for the statements about totals.

\subsection{The upper problem}
On each of two Gaussian spaces $\Omega_i$ take independent pairs
of standard normals $(Z_{i,1,k},Z_{i,2,k})$, $k\ge1$, with
within-pair correlation $r$. Write $j=3-i$. Use an orthonormal
polynomial basis $(e_{i,k})$ of $L^2(\Omega_i)$ beginning with
one, with each member depending only on pairs of smaller index.
For example, order tensor Hermite polynomials in the independent
coordinates by total degree plus largest index, breaking ties by
increasing largest index. Define isometries
$C_{i,a}:L^2(\Omega_j)\to L^2(\Omega_i)$ and the mean operator by
\[
 C_{i,a}e_{j,k}=Z_{i,a,k},\qquad a=1,2,\qquad
 T_{ij}=C_{i,1}+C_{j,2}^*.
\]
The images are jointly Gaussian with covariance
$r\langle f,g\rangle$ between the two channels applied to $f,g$.
We call these spaces and maps the tower.
Conditional on the fields take a density $Q_i(J,v)$ for
$J\in\{0,1\}$ and $v>0$ with counting times Lebesgue reference
measure. Let $x_i=Jv,\ y_i=b_i-(1-J)v$ for constants $b_i$.
Write $m_i,g_i$ for their conditional means and $\mathfrak h_i$
for average conditional entropy. The constraints are finite second
moments and
\[
 \mathbb E J=P\in(0,1)\ \text{on both sides},\qquad
 g_i=T_{ij}m_j,\qquad \mathbb E(x_i-m_i)^2\le1 .
\]
With $Y_i'=\mathbb E(y_i-g_i)^2$,
$z_i=\mathbb E[(x_i-m_i)(y_i-g_i)]$ set
\begin{align*}
 \mathcal A_r(z)&=\frac{r z_1z_2-r^2(z_1^2+z_2^2)/2}{1-r^2},\\
 F&=P(\log P-1)+
 \sum_i\big(\mathfrak h_i-\tfrac12\log(2\pi)-Y_i'/2\big)+\mathcal A_r(z).
\end{align*}
To pass to unit raw coordinates divide $x_i$ and the opposite
$y_j$ by $(1+\|m_i\|_2^2)^{1/2}$, keeping the stored strategy
second moment equal to one. The raw tie is
$t_i=b_i/(1+\|m_j\|_2^2)^{1/2}$.

\paragraph{Upper transfer.}
We use \cite[Theorem~95 and Proposition~96]{payoff}. Impose
a closed restriction on $(k/n,t_1,t_2)$ in the game. Here the
ties are best-response payoffs in the matrices $X/\sqrt n$ and
$(rX+\sqrt{1-r^2}\,Y)^\top/\sqrt n$ against opponent strategies of empirical
quadratic norm one, $\sum_j x_j^2=n$. If the probability of at least $e^{nu}$
equilibria in the restriction stays bounded away from zero along
a subsequence, $u>0$, then there is a feasible pair with $F\ge u$
whose raw triple satisfies that restriction. A positive supremum
with a closed restriction is attained. Thus if every maximizer has
the same triple, a closed set avoiding that triple has a strict gap
below a positive maximum.

\paragraph{Observing a subspace.}
For finite-dimensional subspaces $E_i$ of the two spaces let
$\mathcal G_i$ be generated by both Gaussian images of $E_j$.
Suppose every element of $E_i$ is $\mathcal G_i$-measurable.
The observation inequality of \cite[Section~43.5]{payoff} is
\begin{equation}\label{in10:observe}
                              F\le F_E .
\end{equation}
Here one projects the raw strategy means onto $E_i$, divides the
strategy and opposite score by the corresponding residual strategy
length, and uses the conditional entropy given $\mathcal G_i$.
Section~\ref{path10:sec} gives the formula for our pairs of axes.
The inequality follows by adjoining the remaining basis elements
and using monotonicity of the observation objectives. We also
use the raw localization of the computer-assisted
\cite[Proposition~110]{payoff} and
the stationary identities in Sections~37 and~52.1 of that text.

\begin{theorem}[Global upper comparison, computer assisted]\label{in10:global}
Assume the inputs of this section and the arithmetic hypotheses of
Theorem~\ref{in10:count}. For $r=-9/20$ the supremum over the entire feasible class is $S$.
It is attained by the stationary pair constructed on the two spaces.
Up to null sets in this realization any pair with $F\ge S$ is that
pair.
\end{theorem}

The two-copy comparison below proves the lower tail independently
of Theorem~\ref{in10:global}. The proof of the latter occupies
Sections~\ref{path10:sec}--\ref{cl10:sec}. Both comparisons use
the stationary normalization in \eqref{in10:pi}.
\clearpage
\groupmark{II \quad The lower comparison}
\section{A lower bound from pairs of equilibria}\label{lbd:sec}

To obtain a lower bound in a typical game we use the signed
comparison for two equilibria at identical noise. The sufficient
criterion is Proposition~86 of \cite{payoff}. We state the
comparison and its quantifiers, isolate the portions of its domain
already controlled by earlier estimates, and prove the remaining
strict inequality by bounding a finite list of integrals.

\subsection{The coupling test}
On each side $i=1,2$ let $\Gamma_{i,z}$ be any coupling of the
stationary ray law with itself at the common Gaussian field $z$.
Both copies have the specified conditional marginal. The two sides
may have different couplings, and neither coupling must be
exchangeable. Their information costs are
\[
 \mathcal I_i=\mathbb E_z^{\rm out}
 D_{\rm KL}(\Gamma_{i,z}\Vert\pi_z\otimes\pi_z).
\]
The expectation here averages the conditional divergence over
the Gaussian law of $z$. For this lower bound write $v=\nu-y$
for the inactive slack, which vanishes on the active ray.
Write $m=\mathbb E_z x$, $d=\mathbb E_z v$, where $\mathbb E_z$
denotes conditional expectation. We use the centered variables
$X=x-m$, $Y=d-v$ and the residual $T=Y+kX$.
Let $\rho=-r=9/20$, $k=\rho\chi$, $\zeta=(1-\rho)\chi$,
$V_Y=\mathbb E Y^2$, $\kappa=\rho/(1+\rho)$ and $\tau=\rho/(1-\rho)$.
In these coordinates the stationary identities are
\[
 \mathbb E X^2=1,\qquad \mathbb E XY=\zeta,\qquad
 \mathbb E XT=\chi,\qquad \mathbb E T^2=1-\lambda .
\]
Superscripts on random variables in a coupling index the copies.
Put $u_i=\mathbb E[X_i^1 X_i^2]$, the strategy overlap on side $i$.
For $|u_i|<1$ on both sides define
\[
 P_i=\begin{pmatrix}1&u_i\\u_i&1\end{pmatrix},\quad
 \mathbf X_i=(X_i^1,X_i^2)^\top,\quad \mathbf Y_i=(Y_i^1,Y_i^2)^\top,
 \qquad j=3-i .
\]
Set $U_i=P_i^{-1/2}\mathbb E[\mathbf X_i\mathbf Y_i^\top]P_j^{-1/2}$
and
\[
 \Psi_r(L,M)=\frac{r\langle L,M\rangle_{\rm F}
 -r^2(\|L\|_{\rm F}^2+\|M\|_{\rm F}^2)/2}{1-r^2}.
\]
The signed comparison uses the gain
\begin{align*}
 \mathcal G={}&\sum_i\big[-\tfrac12\log(1-u_j^2)+V_Y
       -\tfrac12\mathbb E(\mathbf Y_i^\top P_j^{-1}\mathbf Y_i)\big]
     +\Psi_r(U_1,U_2^\top)-\frac{2r\zeta^2}{1+r}.
\end{align*}
Symmetric whitening gives the same gain as triangular whitening.
The change acts by the same orthogonal matrices on $U_1$ and
$U_2^\top$ on the left and on the right.
It suffices to have $\mathcal G<\mathcal I_1+\mathcal I_2$
whenever one of the two cross-moment matrices
$\mathbb E[(X_i^1,T_i^1)^\top(X_i^2,T_i^2)]$ is nonzero.
We establish strictness for every pair except conditional
independence on both sides.

\paragraph{Which overlaps remain.}
For $u_1=u_2=0$ put
$h_i^\pm=\tfrac12\mathbb E(X_i^1T_i^2\pm X_i^2T_i^1)$ and
$D=\sum_i[(h_i^+)^2+(h_i^-)^2]$. The rotated gain identity and
the conditional information estimate in
\cite[Lemma~105 and the computer-assisted Lemma~106]{payoff} give
\[
 \mathcal G\le(9/29)D,\qquad
 \mathcal I_1+\mathcal I_2\ge D/2.74 .
\]
If $D=0$ the gain is zero, so a failure requires both
divergences to vanish. For $0<e=\max_i|u_i|<10^{-7}$ the
computer-assisted \cite[Theorem~107]{payoff} excludes a failure, and for
$10^{-7}\le e\le .02$, \cite[Proposition~108 and the computer-assisted
Proposition~109]{payoff} give $\mathcal G-\mathcal I_1-\mathcal I_2\le-.08e^2$.
The test averages the two tilt orientations without imposing
a symmetry constraint. The marginal intersection estimate and
transition entropy argument of \cite[Section~50.1]{payoff}, both computer
assisted, exclude $u_i\le-.494$ and $u_i\ge.9998$, respectively, with
no condition on the opposite overlap. These earlier estimates
are inputs here; they are computer assisted where indicated. It remains to rule out a violation on
\[
 -.494\le u_i\le .9998,\qquad \max_i |u_i|\ge .02 .
\]
\subsection{Interpolation in transformed overlaps}
Write $f(a)=a/(1-a^2)$, $Q(f)=(1+\sqrt{1+4f^2})/2$,
$u(f)=f/Q(f)$ and $Z(f)=Q(f)-f$. Thus
$Q(f(a))=1/(1-a^2)$ and $Z(f(a))=1/(1+a)$.

\paragraph{Raw mixed moments.}
Write $f_i=f(u_i)$, $Q_i=Q(f_i)$, $Z_i=Z(f_i)$.
On side $i$ let $t_i=\mathbb E Y^1Y^2$. The four nonnegative mixed
moments $m_i^\pm$ and their half sums and differences are
\[
 m_i^+=\mathbb E x^1 v^2,\qquad m_i^-=\mathbb E x^2v^1,\qquad
 s_i=(m_i^++m_i^-)/2,\quad w_i=(m_i^+-m_i^-)/2 .
\]
For $A=Q_1Q_2+f_1f_2$, $B=Q_1Q_2-f_1f_2$ put
\[
 \mathcal D(A,B)=\frac{\rho}{1-\rho^2}
 \left[-A\left(\rho\sum_i s_i^2+2s_1s_2\right)
       +B\left(2w_1w_2-\rho\sum_i w_i^2\right)\right].
\]
Then the gain is
\begin{align*}
 \mathcal G={}&\sum_i\left[\tfrac12\log Q_j+
 f_jt_i-(Q_j-1)V_Y\right]+2\tau\zeta^2
 -4\tau\zeta^2 Z_1Z_2\\
 &\quad +k Z_1Z_2\sum_{i,\pm}m_i^\pm+\mathcal D(A,B),
 \qquad j=3-i .
\end{align*}
Indeed before whitening the strategy--score matrix on side $i$
has diagonal $\zeta$ and off-diagonals $\zeta-m_i^\pm$.
Use symmetric whitening in the sum and difference basis. Its two diagonal numerators are $2\zeta-s_i,s_i$,
and the other two are $\pm w_i$. Expanding the signed correction,
with the second side transposed, gives the displayed form.
A useful sign is that adding the same nonnegative number to both
$A,B$ can only decrease $\mathcal D$, since $|w_i|\le s_i$.

\paragraph{The grid and its interpolation allowances.}
Treat the following decimal constants as exact rational numbers. Starting at $.02$,
multiply by $1.11$ while the current value is below $2$ and by
$1.27$ thereafter, stopping at the first value at least $2499.75$.
For the negative part start at $-.02$ and multiply by $1.11$,
clipping and stopping at $-.654$. Insert $0,\pm.005,\pm.010,\pm.015$.
At a node $f$ define $\delta_f,\epsilon_f$ by taking the respective
maxima over adjacent nodes $g$ of
\[
 \frac{(f-g)^2}{8}\frac{2}{(1+4l^2)^{3/2}},\qquad
 \frac{(f-g)^2}{8}\frac{\min(2h,1)^2}{Q(l)^2},
 \qquad l=\min(|f|,|g|),\quad h=\max(|f|,|g|).
\]
Put $U_f=Q(f)-\delta_f$. The grid has $U_f>|f|$.
For a point $x$ between two nodes, randomly round to the endpoints
with mean $x$. Then
\[
 \mathbb E U_{\hat x}\le Q(x),\qquad
 \mathbb E[\log Q(\hat x)+\epsilon_{\hat x}]\ge\log Q(x).
\]
Use $Q''(x)=2/(1+4x^2)^{3/2}$ and
$(\log Q)''\ge-(Q'/Q)^2$, then the linear interpolation error.
Round the two coordinates independently. In the mixed linear term
retain $Z(\hat x)$, which has mean at least $Z(x)$ by convexity.
In the negative constant use $U_{\hat x}-\hat x$ instead.
In $A,B$ use the product of the two $U$'s instead of the two
$Q$'s. By independence the sign property of $\mathcal D$ gives
an upper bound after averaging. In the score term use $U$ in
the coefficient of $-V_Y$ and add $\epsilon/2$.
Finally add at each node on side $i$
\[
 c f (u_i-u(f))+c\delta_f,\qquad c=.36,
\]
where $f$ is its rounded coordinate. This has nonnegative mean
because $f u(f)=Q(f)-1$. This proves the interpolation claim even
though the true strategy overlaps in a coupling need not equal
the rounded ones.

\paragraph{A four-ray integral at each node.}
Now $f,g$ are nodes on the current and opposite sides.
Put $a=u(f)$, $b=u(g)$, $\sigma_a=\sqrt{1-a^2}$,
$\sigma_b=\sqrt{1-b^2}$. At fixed fields the active and inactive
raw densities are proportional, respectively, to
$\sqrt p\,\exp(l A_z x-l^2x^2/2)$ and
$\exp(B_zv-v^2/2)$ on the positive rays, with
$l^2=\lambda+k^2$, $B_z=\nu-c_z$ and $A_z=(h_z-kB_z)/l$.
Let $N_z$ be their combined normalizer. Define
\begin{align*}
 R^2&=l^2+c(Q(f)-1),& S_g^2&=Q(g),\\
 \xi&=(l A_z-ca m/(1+a))/R,&
 \eta'&=(B_z-bd/(1+b))/S_g,\\
 P&=\sqrt p/(R\sqrt{\sigma_a}N_z),&
 D&=\sqrt{\sigma_b}/N_z,\\
 J(x,y;t)&=\int_0^\infty\!\!\int_0^\infty
 e^{xh+yj-(h^2+j^2)/2+thj}\,dh\,dj .
\end{align*}
In the last line the function is common to every node. Set
\[
 M(t)=PD J(\xi,\eta';t),\qquad
 N=P^2 J(\xi,\xi;cf/R^2)+D^2 J(\eta',\eta';b)+2M(0).
\]
Let $E_0$ integrate over the square $[-10,10]^2$ of the independent
standard normals generating the two fields, without renormalizing.
Use the following scalar integrals and support function.
\begin{align*}
 L(f,g)&=E_0\left[\log N+\frac{ca}{1+a}m^2+\frac{b}{1+b}d^2\right],\\
 D_t(f,g)&=E_0[(M(t)-M(0))/N],\\
 \mathcal R_{fg}(x)&=\max_{t\in\mathcal T}\{RS_g t x-D_t(f,g)\}.
\end{align*}
The set $\mathcal T$ contains $0$ and the following 38 slopes,
with the decimals interpreted exactly.
\begin{gather*}
 \pm .0015,\ \pm .003,\ \pm .005,\ \pm .008,\ \pm .012,\
 \pm .017,\ \pm .024,\ \pm .033,\ \pm .045,\\
 \pm .06,\ \pm .08,\ \pm .105,\ \pm .135,\ \pm .17,\
 \pm .21,\ \pm .26,\ \pm .325,\ \pm .40,\ -.50,\ -.62 .
\end{gather*}
All mixed precisions are positive definite since $|t|<1$.
For the diagonal terms use $|b|<1$ and
$R^2-c|f|=l^2-c(1-Q(f)+|f|)>l^2-c/2>0$.

At fixed fields use the entropy test
\begin{align*}
 & cf\left[x^1x^2-\tfrac a2\big((x^1)^2+(x^2)^2\big)
 -(1-a)m(x^1+x^2)\right]\\
 &+g\left[v^1v^2-\tfrac b2\big((v^1)^2+(v^2)^2\big)
 -(1-b)d(v^1+v^2)\right]\\
 &+\tfrac12\log(\sigma_b/\sigma_a)(J^1+J^2)
 +RS_g(t_+ x^1v^2+t_-x^2v^1),
\end{align*}
where $J^r$ is the activity indicator. Outside the square take the
test to be the constant $\log\sigma_b$. On the square its exponential
normalizer is $\sigma_b[N+M(t_+)+M(t_-)-2M(0)]$ by splitting into the
four ray pairs. Use $\log(1+x)\le x$ after taking out $N$ and optimize
each slope separately. The two activity terms cancel on summing sides
because their conditional means agree. In expectation the first
bracket times $cf$, extended to all fields, equals
$cf(u_i-a)-ca\,\mathbb E m^2/(1+a)$. The second times $g$ equals
$g t_i-(Q(g)-1)V_Y-b\,\mathbb E d^2/(1+b)$.
This accounts for the overlap corrections and the score term.
The side contribution after subtracting information, apart from
the signed correction and after summing padding over sides, is
bounded by
\[
 L(f,g)-\mathcal R_{fg}(m_i^+)-\mathcal R_{fg}(m_i^-)
 +(V_Y+c)\delta_f+\epsilon_f/2 .
\]

An additive $10^{-10}$ for the pair covers the omitted expectations.
For field radius $R_0=|z|\ge10$ the affine forms in
Section~\ref{cert:strip} give $|A_z|\le.64R_0$, $|B_z|\le.84R_0$
by Cauchy--Schwarz on the linear coefficients and the root box. Conditional second moments of
each raw amplitude are at most $10R_0^2$ by comparison with a
positive location plus an absolute normal, using $l>.47$. The same
bound applies to each product in conditional absolute mean, including
products with conditional means. The grid has $|f|,|g|,RS_g<3000$ and
both absolute log scales below 5. Thus $10^7R_0^2$ covers all terms
of the pair in absolute conditional mean. Its omitted integral is at
most $10^7(102)e^{-50}<10^{-10}$. This avoids any integrability
assumption on the mixed normalizers beyond the cutoff.

\paragraph{Eliminating the four mixed moments.}
At this vertex use
\[
 A=U_fU_g+fg,\quad B=U_fU_g-fg,\quad v_*=(B-A)_+,\quad
 b_* = k Z(f)Z(g),\quad h=\frac{\rho^2 A}{1-\rho^2},\quad j=h/\rho .
\]
For $0<H\le h$ put
\[
 T(H)=\max_{x,y\ge0}\left[
 b_*(x+y)-\tfrac H2(x^2+y^2)-jxy
 -\mathcal R_{fg}(x)-\mathcal R_{gf}(y)\right].
\]
Let $l_f$ be the predecessor of $f$, or itself for the left endpoint.
Use $M_f=1.2$ if $l_f\le0$, and otherwise
$M_f=\zeta(1-u(l_f))+.746\sqrt{1-u(l_f)^2}$.
Indeed $m_i^\pm\le\zeta(1-u_i)+.746\sqrt{1-u_i^2}$ by the
projection of $Y^2$ on $X^2$ in the second copy and its analogue
with the indices reversed. In detail, $m_i^+=\zeta-\mathbb E[X^1Y^2]$,
the two residual norms for $X^1$ and $Y^2$ after that projection
are $\sqrt{1-u_i^2}$ and $\sqrt{V_Y-\zeta^2}<.746$, and
$f_i\ge l_f$ whenever it rounds to $f$. Thus $|w_i|\le M_f/2$. Define
\[
 T_*=\min\left\{2T(h-\kappa v_*),\
      2T(h)+v_*\min(M_f,M_g)^2/4\right\},
\]
omitting the first entry when $h-\kappa v_*\le0$.

First take $B=A$. Pair $m_1^+$ with $m_2^-$ and $m_1^-$ with
$m_2^+$. The linear term and $\mathcal D$ minus the four support
functions split exactly into two copies of the objective for $T(h)$.
When $B<A$ and $2w_1w_2-\rho\sum_i w_i^2\ge0$, increase $B$ to
$A$ for an upper bound. If this bracket is negative, setting both
$w_i$ to zero increases the bound by convexity of each $\mathcal R$
and preserves both $s_i$. When $B>A$, the excess is bounded by
either $\kappa v_*\sum_i w_i^2$ or $v_* w_i^2$ for either $i$.
For the latter inequality complete the square in the other $w$.
The first uses $2w_1w_2\le w_1^2+w_2^2$ and then
$2w_i^2\le (m_i^+)^2+(m_i^-)^2$. These give the two entries in $T_*$.

The maximum in $T(H)$ exists by coercivity on the nonnegative
quadrant. Between breakpoints of the two support functions the
Hessian has positive eigenvalue $j-H$. Thus a maximum has one
coordinate zero or at a breakpoint. Holding that coordinate fixed
leaves a strictly concave piecewise quadratic. Evaluate the
stationary point clipped to each interval including the last ray.
The intercept costs $D_t$ are convex in $t$ by the integral, so
the breakpoints are the successive divided differences of $D_t$
with respect to $RS_g t$. For upper intervals on $D_t$ one may
instead construct the envelope of the resulting affine minorants.

\begin{proposition}[Finite sufficient lower test, computer assisted]\label{lbd:finite}
For each unordered grid pair with $\max(|f|,|g|)\ge .02$, form
\begin{align*}
 W(f,g)={}&L(f,g)+L(g,f)
 +(V_Y+c)(\delta_f+\delta_g)+(\epsilon_f+\epsilon_g)/2\\
 &+2\tau\zeta^2-4\tau\zeta^2(U_f-f)(U_g-g)+T_* .
\end{align*}
If $W(f,g)<-10^{-10}$ at all $6{,}993$ such pairs then the strict
lower comparison holds at $-9/20$. 
\end{proposition}
\begin{proof}
The inequalities above bound gain less information by the rounding
average of $W$ plus the stated tail error. A true $|u_i|\ge.02$
gives $|f_i|>.02$, so the rounded pair always belongs to the list.
The exclusions at the start of this section cover the complement.
\end{proof}

\paragraph{Why an upper table suffices.}
At a vertex we may omit slopes. Each deleted affine function
weakens the information bound, which increases the upper objective.
Increasing an intercept cost $D_t$ has the same effect. Thus an
upper integral table for a subset of the slopes suffices even if a
different slope maximizes at the exact parameters. The maximum in
$T$ must still be taken over the entire quadrant for each retained
list. This distinction permits selection by a floating-point pilot
calculation without relying on the accuracy of that pilot.

\section{Enclosing the field quadrature}\label{cert:strip}
For a negative mixed slope the quadrant integral can be much smaller
than the Gaussian factor multiplying a quadrant probability. We
integrate on the two rays directly. We first certify a quadrature
rule that permits common field values for every vertex and slope.
The six parameters range independently over the original
root enclosure of \cite[Section~36]{payoff}. The source files and
output tables for the lower test are in \path{code/lower/} and
\path{results/lower/}, respectively.

\subsection{A normalization without quadrant probabilities}
Write $s,t,\nu,\lambda,\chi,\eta$ for the coordinates of
\texttt{anchor.txt} in file order. Here $t$ as the second coordinate
is denoted $t_*$ in the stationary parametrization. Put $q=s^2$, $\mu=\lambda t^2$,
$k=.45\chi$, $l^2=\lambda+k^2$ and
$p=\lambda(1+q-t^2)+k(\chi+2\eta)$. With independent standard
normals $z_1,z_2$, set
\[
 B=\nu-s z_1,\quad h=-.45(\eta/s)z_1+
 \sqrt{\mu-(.45\eta/s)^2}\,z_2,\qquad A=(h-kB)/l.
\]
The letters $A,B$ here are the two real ray parameters.
Write $F(x)=\int_0^\infty e^{xv-v^2/2}\,dv$ and put
\[
 Z=\tfrac{\sqrt p}l F(A)+F(B),\quad
 m=\frac{\sqrt p(1+AF(A))}{l^2Z},\quad d=\frac{1+BF(B)}Z .
\]
For an ordered pair $(f,g)$, use $\xi,\eta',R,S_g$ as in
Section~\ref{lbd:sec}, and write $x=\xi$, $y=\eta'$,
$w=\sqrt p\,Q(f)^{1/4}/R$, $w'=Q(g)^{-1/4}$,
$t_A=cf/R^2$, $t_B=u(g)$. Remove $Z^{-2}$ by setting
\[
 H=w^2J(x,x;t_A)+(w')^2 J(y,y;t_B)+2ww'F(x)F(y).
\]
The two functions to integrate against the product normal density are
\begin{align}
 \mathcal L&=\log H-2\log Z+
       \frac{ca}{1+a}m^2+\frac{b}{1+b}d^2,\label{cert:L}\\
 \mathcal D_\tau&=\frac{ww'[J(x,y;\tau)-F(x)F(y)]}{H}.\label{cert:D}
\end{align}
Here $\tau$ in a subscript denotes a mixed slope. In particular
$\mathcal D_0=0$ exactly. The integration square has sides $[-10,10]$
and its mass is not renormalized.

\begin{proposition}[Field rule, computer assisted]\label{cert:rule}
For either integrand, the product of the two composite midpoint sums
with mesh widths $1/24$ and $1/12$, including the normal densities,
has absolute integration error below $10^{-9}$. This holds over
the full root box and all ordered pairs and slopes.
\end{proposition}

\subsection{Zero-free rectangles}
We give the proof and the interval tests used by \texttt{strip.cpp}.
They concern one complex field coordinate at a time. Subdivide the
real square into $80^2$ closed squares of side $1/4$. Over one such
square move the chosen coordinate by $i d_* v$, $0\le v\le1$.
The height $d_*$ depends on the cell and direction. Negative
heights follow by conjugation. We track each imaginary part or
phase divided by $v$, with its continuous extension at zero.

\paragraph{Ray bounds.}
The logarithm of the moment generating function of a linear
functional of a Gaussian restricted to a convex set has second
derivative at most the unrestricted variance. Indeed completing the
square factors the integral into the unrestricted exponential and
the mass of a translate of a convex set. The latter is log concave
by the marginalization theorem of Pr\'ekopa \cite{pre7}.
This applies at every real tilt. In particular $F$ has log
curvature at most one. For
$I_t(z)=J(\sqrt{1-t}\,z,\sqrt{1-t}\,z;t)$ the bound is two.
In its sum and difference coordinates the region is a cone with
opening angle $\arccos(-t)$, and the tilt is $\sqrt2 z$ times the
coordinate along the cone axis. The Rayleigh mean at zero gives
$(\log I_t)'(0)\le\sqrt\pi<1.78$. The derivative identity
in Lemma~\ref{d7:enclosure} and positivity now imply
\[
 2z_+\le(\log I_t)'(z)\le 2z_++1.78,\qquad
 \frac{.43 e^{z_+^2-1.78z_-}}{\sqrt{1-t^2}}
 \le I_t(z)\le \frac{6.29 e^{z_+^2}}{\sqrt{1-t^2}} .
\]
Here $z_-=\max(0,-z)$, $z_+=\max(0,z)$.
The lower angle bound follows from $t_A,t_B>-.9$ on the grid,
and the upper bound for $z\ge0$ uses the full plane.

For a centered real variable $W$ of variance at most $V$,
$|\mathbb E e^{iuW}-1|\le Vu^2/2$. Thus a tilt by $iuv$
has modulus ratio in $[1-Vu^2/2,1]$ and phase divided by $v$
within $1.15Vu^2/2$ of $u$ times the uncentered mean, when
$Vu^2/2\le.706$. This follows from the disk angle
$\arcsin(\alpha)\le1.15\alpha$ in this range, with the extra
$v^2$ in the disk radius before division. We use factor $1.05$
when the radius is at most $.15$. Both inequalities follow
by the cubic lower bound on sine.

\paragraph{The complex conditional means.}
For $\mu_x=(\log F)'(x)=x+1/F(x)$ let $W$ be the corresponding
centered ray variable. Its fourth moment is at most $5$. One proof
uses the one-dimensional variance inequality
$\operatorname{Var}g\le\mathbb E(g')^2$ for the tilted half-normal.
For a centered polynomial $g$ and density $p_x$ write
$G(u)=p_x(u)^{-1}\int_0^u g(t)p_x(t)\,dt$. Then $g=G'-(u-x)G$.
Integration by parts gives $\mathbb E g^2=\mathbb E[(G')^2+G^2]$
and $\mathbb E g^2=-\mathbb E g'G$ since $G(0)=0$ and the
centered integral at infinity vanishes. Cauchy--Schwarz proves
the inequality. Apply it to the centered square.

At imaginary displacement $ivh$ with $h^2/2\le.15$, the change
of $\mu_x$ is $\mathbb E[W e^{ivhW}]/\mathbb E e^{ivhW}$. Its real
part has absolute value at most $2h^2/(1-h^2/2)$. Indeed the real
numerator is bounded by $\sqrt5 (vh)^2/2$, the full numerator by
$|vh|$, and replacing the inverse denominator by one costs at
most $|vh|^3/(2-(vh)^2)$. The imaginary change divided by $v$
belongs to $h([0,1]+[-3.4,.65]h^2)$. To see the upper sign
use $\sin t/t\le1$, and for the lower sign charge
$\mathbb E W^4(vh)^2/6$ after division by $vh$.
The same denominator correction contributes at most
$h^2/(2-h^2)$ there.

For the two tilted summands of $Z$ let $P_0,1-P_0$ be their
moduli normalized to sum to one, and let $\theta$ be their phase
difference. The preceding bounds give intervals for these quantities,
including $|\theta|<2.23$, so $Z\ne0$. The complex first weight is
\[
 P=P_0+\frac{P_0(1-P_0)[(2P_0-1)(1-\cos\theta)+i\sin\theta]}
                    {1-2P_0(1-P_0)(1-\cos\theta)} .
\]
Use the degree-six upper Taylor bound for $1-\cos\theta$ and
$1-\theta^2/6\le\sin\theta/\theta\le1$. The means are
$P\mu_A/l,(1-P)\mu_B$ at the complex arguments. This proves
the interval formulas for the two complex means in the code.

\paragraph{Adding the three rays.}
For each of the three summands of $H$ enclose its modulus and
phase divided by $v$ by the ray bounds. Require absolute imaginary
parts at most $.84$ for the scaled diagonal arguments and $1.1$
for $x,y$ in the single rays. A term can be ignored in the phase
test only when its upper modulus is less than $.0131$ times the
larger of the two diagonal lower moduli. The largest term is
retained. All retained phases divided by $v$ fit in an interval of
length $2.821$. The code compares against $.013$ and $2.82$ to
allow for rounding. With $M_0$ the largest actual modulus, projection
onto the bisector gives
\[
 |H|\ge(\cos(2.821/2)-.0262)M_0>.13M_0.
\]
This argument also gives a continuous logarithm. The bisector at
height $v$ can be taken as $v$ times the midpoint of the enclosing
interval. After rotation the sum has positive real part. The
branches agree on adjacent cells by continuation from the real line.

We bound $|\mathcal L|$ by $10^4$ throughout. The checked sum of
the absolute real and scaled imaginary parts of $m,d$ is at most
90, so the quadratic terms cost at most $8100$ since both
coefficients have modulus below one. The grid weights are in
$(.05,3)$, the diagonal precisions satisfy $1-|t|>10^{-7}$, and
the real scaled diagonal arguments are at most 20 in absolute
value. The real single-ray arguments have modulus at most 23.
Hence the bounds above and
$F(x)\le\sqrt{2\pi}\exp(x_+^2/2)$ put $|\log|H||$ below 600.
Its argument has modulus below 100 by the same phase bounds.
For $Z$ the real ray arguments have modulus below 10 and the
angle difference bound gives $|\log Z|<100$.

For $X=(\Re x)_+$, $Y=(\Re y)_+$ define
$E(X,Y)=(2X^2+2Y^2+10XY)/21$.
For real $x,y$ the ratio $J(x,y;\tau)/(F(x)F(y))$ is an expectation
of $\exp(\tau U V)$ under independent tilted rays. For $\tau\le0$
it is at most one. For $0\le\tau\le.4$ it increases in both arguments
by likelihood ordering. Replace the arguments by their positive
parts and the slope by $.4$, integrate over the whole plane and use
$F(X)\ge\sqrt{\pi/2}\exp(X^2/2)$. The resulting bound is
$4.37\exp E(X,Y)$. The complex numerator is bounded in modulus
by the sum of its two real-part integrals. Since
$|H|\ge .13\cdot2(.395)^2ww'F(\Re x)F(\Re y)$,
we can take the cell bound
\[
 M=\max(10^4,200\exp E(X_{\max},Y_{\max})),
\]
maximizing over the respective lists of 118 nodes. This controls
both integrands simultaneously.

\subsection{Midpoint error on a stepped contour}
\begin{proof}[Proof of Proposition~\ref{cert:rule}]
At inverse mesh $H_0$ the meromorphic function
$K(z)=(1+e^{-2\pi i H_0 z})^{-1}$ has simple poles at the
midpoints with residue $1/(2\pi i H_0)$. Integrate the product of
$K$, the normal density and the integrand around the symmetric
stepped contour over $[-10,10]$. By residues this gives the
midpoint sum. In the lower half replace $K$ by $1+(K-1)$.
The constant part of the lower path, including the two lower
endpoint segments, gives the real integral by deformation.
At distance $d$ from the real axis the remaining kernels are
bounded by $k(d)=(e^{2\pi H_0d}-1)^{-1}$. On the two extreme
vertical sides the kernels are bounded by one even at zero height
since the endpoints are integer multiples of the mesh.

In a real interval $I$ of length $1/4$ put
$w_I=.48\max_{x\in I} e^{-x^2/2}$, which bounds the complex
normal density since all heights are at most $.55$. Each horizontal
pair costs at most $2 w_I M_I k(d_I)/4$. At a jump from interval
$J$ to $I$ add
\[
 2 w_I\max(M_I,M_J)|d_I-d_J|\,k(\min(d_I,d_J)).
\]
Each endpoint costs at most $2 w_I M_I d_I$. All segments lie in
the tested rectangles. Their union has a simply connected
interior, with no zeros of $H$ or $Z$.

Telescope the two-dimensional error by replacing one integral
at a time. For the other real coordinate in a cell $J$ multiply
the sum just obtained by $.4\max_{y\in J}e^{-y^2/2}$ and sum
over $J$. This is conservative since the real interval has length
$1/4$ and both meshes divide it exactly. The code does not use the
additional factor $1/4$ here. The complete run, rounding the
printed bounds up, gives
\[
 \begin{array}{c|r|r|r}
 \text{shifted coordinate}&H_0&\text{cells}&\text{bound}\\\hline
 1&24&6400&1.680\cdot10^{-10}\\
 2&12&6400&7.743\cdot10^{-12}
 \end{array}
\]
The sum is below $1.8\cdot10^{-10}$. Each height is chosen from
a geometric list by testing the entire rectangle. Floating-point
estimates of the cost influence the choice among successful tests
only. Every bound is evaluated again at the chosen height.
\end{proof}

\section{Real quadrature nodes and the lower theorem}\label{cert:real}
The computation uses the GNU C++17 compiler, GNU MP integers
and Python integers and fractions. We assume IEEE binary64,
round to nearest, gradual underflow, correctly rounded arithmetic
and square root, no contraction or reassociation, and enabled
assertions. The arithmetic below applies to both the contour test
and the evaluation at real nodes. The two numerical tasks have
separate programs.

\subsection{Elementary intervals and ray moments}\label{cert:elem}
For an ordinary floating-point endpoint $x$, \texttt{common.h}
moves it outward by $2^{-49}|x|+10^{-290}$ after each elementary
interval operation. The relative allowance is sixteen unit roundoffs.
Products use all endpoint pairs and square roots and reciprocals use
monotonicity. The six input endpoints are read from hexadecimal,
padded by $10^{-15}$ and inflated. Decimal grid factors and constants
are enclosed as well. Slope powers used in the mixed series carry
a separate allowance below.

The exponential is reduced by $1024$, evaluated through degree 17
and squared ten times. At $|y|\le600/1024$ the relative Taylor
error is at most $e^{2|y|}|y|^{18}/18!$. With unit roundoff
$u=2^{-53}$, Horner rounding costs at most
$51u e^{2|y|}/(1-51u)$. Propagating the two errors through the
ten squarings costs less than $2\cdot10^{-11}$ in relative terms.
For the logarithm use a binary exponent and the odd series through
degree 17 in $(m-1)/(m+1)$ for the rescaled mantissa $m$. This
argument has magnitude below $.172$. The tail is below
$2(.172)^{19}/[19(1-.172^2)]$.
The exponent is below 840 in absolute value, and the rounded
$\log 2$ constant, multiplication, addition and series arithmetic
together cost less than $3\cdot10^{-12}$ in absolute terms.
The library logarithm used to rank possible strip heights does
not enter these enclosures.

Put $H_j(x)=\int_0^\infty v^j e^{xv-v^2/2}\,dv$ and
$R_j=H_j/H_{j-1}$ for $j\ge1$. Integration by parts and
log convexity in the index give
\[
 H_1=1+xH_0,\quad H_{j+1}=xH_j+jH_{j-1},\quad
 R_j=\frac{j}{R_{j+1}-x},\qquad
 R_j\le \frac{x+\sqrt{x^2+4j}}2.
\]
For $x\le-1$ a continued fraction starting with
$0\le R_{513}\le50$ yields $F=1/(R_1-x)$.
For $x\ge1$ use $F(x)+F(-x)=\sqrt{2\pi}e^{x^2/2}$.
At $|x|<1$ expand about zero through degree 47. The coefficient
recursion $a_j=a_{j-2}/j$ gives an absolute remainder below
$10^{-26}$. These calculations initialize knots at multiples of
$1/64$ from $-32$ to $32$.

At a knot $b$ the Taylor coefficients of $F(b+v)$ satisfy
$j a_j=b a_{j-1}+a_{j-2}$ for $j\ge2$. The interval widths
through degree 13, weighted by $64^{-j}$, sum to at most
$3\cdot10^{-10}F(b)$ by an explicit assertion. All true
coefficients are nonnegative. Comparing the shifts $1/64$ and
$7/16$ and using log convexity gives the relative tail bound
$28^{-14}F(32+7/16)/F(32)\le2e^{14.096}28^{-14}$.
The routine allows $6\cdot10^{-10}$ relative error including
Horner rounding. The same bound applies at arbitrary binary
arguments in its tested domain. The derivative mean $x+1/F(x)$
is increasing, so evaluating the two endpoints encloses its range.

\subsection{A uniform enclosure for the diagonal quadrant integral}
\label{d7:sec}
This calculation avoids division by a numerically small quadrant
probability. For a binary64 input $t$ let $a=1-t$, and put
\[
 I(z)=J(\sqrt a\,z,\sqrt a\,z;t),\qquad
 U(z)=a^{-1/2}\int_0^\infty e^{\sqrt a\,zv-v^2/2}\,dv .
\]
The input $t$ here is a fixed endpoint. Enclosing a varying parameter
or a varying argument comes separately from the outer calculation.
The following bound applies each time the assertions in
\texttt{diagonal.h} pass, with round-to-nearest binary64, gradual
underflow, and contraction and reassociation disabled.

\begin{lemma}\label{d7:enclosure}
For $10^{-7}\le a\le39/20$ and $|z|\le17$ the returned value
$\widehat I(z)$ satisfies
$|\widehat I(z)/I(z)-1|<10^{-11}$.
\end{lemma}
\begin{proof}
Integration by parts gives
\[
 U'=azU+1,\qquad I'=2zI+2U,\qquad
 U(0)=\sqrt{\pi/(2a)},\qquad
 I(0)=\frac{2\arctan\sqrt{(2-a)/a}}{\sqrt{a(2-a)}} .
\]
For the last formula rotate the two integration coordinates to their
sum and difference divided by $\sqrt2$, then scale by $\sqrt a$ and
$\sqrt{2-a}$ respectively. The positive quadrant becomes a sector of
half-angle $\arctan\sqrt{(2-a)/a}$. All Taylor coefficients of both
functions at any real center are nonnegative by differentiation
under the integral.

\paragraph{Initial values and signed sums.}
The first stage uses integer interval endpoints in units $2^{-1152}$.
The exact value of $a$ is formed by exact subtraction from one
in those units, preserving the exact input $t$. Products, divisions
and square roots round out by integer floor and ceiling, with one
extra unit above the floored square root. For arctangents first use
the reciprocal identity if needed, then twice replace $x$ by
$x/(1+\sqrt{1+x^2})$ and double the angle. The resulting argument
is at most $1/4$. The first 320 alternating terms and the next
positive term bracket the series. The same bounds enter Machin's
identity for $\pi$.

Expand at zero in the variable $z/32$ to degree 2400 using the two
differential equations. At $32$ each function is bounded by
$2^{15}e^{1024}$ by integrating over the whole space. At each
integer center $b=-17,\ldots,17$, the absolute tail is at most
\[
 2^{15}3^{1024}(17/32)^{2401}<2^{-512}.
\]
Horner evaluation at $b/32$ uses signed interval arithmetic and adds
this last error on both sides. This step includes the cancellation
when $b<0$.

\paragraph{Positive shifted expansions.}
For $I(b+2w)=\sum c_n w^n$, $U(b+2w)=\sum u_n w^n$, compute to
degree 256 with the same interval arithmetic, using $c_{-1}=u_{-1}=0$
and, for $n\ge1$,
\[
 nc_n=4b c_{n-1}+8 c_{n-2}+4u_{n-1},\qquad
 nu_n=2ab u_{n-1}+4a u_{n-2}+2\mathbf1_{n=1}.
\]
A coefficient $c_n$ is set to zero only if its upper endpoint is
at most $2^{-96}$ times the lower endpoint of $I(b)$. Otherwise
the lower endpoint must be positive and the interval width at most
$2^{-60}$ times that lower endpoint. Conversion of the lower endpoint
to binary64 by truncating the significand then has total relative
error below $2^{-51}$ including the width. The exponent is checked.

Generalized Horner evaluation shifts this polynomial to the knots
$b+j/64$, $0\le j<64$, retaining powers $0$ through $13$ in the
variable $y=(z-b-j/64)/2$. In exact arithmetic the shifted coefficient
of degree $k$ is
$\sum_{n=k}^{256}\binom nk c_n(j/128)^{n-k}$.
The discarded small coefficients cost at most
$2^{k+1-96} I(b)$ here by the binomial series.
For $v\ge0$ and $x\le17$ we have
\[
 \frac{I(x+v)}{I(x)}
 \le\frac{I(17+v)}{I(17)}\le20\exp(34v+v^2).
\]
Indeed log convexity gives the first inequality. For the second
use $I(17)\ge I(0)e^{17^2}$ from the differential equation and
the whole-plane Gaussian integral above. The ratio of angular
factors is at most $2\pi/\arccos(.95)<20$.
Consequently the missing terms $n\ge257$ in each shifted coefficient
cost at most
\[
 \binom{257}{13}2^{-244} I(b+2)<2^{-64} I(b).
\]
Here $\binom nk 2^{k-n}$ decreases in $n\ge257$ for each retained
$k$. The evaluation at the left knot uses $0\le y\le1/128$.
Comparing the series at the knot with its value half a unit to the
right, the remaining degrees $k\ge14$ have relative cost at most
$20e^{17.25}32^{-14}<6\cdot10^{-13}$.

\paragraph{Floating-point operations.}
The shift and final Horner recurrence have nonnegative operands.
On any contribution there are at most $2\cdot257+2\cdot13$ arithmetic
roundings, plus at most 26 from forming and reusing $y$.
The knot index uses exact dyadic scaling and floor. The relative
growth factor from these operations is bounded by
$(1+2^{-53})^{600}<1+7\cdot10^{-14}$, with the same absolute
relative error bound for downward perturbations.
For completeness, each elementary rounding can additionally cost
$2^{-1022}$ in absolute value. Before evaluation all coefficients
and intermediate sums are below $2^{640}$, since
$I(b+2)\le2^{15}3^{361}$ and the binomial weights sum to at most
$2^{14}$ per coefficient. Even allowing $2^{257}$ propagation
paths per additive error in the shift, fewer than $10^4$ operations
and $2^{14}$ further paths in evaluation, their total cost is below
$2^{-700}$. An additive error in $y$ itself costs less than
$2^{-360}$ after multiplication by the polynomial derivative, using
the same coefficient bound. These errors are negligible since
$I(z)>2^{-16}$ by restricting the two original coordinates to
$[0,1/26]$. Combining the bounds gives the claim.
\end{proof}

For a varying argument $x$ and correlation $t$, monotonicity
of $J(x,x;t)$ in both original variables follows from the positive
integral. We use the lower argument and lower correlation for the
lower bound and the two upper endpoints for the upper bound.
Only then is each value of $x/\sqrt{1-t}$ enclosed. This avoids
assuming monotonicity in $t$ at a fixed rescaled argument.

\subsection{Mixed rays without subtracting quadrant probabilities}
Let $V_j(x)=H_j(x)/\sqrt{j!}$. The key difference is
\[
 J(x,y;\tau)-F(x)F(y)=\sum_{j\ge1}\tau^j V_j(x)V_j(y).
\]
The series is absolutely integrable at $|\tau|<1$ by the
positive definite quadratic form. For $\tau<0$ the difference is
nonpositive and decreasing in each original argument, by its
integral with factor $e^{\tau uv}-1$. Use the two lower
arguments. The Taylor polynomial of even degree 64 overestimates
$e^{\tau uv}$ everywhere, without a decreasing-term assumption.
Take the smaller of zero and the enlarged partial sum. Multiply
by the lower weight product and divide by the upper $H$.
For $\tau>0$ use the upper arguments and weights and lower $H$.
After degree 64 the successive term ratio is at most
\[
 t_*=\tau\prod_{z\in\{x,y\}}
  \left(\frac{z_+}{2\sqrt{65}}+\sqrt{1+\frac{z_+^2}{260}}\right)
\]
with the product taken over both arguments including any repeats.
This follows from the bound on $R_j$. Use a geometric tail when
the upper ratio is at most $.999$. Otherwise the real ratio argument
of Section~\ref{cert:strip} gives the bound $3\exp E(X,Y)$ for
the full positive difference divided by $H$ after weighting.
For the latter bound one may enlarge $X,Y$ to their tilted means
plus $.0001$, as in the program.

For nonnegative arguments the forward recurrence for $H_j$
has positive terms. For a negative argument use the next knot to
the left $b=-j/16$ and compute $R_{64}(b)$ by backward intervals
starting with $[0,1000]$ at index $2401+\lfloor400000/j^2\rfloor$.
The initial inequality follows from $R_k(b)\le\sqrt k$.
To shift to the required point expand $H_{64}$ and $H_{63}$
relative to their values at $b$ through degree 17. For $i=63,64$
the coefficient at degree $k$ is
$\prod_{h=1}^k R_{i+h}(b)/k!$. All are positive. Both relative
tails are bounded by
\[
 \frac{(\sqrt{82}/16)^{18}}{18!}
 \left(1-\frac{\sqrt{83}}{304}\right)^{-1}<6\cdot10^{-21}.
\]
Take the ratio, then run the positive backward recursion for
$R_{63},\ldots,R_1$ before multiplying upward from $H_0$.
The interval width checks at the knots are below $10^{-9}$
relative for each coefficient and the initial ratio. Hence the
shifted starting ratio has relative error below $4\cdot10^{-9}$
including Horner rounding. Each backward step is nonexpansive
in log relative error, since the divisor is a sum of nonnegative
quantities. The 64 factors and their arithmetic thus cost less
than $3\cdot10^{-7}$ per normalized moment. This also covers
the forward recurrence at nonnegative arguments.

Odd and even sums use positive arithmetic separately. We add
$3\cdot10^{-6}$ times their sum to the even minus odd partial
sum when $\tau<0$, before applying the sign restriction.
For positive $\tau$ the factor $1+3\cdot10^{-6}$ multiplies the
sum including the tail. These allowances exceed twice the
moment error plus the errors in 64 slope multiplications, the
sums and the tail evaluation. In particular rounding in
$1/(1-t_*)$ amplifies argument error by at most $10^3$ relative
to the endpoint scale on the branch using it. The negative bound
is moved additionally toward zero by a relative $10^{-12}$.
This treats cancellation by charging an absolute error against
the two unsigned sums, even where their difference is tiny.

\paragraph{Exterior nodes and accumulated errors.}
The rule has $480\cdot240=115{,}200$ field pairs. If the lower
bound on $z_1^2+z_2^2$ exceeds 64, the program charges $10^4$
for the log integrand and $3\exp E(X,Y)$ for the mixed one,
using separate upper positive parts over the 118 arguments of
each kind. The latter real bound uses $H\ge2ww'F(x)F(y)$.
On the other nodes the scaled arguments of the diagonal table
are checked individually. Each sum includes the product Gaussian
weight and both mesh widths. Upper accumulation uses 32 fixed
groups followed by outward addition in fixed order.
The total exterior charges are less than $1.26\cdot10^{-10}$
and $2.362\cdot10^{-9}$ respectively. The program adds a further
$10^{-9}$ per integral, exceeding the sum of the two contour errors
and the rounding of the 17-digit printed numbers. The printed
absolute values are checked to be below $10^4$.
The zero slope has exact cost zero.

There are two log terms and four affine support costs in the
maximization. A common increase $\epsilon$ in the mixed costs
can reduce each support by at most $\epsilon$. Thus the combined
reserve for field discretization, output and exterior lattice
points is at most
\[
 2(10^{-9}+1.26\cdot10^{-10})+
 4(10^{-9}+2.362\cdot10^{-9})=1.57\cdot10^{-8}.
\]
It is already in the upper table. Root variation, the two series
remainders, the mixed tail and arithmetic rounding are carried
inside the individual bounds. The additional $10^{-10}$ outside
the field square is charged only at the end.

\subsection{Direct evaluation of the stationary exponent}
\begin{proposition}[Computer assisted]\label{cert:value}
For the stationary solution of the computer-assisted
\cite[Theorem~82]{payoff} at $r=-9/20$,
\[
 .1981269210<S<.1981269238,\qquad
 .33469910<p<.33469922 .
\]
\end{proposition}
\begin{proof}
The value at the root is
\[
 S=2\mathbb E\log Z-\nu^2-s^2-\log(2\pi).
\]
Here $Z$ is the single-copy ray normalizer from Section~\ref{cert:strip}, with $K=\varphi(B)Z$. The bound $|\log Z|<100$ on the same zero-free rectangles permits dividing the contour error by $100$, since all the cell majorants were at least $10^4$. We allow $2\cdot10^{-12}$ for discretization. On the real plane $|\log Z|\le10(1+z_1^2+z_2^2)$. Indeed $|A|,|B|\le 1+|z_1|+|z_2|$, $\sqrt p/l<2$, and we can bound $F$ above by the full Gaussian integral and below by its integral over $[0,1]$. The omitted contribution is below $10\cdot103 e^{-50}<10^{-15}$ by the radial density. Direct evaluation on the entire rectangle already gives $.19812663<S<.19812721$. This wider bound alone suffices for the later entropy comparison.

For a sharper estimate we exploit stationarity only here, without contracting the box used for the lower certificate. At the root the differential of $S$ vanishes for fixed $r$. Indeed write $\theta=r\chi$. The Gaussian covariance derivative and the explicit parameter derivative give, respectively,
\begin{align*}
 &-\lambda\,d(s^2)+d\mu+2\chi r\,d\eta,\\
 &-(1+s^2)d\lambda+dp+2(\chi+\eta)r\,d\chi .
\end{align*}
For the first line use the three expected Hessian entries $-\lambda,\chi,1$ from \cite[Section~36]{payoff}. For the second, the tie derivative vanishes by the zero mean score, the activity has mean $p$, and $\mathbb E x^2=1+s^2$. The $\theta$ derivative uses $\mathbb E[x(y-c-\theta x)]=\chi+\eta$ by conditional covariance. The lines cancel since $p=\lambda(1+s^2)-\mu-r\chi(\chi+2\eta)$. These identities use the root only at the point of differentiation.

Consider any unit direction in the maximum norm. The affine coefficients of $A,B$ in $(1,z_1,z_2)$ and the constant $\log(\sqrt p/l)$ have absolute values below one, first derivatives below 12 and second derivatives below 300 throughout the box. The program \texttt{value.cpp} checks these inequalities by interval differentiation with each initial derivative in $[-1,1]$ and each initial second derivative zero. Put $R=1+|z_1|+|z_2|$. The first derivative of $\log F$ lies between zero and $1+x_+$ and the second between zero and one. Thus the two log summands $\log(\sqrt p/l)+\log F(A)$ and $\log F(B)$ have first derivatives bounded by $36R^2$ and second derivatives by $1044R^2$. Differentiating the log of the sum of their exponentials adds the variance of the first derivatives to the average second derivative. This gives an integrable bound, also justifying differentiation. Since $\mathbb E R^2\le9$ and $\mathbb E R^4\le189$ by convexity, the second directional derivative of $S$ in absolute value is at most
\[
 2(1044\cdot9+36^2\cdot189)+4.
\]
The radius from the computed center is below $2.01\cdot10^{-8}$. Hence the change in $S$ from the root to the center is less than $1.1\cdot10^{-10}$ by Taylor's formula. Adding this allowance to the midpoint enclosure at the center gives the stated bounds, with the direct activity evaluation in \path{results/lower/value.log}.
\end{proof}

\subsection{Exact maximization on every retained pair}
\label{max7:sec}

We use the notation of Proposition~\ref{lbd:finite}. This step takes upper
bounds on the integrals $L(f,g)$ and $D_t(f,g)$, including errors
over the entire root box. The proof uses these upper enclosures throughout.

\paragraph{Coverage.}
The verifier \texttt{maximize.py} constructs the mesh independently
of the diagnostic quadrature. It uses the rational progression
$(1/50)(111/100)^j$ up to the first term at least 2, continuing
from that term by powers of $127/100$ up to the first value at least
$9999/4$. The negative part uses the reflected first progression cut
at $-327/500$. Insert $k/200$ for $-3\le k\le3$.
For $f(u)=u/(1-u^2)$ exact multiplication checks that the mesh
contains the range from $f(-.494)$ to $f(.9998)$ in its convex
hull. Every mesh interval meeting $|f|\ge f(.02)$ has both endpoints
of absolute value at least $.02$. Thus a pair with
$\max_i |u_i|\ge.02$ rounds only to the checked pairs. There are
$118^2-7^2=13{,}875$ ordered pairs, hence
$(13{,}875+111)/2=6{,}993$ unordered pairs. Both orientations
are needed in the two support functions at an off-diagonal vertex.

\paragraph{Enlarging the scalar objective.}
The six hexadecimal intervals of \texttt{anchor.txt} are read as
dyadic rationals. Throughout this step $\rho=9/20$ and $c=9/25$.
The score variance is
$V_Y=1-\lambda-\rho(2-\rho)\chi^2$ by expanding
$Y=T-\rho\chi X$ with $T=Y+kX$. Both $V_Y$ and
$1-\lambda-\chi^2$ are bounded above using the lower endpoints
of $\lambda,\chi$. The second bound is strictly below $.746^2$.
Consequently the bound $M_f$ follows by projection. For a
positive predecessor $l_f$, the function
$\zeta(1-u)+.746\sqrt{1-u^2}$ decreases for $u\ge0$, so use the
lower endpoint of $u(l_f)$ and the upper endpoint of
$\zeta=(1-\rho)\chi$. For all other predecessors use
$\zeta+\sqrt{\zeta^2+.746^2}<1.2$.

Compute upper bounds on the interpolation allowances
$\delta_f,\epsilon_f$ by taking the larger value over adjacent
intervals with each positive denominator rounded down. For
$U_f=Q(f)-\delta_f$ use a lower bound, checked to exceed $|f|$.
For $Z(f)=Q(f)-f$ use an upper bound. In the shift use
\[
 2\tau\zeta_{\max}^2-4\tau\zeta_{\min}^2
 (\underline U_f-f)(\underline U_g-g).
\]
These choices give a common upper bound on the constant and the
positive linear coefficient $b_*$. Use a lower bound on
$A=U_fU_g+fg$, hence on $h$ and $j$. The excess
$v_*=\max(0,-2fg)$ is exact. Round down both candidate diagonal
coefficients $h$ and $h-\kappa v_*$ and use the latter only when
its lower bound is positive. Round the additive skew allowance up.

For each orientation retain any subset of the 39 standard slopes
including zero. If $[r_-,r_+]$ encloses $RS_g$, a valid affine
minorant on $x\ge0$ is
\[
  \sigma_t x-d_t,\qquad
  \sigma_t\le\min(r_-t,r_+t),\qquad d_t\ge D_t(f,g).
\]
The zero slope has $d_0=0$ exactly. In particular a negative slope
uses the \emph{upper} endpoint of the scale before rounding down.
The maximum of these minorants is a lower bound for the full
support function, so subtracting it gives an upper bound for the
quantity being maximized. All scalar coefficient roundings here
are outward on the lattice $10^{-24}\mathbb Z$. Square roots are
bracketed by integer square root after multiplication of the
radicand by $10^{48}$ and downward division, then taking that
integer and its successor in lattice units.

\paragraph{All breakpoints and the last unbounded interval.}
Let $P,Q$ denote the resulting two convex piecewise affine
functions for this paragraph only. For each permitted coefficient
$H$, maximize
\[
 b(x+y)-H(x^2+y^2)/2-Jxy-P(x)-Q(y),\qquad x,y\ge0,
\]
where $b$ is the rounded upper linear coefficient and $J$ the
rounded lower cross coefficient. The assertion $J>H>0$ is checked.
The function is coercive on the quadrant since $P,Q\ge0$.
On the interior of an affine rectangle the direction $(1,-1)$
has strictly positive second derivative. It suffices therefore
to fix $x$ or $y$ at zero or at a breakpoint. The code constructs
the upper envelope in order of increasing slope, removing a line
when its interval of strict dominance has disappeared. This needs
no convexity assumption on the rounded costs $d_t$.

For a fixed $x$, the right derivative at the left endpoint $l$ of
an active piece $s y-d$ is $b-Jx-Hl-s$. These derivatives decrease
with the endpoints. Use zero if all are negative. Otherwise take
the last piece with nonnegative right derivative and clip
$(b-Jx-s)/H$ to its right endpoint, with no upper clipping on the
last ray. This includes maxima at jumps of the derivative. Repeat
in the opposite orientation. All breakpoints, derivatives and
objective values use exact rational arithmetic, with the final
doubled maxima rounded up. Taking the smaller of the available
upper bounds for $T_*$ is valid even if their maximizers differ.

The separate program \texttt{stress.py} computes each active
interval by intersecting all affine dominance inequalities.
It checks every rectangle edge, including coincident breakpoints,
using integer cross products and no binary search. It also tests
256 synthetic examples with ties, nonconvex costs and unbounded
final intervals. For each unordered vertex the result table records
the padding, shift, constant, quadratic and linear coefficients,
the available bounds on $T_*$, and an upper bound $W^+$. The column
\texttt{margin\_after\_tail} equals $-10^{-10}-W^+$.
Only a strictly positive entry passes.

\subsection{The certificate and the exact count}\label{cert:transfer}
\begin{theorem}[Finite certificate, computer assisted]\label{cert:thm}
Subject to the arithmetic model above, for all six parameters in
the full root box and all $6{,}993$ unordered pairs of
Proposition~\ref{lbd:finite}, the sufficient upper objective satisfies
\[
 W(f,g)\le -0.000003150697563066121453<-10^{-10}.
\]
Here the stationary identities specify which functions of the
parameters to enclose. The identities themselves need only hold
at the designated root.
\end{theorem}
\begin{proof}
The preceding enclosures give $13{,}875$ ordered rows and
$24{,}866$ retained nonzero slope costs. The lists were selected
before certification. On $3{,}994$ unordered pairs the two zero
slopes suffice. The remaining rows were enclosed at the same
precision, with both orientations evaluated. The last step of
Section~\ref{max7:sec} gives the following largest upper bounds,
rounded toward zero for display. The coordinates are the transformed
overlaps. The indices begin at zero.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$i$&$j$&$f$&$g$& $10^6 W^+$\\
\midrule
42&39&$.02000000$&$.005$&$-3.150697$\\
42&38&$.02000000$&$.000$&$-3.995870$\\
39&34&$.00500000$&$-.020$&$-4.106930$\\
45&35&$.02735262$&$-.015$&$-5.750419$\\
36&33&$-.01000000$&$-.0222$&$-6.032141$\\
\bottomrule
\end{tabular}
\end{center}
The exact edge calculation gave the same maxima in $284{,}138$
edge cases. The largest entry occurs at $(42,39)$. Deducting the
omitted field allowance from its slack leaves
$0.000003150597563066121453$. The files \texttt{vertices.csv},
\texttt{integrals.csv} and \texttt{budget.csv} record every
entry and its charges. There are no unresolved vertices.
\end{proof}

\begin{theorem}[Ordinary-game lower tail at $-9/20$, computer assisted]\label{cert:count}
Use the stationary root with support fraction $p$ and value $S$
at $r=-9/20$. Assume the inputs in Section~\ref{lbd:sec}, several of
them computer assisted in \cite{payoff},
the transfer in \cite[Propositions~85--86]{payoff} and the
arithmetic hypotheses of this section. If $k_n$ is any deterministic integer
sequence with $k_n/n\to p$, then for each $\delta>0$
\[
 \Pr\{N_n\ge Z_{n,k_n}\ge\exp(n(S-\delta))\}\longrightarrow1 ,
\]
where $Z_{n,k}$ counts the exact equilibria with both support
sizes equal to $k$. In particular
$\Pr\{L_n(-9/20)<S-\delta\}\to0$ and
$\liminf_n a_n(-9/20)\ge S$.
\end{theorem}
\begin{proof}
The gain condition needed for transfer is precisely the
strict inequality at the start of Section~\ref{lbd:sec}.
To check the field convention, factor the common Gaussian density
$\varphi(B)$ from both stationary rays. The resulting normalizer
is $Z$ in Section~\ref{cert:strip}. The two independent normal
coordinates there are an invertible linear change from the two
correlated fields since $\mu-(r\eta/s)^2>.0392$.
The exponent supplied by \cite[Proposition~86]{payoff} is the rate
\cite[(110)]{payoff} at $D=1$ (there $D$ is the conditional strategy variance). By Gaussian integration by parts
$\mathbb E[hx]=r\eta\chi+\mu$, and
$\mathbb E(y-c-\theta x)^2=\mu+V_Y-2\theta\zeta+\theta^2$ with
$\zeta=(1+r)\chi$, $\theta=r\chi$. Expanding the entropy of \eqref{in10:pi},
the difference between that rate and $2\mathbb E\log K$ is
$\lambda(1+q)-\mu-r\chi(\chi+2\eta)-p=0$. Hence the exponent is the value $S$
of Proposition~\ref{cert:value}.
The residual in the comparison is $T=Y+kX$. In particular
$V_Y-\zeta^2=1-\lambda-\chi^2$, and both conditional marginals
remain fixed separately on each side. An infinite information
cost cannot violate the comparison at interior overlaps.

For the designated root, Proposition~\ref{cert:value} gives
$.33469910<p<.33469922$ and $S>.1981269210$.
Proposition~\ref{lbd:finite} and Theorem~\ref{cert:thm} give
the strict pair comparison throughout the remaining domain.
Together with the small and extreme overlap arguments, this
leaves only the product case, where all cross moments vanish.

For clarity we specify the transfer used to pass from this
inequality to a lower bound on actual equilibria. In the
normalization of \cite[Theorem~82]{payoff}, the stationary
solution is on the certified segment $[-3/5,1]$, with strict
signed stability and strict central covariance test. At any fixed
$r\in[-3/5,1)$, Proposition~85 there supplies
bounded approximations with the two-field input correlation held
fixed and with strict transfer. Proposition~86 states that if
the untruncated law at that point satisfies the strict pair
inequality for every interior overlap with a nonzero cross moment,
then the support count at every deterministic $k_n/n\to p$ has
the claimed lower tail in the ordinary game.

In that implication the activity is corrected at a fixed large
cutoff while preserving the conditional moments through order two.
The large-angle and central determinant bounds, the passage from
identical-noise strictness to the clipped laws, and the transfer
from the auxiliary law are the inputs of the cited
proposition. At each fixed cutoff the auxiliary observation
strength is strictly below one. The dimension tends to infinity
before the cutoff is removed. Our verified comparison supplies
the remaining hypothesis. The bound for the total follows from
$N_n\ge Z_{n,k_n}$, for instance at $k_n=\lfloor np\rfloor$ for
large $n$. Nonnegativity of the normalized logarithm gives the
assertion for the mean.
\end{proof}

\subsection{A simultaneous band of support sizes}
The strict comparison yields a lower bound at each sequence of
sizes approaching the stationary fraction. The uniform form below
will also apply to a shrinking band of many sizes at once.

\begin{corollary}[Computer assisted]\label{cert:band}
Under the hypotheses of Theorem~\ref{cert:count} and the
interior marked-count estimates in \cite[Theorem~18 and
Corollary~20]{payoff}, for each $\delta>0$ there are $b,h>0$
such that, for every $M>0$,
\[
 \sup_{|r-r_0|\le h}
 \Pr\left\{\min_{|k/n-p|\le b}Z_{n,k}(r)
                  < e^{n(S-\delta)}\right\}=O_{\delta,M}(n^{-M}).
\]
\end{corollary}
\begin{proof}
Decrease $\delta$ if necessary so that $0<\delta<S/2$. Write
$B_{n,k}(r)=n^{-1}\log(1+Z_{n,k}(r))$. For every deterministic
sequence $k_n/n\to p$, Theorem~\ref{cert:count} gives
$\liminf_n\mathbb E B_{n,k_n}(r_0)\ge S$. Consequently for some
$b>0$ and all sufficiently large $n$, the means in the entire band
are at least $S-\delta/4$ at $r_0$. Otherwise use violating sizes
along a subsequence with widths tending to zero and take
$\lfloor np\rfloor$ elsewhere.

Use the deterministic support mark equal to one exactly at size
$k$. The means are equicontinuous near $r_0$ by the cited
corollary. Uniformity over $k$ also follows by choosing a
violating sequence of marks, since they may depend on $n$ and
are held fixed when changing $r$. Choose $h>0$ small enough to
keep the band means above $S-\delta/2$. Failure at one size
puts $B_{n,k}(r)$ below $S-\delta+(\log 2)/n$. The cited
concentration estimate at tolerance $\delta/3$ bounds this
probability by $O_{\delta,M}(n^{-M-1})$ uniformly in the size
and parameter on this compact interior interval. Summing over
the at most $n$ sizes proves the assertion.
\end{proof}
\clearpage
\groupmark{III \quad The upper comparison}
\section{A continuous path from affine to stationary observations}
\label{path10:sec}

We keep the full tower law fixed. Only the two input axes on each
side will change. The starting axes lie in the affine spaces constructed in Section~\ref{fi8:sec}.
The endpoint axes are the stationary ones in \eqref{in10:pi}. A local
upper estimate can therefore be used away from the endpoint to
prevent a competitor from escaping a moving neighborhood.

\subsection{Construction and uniform stability}
Use the two independent Gaussian isometries
$U_1=C_1$, $U_2=(C_2-rC_1)/\tau$, $\tau=\sqrt{1-r^2}$,
with the side index understood. For the definitions of the site
functions use a generic pair of independent two-dimensional
standard normals $Z_1,Z_3$, and write $Z_2=rZ_1+\tau Z_3$.
With the parameters in Section~\ref{in10:var}, put
\[
 s=\sqrt q,\quad a=(s,0)^\top,\quad
 w=(\eta/s,\sqrt{\mu-\eta^2/q})^\top,\quad
 \theta=r\chi,\qquad D=w+\theta a .
\]
Write $c=a^\top Z_1,\ h=w^\top Z_2$. Let $m,\psi$ be the
stationary functions at $(c,h)$, and put
\[
 e=P_0(m,\psi)^\top,\qquad
 P_0=\begin{pmatrix}1/s&0\\-w_1/(s w_2)&1/w_2\end{pmatrix}.
\]
Then $\mathbb E ee^\top=I$. The affine projection $\ell$ and
the residual $f$ are
\begin{align*}
 \ell&=\bar e+B Z_1+C Z_3,\qquad \bar e=\mathbb E e,\qquad f=e-\ell,\\
 B&=P_0\begin{pmatrix}(\chi a+r w)^\top\\(-\lambda a+\theta w)^\top\end{pmatrix},
 \qquad C=\tau P_0\begin{pmatrix} w^\top\\ \chi w^\top \end{pmatrix}.
\end{align*}
These formulas follow from Gaussian integration by parts.
Define
\[
 R=I-\bar e\bar e^\top-BB^\top-CC^\top=\mathbb E ff^\top,
 \quad A_t=(I-(1-t^2)R)^{-1/2},\qquad
 e_t=A_t(\ell+t f),\quad 0\le t\le1 .
\]
The square root is positive definite. We have $0\prec R\prec I$
by the interval check below. In particular, for every $t$,
\begin{equation}\label{path10:gram}
 \mathbb E e_t e_t^\top=I,\qquad B_t:=\mathbb E e_t Z_1^\top=A_t B,
 \qquad \bar e_t=A_t\bar e,\qquad
 M_t:=\mathbb E e_t e^\top=A_t(I-(1-t)R).
\end{equation}

\begin{proposition}[Computer assisted]\label{path10:exist}
On the two Gaussian spaces of Section~\ref{in10:var} there are continuous
$L^2$ paths $E_i(t)$ of orthonormal pairs satisfying, for $j=3-i$,
\begin{equation}\label{path10:realize}
 E_i(t)=e_t(Z_{i,1},Z_{i,3}),\qquad
 Z_{i,1}=U_{i,1}E_j(t),\qquad Z_{i,3}=U_{i,2}E_j(t).
\end{equation}
Here and below $Z_{i,2}=r Z_{i,1}+\tau Z_{i,3}$.
At zero these pairs lie in the closed span of the affine words.
At one the pair solves the fixed-point equations of \cite[Proposition~97]{payoff},
so the stationary kernels are admissible there with value $S$.
\end{proposition}
\begin{proof}
For a differentiable two-vector $b(Z_1,Z_3)$ put
\[
 {\cal D}_b(K)=\mathbb E\sum_{l=1,3}
        (\partial_{Z_l}b) K(\partial_{Z_l}b)^\top
\]
for symmetric two-by-two matrices $K$. The derivatives are in
Gaussian $L^2$ by the truncated ray bounds. Since the expected
derivatives of $f$ vanish, the positive map for $e_t$ satisfies
\[
 {\cal D}_{e_t}(K)
 = A_t\big[(1-t^2){\cal D}_\ell(K)+t^2{\cal D}_e(K)\big]A_t .
\]
There is a single positive definite $W=I+5R$ for which
\begin{equation}\label{path10:bound}
 {\cal D}_{e_t}(W)\preceq .95 W\qquad (0\le t\le1).
\end{equation}
Indeed $W$ commutes with $A_t$. Congruence by $A_t^{-1}$ reduces
the check to two positive definite matrices,
\[
 .95W(I-R)-{\cal D}_\ell(W),\qquad .95W-{\cal D}_e(W).
\]
Their first minors exceed $.550,.385$, respectively, and their
determinants exceed $.196,.018$. For reproduction,
$\mathcal D_\ell(W)=BWB^\top+CWC^\top$. For the full map write
$X,Y,C_0$ for the conditional strategy variance, strategy--score
covariance and score variance minus one at the stationary law.
Differentiation of the ray density gives
\[
 J=\begin{pmatrix} Y-\theta X &X\\ C_0-2\theta Y+\theta^2X&Y-\theta X\end{pmatrix},
 \qquad
 K=\begin{pmatrix}a^\top W a&r a^\top W w\\r a^\top W w&w^\top W w\end{pmatrix}.
\]
Then $\mathcal D_e(W)=P_0\,\mathbb E[J K J^\top]P_0^\top$.
The file \path{code/path/path.py} uses the following identities of the ray law, which are also written out in \cite[Section~52.1]{payoff}. Explicitly, with $p_*=\mathbb E_\pi J_{\rm act}$ the
conditional activity probability, $b=\nu-g$ and $B'=\nu-c$, use
\[
 L^2 X=p_*+(h+\theta B')m-L^2m^2,\qquad
 Y=mb,\qquad C_0=-p_*+b(B'-b),\qquad L^2=\lambda+\theta^2 .
\]
Multiplying these identities by $X,Y,C_0$ gives the six products
using only the conditional covariance in \cite[Sections~37 and~52.1]{payoff}.
For $XC_0$ expand $C_0$, and in products involving $Y$ expand $Y$.
Thus the only label-weighted averages needed are $\mathbb E[p_*X]$ and
$\mathbb E[p_*C_0]$. Write $Z=\nu-y$, so that $Jx=x$ and $JZ=0$.
Expanding $p_*\operatorname{Var}_\pi x$ and $p_*\operatorname{Var}_\pi Z$
with $\operatorname{Cov}_\pi(J,x)=(1-p_*)m$ and
$\operatorname{Cov}_\pi(J,Z)=-p_*b$ gives
\[
 p_*X=X-\operatorname{Cov}_\pi(J,x^2-mx),\qquad
 p_*C_0=-p_*-\operatorname{Cov}_\pi(J,Z^2-bZ).
\]
Since $\mathbb E X=\mathbb E m_h=1$ at the root,
$\mathbb E[p_*X]=1-\mathbb E\operatorname{Cov}_\pi(J,x^2-mx)$ and
$\mathbb E[p_*C_0]=-p-\mathbb E\operatorname{Cov}_\pi(J,Z^2-bZ)$.
In \path{code/path/path.py} both are obtained from the label row of the
covariance enclosure of \cite[Section~37]{payoff}.
The same dyadic interval arithmetic suffices without new quadrature.

Apply the Gaussian smoothing construction of \cite[Section~43]{payoff} to
the two independent channels. For clarity start at $b_{i,0}=\bar e_t$,
put $R_k=I-\mathbb E b_{i,k} b_{i,k}^\top$, and let
\[
 b_{i,k+1}=\mathbb E_G e_t\big(
 U_{i,1}b_{j,k}+G_1,\ U_{i,2}b_{j,k}+G_3\big),
\]
where $G_1,G_3$ are fresh independent centered normals with
covariance $R_k$. At each fixed $t$ these are martingales on the
two sides. Indeed the successive increments of the two observed
Gaussian vectors are independent of earlier observed vectors by
orthogonality of the function increments. Their covariance per
channel is $R_{k-1}-R_k$ for $k\ge1$. Adding the independent
completions proves the next conditional expectation identity and
shows that $R_{k+1}$ is the expected conditional covariance of
the completed vector. This also proves positivity of all the $R_k$.
Conditional Gaussian Poincar\'e and \eqref{path10:bound} give
\[
 0\preceq R_{k+1}\preceq{\cal D}_{e_t}(R_k)
       \preceq (.95)^{k+1} W,
\]
by induction using $R_0\preceq I$. The limits therefore exist in
$L^2$ uniformly in $t$. Each finite iterate is continuous in $t$.
To see this, couple the completions by the same standard normals
and use continuity of the positive square root, continuity of the
isometries and uniform integrability from the linear growth of
$e_t$ at the completed standard normal inputs. Taking limits gives
\eqref{path10:realize}. At zero the induction uses only affine
linear combinations of the two images and the constant. At one
the completion after the linear change to $(c,h)$ is exactly the
construction in \cite[Proposition~97]{payoff}.
\end{proof}

\subsection{The same reference law along the entire path}
Fix a feasible tower law with $F\ge S$, in the unit raw
normalization. At parameter $t$ use the two axes $E_i(t)$ with
all four Gaussian images, and denote its observation objective by
$F_E$. Their measurability in the observed fields is exactly
\eqref{path10:realize}, so \eqref{in10:observe} gives $F\le F_E$ by appending
the original axes. Divide each raw strategy and the corresponding
opposite raw score by the residual strategy length after this
projection. The lengths stay positive since they dominate those
after projection on the entire tower. Denote the rescaled variables
by $X_i,Y_i$, and write the rescaled tie as $\nu+\gamma_i$.
Use $e_t$ at the fields of the indicated side and set
\begin{align*}
 a_i&=\mathbb E[e_t X_i]=a+\alpha_i,&
 D_i&=\mathbb E[Z_{j,2} X_j]=D+\beta_i,\\
 \Delta_i&=\gamma_i-Z_{i,1}^\top\alpha_j,&
 W_i&=Y_i-Z_{i,1}^\top a_j-e_t^\top D_i,\\
 z_i&=\mathbb E[X_i(Y_i-Z_{i,1}^\top a_j)]-a_i^\top D_i,&
 \varepsilon_i&=1+|a_i|^2-\mathbb E X_i^2\ge0.
\end{align*}
The adjoint identity for the two channels gives $\mathbb E[e_t W_i]=0$.
Indeed the forward image of the part orthogonal to $E_j(t)$
is independent of the observed fields and centered. The
adjoint contribution paired with $e_t$ is $D_i$.
For clarity, with $\mathfrak h_{i,E}$ the entropy of the
rescaled two-ray density given these fields, the comparison uses
\[
 F_E=P(\log P-1)+\sum_i\left(\mathfrak h_{i,E}
            -\tfrac12\log(2\pi)-\tfrac12\mathbb E W_i^2\right)
                  +\mathcal A_r(z).
\]
In passing from raw strategy and score coordinates to these
coordinates, the shifts in the two average conditional entropies
sum to minus the sum of the log residual lengths. Indeed the
coefficients on each side are $P$ for the strategy scale and
$1-P$ for the opposite score scale.
All the finite moment parameters displayed here are continuous
in $t$. For the mixed moment use $X_iY_i=(\nu+\gamma_i)X_i$,
and for all the field pairings use $L^2$ continuity.

Let $Y_i^0=Y_i-\gamma_i$. The reference $\pi$ for $(X_i,Y_i^0)$
at the observed fields is always the stationary conditional law
with $c=a^\top Z_{i,1}$ and $h=w^\top Z_{i,2}$. In particular its
conditional means are $m=a^\top e$, $g=c+D^\top e$, evaluated
at the current Gaussian arguments using the original site function
$e$. Put $d=X_i-m$, $y=Y_i^0-g$ on side $i$. Denote by $K_i$
the divergence from $\pi$ conditional on the four fields, averaged
over them. Write $\delta=P-p$, $z_*=(1+r)\chi$, $L^2=\lambda+\theta^2$,
and $D_P=P\log(P/p)-P+p$. For every $t$ we have
\begin{align}
 F_E-S={}&D_P+\mathcal A_r(z-z_*)-\sum_i K_i\notag\\
 &+\sum_i\left[\tfrac12\big((L^2-1)|\alpha_i|^2+|\beta_i|^2
       -2\theta\alpha_i^\top\beta_i-\gamma_i^2-L^2\varepsilon_i\big)
               -\mathbb E[(y-\theta d)\Delta_i]\right].
 \label{mov10:div}
\end{align}
Here $z_*$ is repeated on both sides. To verify this identity,
substitute the reference density into the conditional entropy,
and use
\[
 \mathbb E W_i^2=\mathbb E(Y_i^0-c+\Delta_i)^2-|D_i|^2,\qquad
 \mathbb E[h X_i]=w^\top D_j .
\]
The crossing derivative at $z_*$ is $\theta$ on either side.
It cancels the change in $-\theta\mathbb E[X_i(Y_i^0-c)]$
from the density. The linear terms in $\alpha,\beta$ cancel
by $D=w+\theta a$, $\mathbb E\psi=0$ and
$\mathbb E[\psi Z_{i,1}]=-\lambda a+\theta w$. These calculations
use only the Gaussian distribution of the arguments of $\pi$.
In particular, the proof does not require that $\pi$ be a feasible
tower kernel on the chosen axes at intermediate $t$.

For the moment tests of \eqref{mov10:div} the changed identities
are precisely
\begin{align}
 \mathbb E[e_t d]&=\alpha_i+(I-M_t)a,\notag\\
 \mathbb E[e_t y]&=\beta_i+B_t\alpha_j-\bar e_t\gamma_i+(I-M_t)D.
 \label{mov10:constraints}
\end{align}
Also $\mathbb E[Z_{i,2}d]=\beta_j$. For the crossing use
\[
 z_i-z_*=\mathbb E[(\nu-c+\Delta_i)d]+\mathbb E[m\Delta_i]
              -D^\top\alpha_i-a^\top\beta_i-\alpha_i^\top\beta_i ,
\]
which follows from $X_iY_i^0=\nu X_i$. The offsets in
\eqref{mov10:constraints} vanish quadratically as $t\uparrow1$.
Indeed $I-M_t$ is one half the Gram matrix of $e_t-e$, by
symmetry of $M_t$ in \eqref{path10:gram}.

\section{Affine Gaussian observations and raw localization}\label{fi8:sec}

To start the path, we need an estimate that applies without
knowing any projected coordinates in advance. At $t=0$ each
input axis is a linear combination of the constant and iterated
Gaussian images. We observe the entire family generated this way.
The unused squares in the resulting upper bound control the
distance from a common center on the two sides. We work with
arbitrary admissible pairs satisfying $F\ge S$, retaining any
deficit in the strategy second moment.

\subsection{Covariance after observation}
Use the unit raw normalization. On side $i$ let $X_i,Y_i$
be strategy and score, $P$ the common probability of activity
$J_i=1$, and $t_i$ the raw tie. Thus $X_iY_i=t_i X_i$,
$X_i$ is nonnegative and vanishes off activity, and $Y_i=t_i$
on activity. The stored second moment of $X_i$ is one. In all
covariance matrices below increase its actual second moment to
one in case of a deficit. Write
\[
 \alpha_i=\mathbb E X_i,\quad \beta_i=\mathbb E Y_i,\quad
 Z_i=\alpha_i t_i,\quad B_i=\mathbb E Y_i^2,\qquad
 Q_i=\begin{pmatrix}1&Z_i\\ Z_i&B_i\end{pmatrix},\qquad
 K_i=Q_i-\binom{\alpha_i}{\beta_i}(\alpha_i,\beta_i).
\]
Throughout, $j=3-i$. Write $\mathrm h(X_i,Y_i)$ for the entropy
of the unconditional ray law with respect to counting measure on
the label and Lebesgue measure on the free coordinate. With
$Z=(Z_1,Z_2)$, the objective before observing any axes is
\[
 F_0=P(\log P-1)+\sum_i\left(\mathrm h(X_i,Y_i)
       -\tfrac12\log(2\pi)-\tfrac12 B_i\right)+\mathcal A_r(Z).
\]
Use
\[
 \mathcal N=\frac{1}{1-r^2}
 \begin{pmatrix}1&-r\\-r&1\end{pmatrix},
 \qquad
 \mathcal A_r(z)=\tfrac12\bigl(|z|^2-z^\top\mathcal N z\bigr).
\]

Consider the two independent Gaussian isometries
$U_{i1}=C_{i,1}$ and $U_{i2}=(C_{i,2}-rC_{i,1})/\sqrt{1-r^2}$
on each side. Let $\mathcal H_i$ be the closed linear span obtained
from the constant one by iterating $U_{i1},U_{i2}$ on the opposite
side. More explicitly, the orthonormal basis consists of the empty word
and the words obtained by prefixing $1$ or $2$ to words on
the opposite side. The nonempty words are jointly independent
standard normals on a given side. This follows inductively
from the isometry identities and orthogonality to the constant.
Each adjoint $U_{ia}^*$ deletes the leading letter if it is $a$
and otherwise gives zero, including on the constant.
The score operator $T_{ij}=C_{i,1}+C_{j,2}^*$ maps $\mathcal H_j$ to
$\mathcal H_i$, and its adjoint maps $\mathcal H_i$ to $\mathcal H_j$.

Let $x_i,y_i$ be the orthogonal projections of the raw
conditional means on $\mathcal H_i$. Then $y_i=T_{ij}x_j$. Let $G_i$
be their two-by-two Gram matrix, and put
\[
 H_i=Q_i-G_i=\begin{pmatrix}u_i&h_i\\ h_i&v_i\end{pmatrix},
 \qquad z_i=\frac{h_i}{\sqrt{u_1u_2}},\qquad
 s_i=\frac{\det H_i}{u_1u_2}.
\]
Here $u_i$ is the squared residual strategy length and
$0<u_i\le 1-\alpha_i^2$. The full tower residual has positive
strategy length by the raw normalization. The matrices
$K_i$ are positive definite since the unconditional laws have
densities on both rays with positive masses.

\begin{lemma}\label{fi8:info}
With these conventions,
\begin{align}
 2(F-F_0+\mathcal A_r(Z))
 &\le \sum_i(B_i-\log\det K_i)+\mathcal J(H),\label{fi8:cost}\\
 \mathcal J(H)
 &=\sum_i(\log u_i+\log s_i-s_i)-z^\top\mathcal N z .\nonumber
\end{align}
\end{lemma}
\begin{proof}
Expose all words up to depth $k$ as input axes. Each is measurable
in the image fields, which contain the nonempty words through depth
$k+1$. The prescribed-subspace inequality in \cite[Section~43.5]{payoff} applies.
The projection coefficients of the strategy converge in square
sum to those of $x_i$. The predicted score is the sum of
the forward image of the projected opposite strategy and the
projection of the adjoint image of the opposite strategy.
It converges in $L^2$ to $y_i$ by the reducing property just proved.
Thus the unscaled residual second moments converge to $H_i$.

Let $W$ be any finite list of the nonempty words, $R=(X_i,Y_i)^\top$
and $D=\operatorname{Cov}(W,R)$. Relative entropy against the
standard Gaussian law of $W$, conditionally on $R$, yields
\[
 I(W;R)\ \ge\
 -\tfrac12\log\det(I-DK_i^{-1}D^\top)
 =\tfrac12\log\frac{\det K_i}{\det(K_i-D^\top D)}.
\]
Indeed the covariance of $W-DK_i^{-1}(R-\mathbb ER)$ is at most
$I-DK_i^{-1}D^\top$, even with the stored deficit. Bound the
entropy of the prediction error by Gaussian entropy and drop
conditioning. The formula follows by the determinant identity.
As the observation lists increase, $K_i-D^\top D\to H_i$.
Singularity in the limit would force the information to diverge,
impossible since the observed objective dominates $F$ at every
stage and the rescalings stay bounded by positivity of the
full residual lengths.

For clarity, conditional ray entropy at a finite stage equals
raw entropy minus this mutual information. The scale changes
contribute $-\tfrac12\sum_i\log u_i$ in the limit, the score
cost becomes $-\tfrac12\sum_i v_i/u_j$ and the crossing correction
is $\mathcal A_r(z)$. In twice the difference from $F_0$, substitute
the information bound and use $v_i/u_j=s_i+z_i^2$ and
$\det H_i=u_1u_2s_i$. This gives \eqref{fi8:cost}.
\end{proof}

\subsection{Keeping the projection errors on two trees}
Fix
\[
 A=1.4675,\quad d=-.28561,\quad L_{\rm tr}=Ad,\quad C=L_{\rm tr}/(1+r),
 \qquad \sigma=1.22928 .
\]
The letters $A,C$ here denote scalar constants.
The notation in this section for moments and quadratic forms
is local. We return to the path coordinates in
Section~\ref{loc10:start}. For arbitrary
$0\le b_i\le3.3$ put
\[
 \begin{split}
 D_i&=A+b_i,\quad B_i'=A b_i/D_i,\quad c_i=C+b_i d,\\
 a_i'&=A-B_j'+(1-r^2)C^2/A+D_i d^2,\qquad
 M_i=\begin{pmatrix}a_i'&c_i\\ c_i&b_i\end{pmatrix}.
 \end{split}
\]
Use $\langle M,G\rangle=\operatorname{tr}(MG)$ on symmetric matrices.

\begin{lemma}\label{fi8:tree}
Index the vertices of two binary trees by the words above, each
root on a different side. At a vertex of side $i$ write $x,y$
for its strategy and score coefficients and $p'$ for its incoming
coefficient. At a root $p'=0$. Its children, and those of every
subsequent vertex, have incoming coefficients $x,0$ on side $j$.
Writing $x_1,x_2$ for their strategy coefficients and
$\tau=\sqrt{1-r^2}$, the equation $y_i=T_{ij}x_j$ implies
$y=p'+rx_1+\tau x_2$. Define errors $e',f'$ by
\begin{equation}\label{ub9:forward}
 \begin{aligned}
 x_1&=r(y-p')-\tau^2 Cx/A+e',\qquad
 f'=y+d x-Ap'/D_i,\\
 x_2&=\tau(y-p'+rCx/A)-(r/\tau)e'.
 \end{aligned}
\end{equation}
Let $E$ be the sum of $A(e')^2/\tau^2$ at all vertices and
$D_i(f')^2$ at all nonroots on side $i$, summing over both trees.
Then the following hold, the second for $u_i\le .836$.
\begin{align}
 \sum_i\langle M_i,G_i\rangle
 &=E+\sum_i[A\alpha_i^2+D_i(\beta_i+d\alpha_i)^2],
 \label{fi8:treeq}\\
 \mathcal J(H)-\sum_i\langle M_i,H_i\rangle
 &\le\sum_i[-\log D_i-2+B_i'/A-CL_{\rm tr}/A^2].
 \label{fi8:dual}
\end{align}
\end{lemma}

\begin{proof}
Put $V_i(x,p')=A x^2+2Cxp'+B_i'(p')^2$. Substituting
\eqref{ub9:forward} gives
\begin{align*}
 V_j(x_1,x)+V_j(x_2,0)
 &= A(y-p')^2+2r Cx(y-p')\\
 &\quad +[B_j'-\tau^2 C^2/A]x^2+A(e')^2/\tau^2 .
\end{align*}
Adding $a_i'x^2+2c_i xy+b_i y^2$ yields exactly
\[
 V_i(x,p')+D_i(f')^2+A(e')^2/\tau^2 .
\]
Sum through depth $k$ on both trees. The last layer of $V$
terms tends to zero in absolute sum by square summability.
At a root $V_i=A\alpha_i^2$ and $f'=\beta_i+d\alpha_i$.
Taking the increasing limit of the sums of squares proves
\eqref{fi8:treeq}.

For \eqref{fi8:dual}, first optimize in $s_i>0$, using
$v_i=u_j(s_i+z_i^2)$. The left side is at most
\[
 \sum_i\left[\log\frac{u_i}{1+b_j u_i}-1-a_i'u_i\right]
 +u_1u_2\sup_{\xi\in\mathbb R^2}
 \left[2\sum_i c_i\xi_i-\xi^\top\mathcal N\xi-
              \sum_i b_i u_j\xi_i^2\right].
\]
Here $\xi=-z/\sqrt{u_1u_2}$. Since
$\mathcal N(L_{\rm tr},L_{\rm tr})^\top=(C,C)^\top$, the supremum is at most
$2CL_{\rm tr}+\sum_i b_i d^2/u_j$, by bounding the quadratic with
$\mathcal N$ and the two remaining squares separately.
Consequently the expression is bounded by
\[
 \sum_i\left[\log\frac{u_i}{1+b_j u_i}-1-
                  (A-B_j'+2CL_{\rm tr}/A)u_i\right]+2CL_{\rm tr}u_1u_2 .
\]
This function is strictly concave on $0<u_i\le .836$. Indeed
the negative diagonal second derivatives have magnitudes at least
\[
 \frac1{.836^2}-\left(\frac{3.3}{1+3.3\cdot.836}\right)^2>2CL_{\rm tr}+.02 .
\]
Its gradient vanishes at $u_1=u_2=1/A$. Evaluation there
proves \eqref{fi8:dual}.
\end{proof}

\subsection{Reduction to one side}
On a given side omit the index, and write $a=\alpha/\sqrt P$,
$m=\mathbb E[Y\mid J=0]$, $v=\operatorname{Var}(Y\mid J=0)$.
We now use $v$ only in this latter sense. Put
\[
 \begin{aligned}
 V&=1-\alpha^2,\quad \beta=P t+(1-P)m,\quad Z=\alpha t,\\
 \eta&=(\beta-\alpha Z)/V,\quad
 \ell=\alpha(1-P)(t-m)/V,\quad G=Z^2+V\eta^2,\\
 \kappa&=(1-P)\left[v+\frac{P-\alpha^2}{V}(t-m)^2\right].
 \end{aligned}
\]
Thus $B=\mathbb E Y^2=G+\kappa$ and $\det K=V\kappa$.
We claim that all laws with $F\ge S$ satisfy
\begin{equation}\label{fi8:box}
 \begin{gathered}
 .298\le P\le .403,\quad .744\le a\le .827,\quad
 .348\le t\le .816,\\
 -.72\le m\le-.23,\qquad .345\le v\le .70,\qquad
 .80\le t-m\le 1.32 .
 \end{gathered}
\end{equation}
For the activity and tie bounds use the computer-assisted \cite[Proposition~110]{payoff}. We next derive the active mean bound. Let $U=\sqrt P X$ conditionally on activity.
Then $\mathbb E U=a$ and $\mathbb E U^2\le1$. Write
\[
 T_0=.576362147012,\quad A_0'=.787827901336,\quad
 k=9/11,\quad d_0=-kA_0'T_0^2,\quad g_0=T_0(1+k(A_0')^2).
\]
For the normalized density $Q_{d,l}$ proportional to
$\exp(dU-lU^2/2)$ on $U>0$, let $l_0$ set its second moment to
one at $d=d_0$. Denote the law of $U$ on side $i$ by $R_i^+$, and
set
\[
 D_i^+=D_{\rm KL}(R_i^+\Vert Q_{d_0,l_0})
          +\tfrac12 l_0(1-\mathbb E_{R_i^+} U^2),\qquad
 v_i'=a_i-A_0'.
\]
Let $D_i^-$ be the divergence of the inactive score from the
standard normal conditioned below $t_i$. Retaining the full
losses in the expansion from the proof of
\cite[Proposition~110]{payoff} gives
\begin{equation}\label{fi8:rawloss}
 F_0+\sum_i\left[(1-P)D_i^-+
        P\big(D_i^+-\tfrac34(v_i')^2\big)\right]<.202618 .
\end{equation}
Indeed, with $x_i'=t_i-T_0$, $h_i=a_i x_i'+T_0v_i'$ and
$b=9/29$, the quadratic cost after this rearrangement,
in units of $P/2$, is
\[
 Q=\sum_i\big[(x_i')^2+2kA_0'T_0x_i'v_i'+\tfrac32(v_i')^2\big]
             -2\mathcal A_r(h).
\]
Use $-2\mathcal A_r(h)\ge-b\sum_i h_i^2$ and complete the
squares in $v_i'$. The remaining coefficients exceed $.65$,
since the concave function
$1-ba^2-(kA_0'T_0-baT_0)^2/(3/2-bT_0^2)$ does so at $a=0,1$.
After maximizing over $P$ separately on each side, the resulting
upper bound per side is
\[
 \log\big(\Phi(t_i)+\tfrac12\exp[-.25153594-g_0x_i'-.325(x_i')^2]\big)
 <.101309
\]
by the same proposition. Moreover,
$D_i^+\ge(a_i-\mathbb E_{Q_{d_0,l_0}}U)^2$ there, with
$|\mathbb E_{Q_{d_0,l_0}}U-A_0'|<10^{-9}$, so each active
parenthesis in \eqref{fi8:rawloss} exceeds $-3\cdot10^{-18}$.

Write $C_+(d,l)=\log\int_0^\infty
  \exp(dv-lv^2/2)\,dv+(l-1)/2$.
Comparing with $Q_{d,l}$ at any $l>0$ and using
$\mathbb E U^2\le 1$ gives
\[
 D_i^+-\tfrac34(v_i')^2\ge
 C_+(d_0,l_0)-C_+(d,l)+(d-d_0)a_i-\tfrac34(v_i')^2 .
\]
This is concave in $a_i$. At $(d,l)=(-.944,.296147148535)$ it
exceeds $.016$ at $0,.744$ and at $(d,l)=(.69,1.569582)$ it
exceeds $.016$ at $.827,1$. Both excluded intervals contradict
\eqref{fi8:rawloss} since $F_0\ge F\ge S>.198126921$ and
$(.202618-.198126921)/.298+10^{-16}<.015074$.

For these four endpoint comparisons, the program \path{code/scalar/check.py}
encloses $l_0$ between $.831304522351$ and $.831304522355$ by
the signs of the second moment error. It evaluates $C_+$ by the
positive-ray integral at $z=d/\sqrt l$, using
\[
 \int_0^\infty e^{zv-v^2/2}\,dv=
 e^{z^2/2}\left(\sqrt{\pi/2}+\int_0^z e^{-v^2/2}\,dv\right).
\]
The second moment is $(1+d\,\mathbb E_{Q_{d,l}}U)/l$.
The program rounds rational interval endpoints outwards to
multiples of $10^{-30}$, uses the first 24 terms and first
omitted term of the two arctangent series in Machin's formula,
and bounds exponential and logarithm errors by $10^{-24}$.
For the former use $9\cdot2^{40}/40!$ at arguments of modulus
below two. For the latter expand $2\operatorname{arctanh}((x-1)/(x+1))$
through degree 149 with transformed argument of modulus below $.65$.

The inactive relative entropy with respect to a
standard normal truncated above at $t$ is below
$.004768/(1-P)<.008$ by \cite[Proposition~110]{payoff}. Write $R=\varphi(t)/\Phi(t)$.
The reference mean is $-R$ and its log moment generating
function has second derivative at most one at every tilt
by the truncated Gaussian variance formula. Hence
$|m+R|\le\sqrt{.016}<.127$. To bound
$\mathbb E[(Y+R)^2\mid J=0]$, tilt by $-\upsilon(Y+R)^2/2$.
For $\upsilon=.45$ the result is a lower bound, and for $\upsilon=-.22$
an upper bound, in each case given by
\[
 \frac{-2}{\upsilon}\left[
 .008-\frac{\log(1+\upsilon)}2-\frac{\upsilon R^2}{2(1+\upsilon)}
 +\log\frac{\Phi(t\sqrt{1+\upsilon}+\upsilon R/\sqrt{1+\upsilon})}{\Phi(t)}
 \right].
\]
Subtract at most $.016$ to pass to the variance. The program
\path{code/finite/certify.cpp} checks the inactive ranges of
\eqref{fi8:box} on $8192$ equal subintervals for $t$,
obtaining $.34895<v<.69289$.

It follows that $.724<V<.836$ and $.264<\kappa<.796$.
For the lower bound use
$(1-P)[.345+P(1-.827^2)(.80)^2/.836]$, minimized at an
endpoint by concavity. The upper bound follows by interval
substitution. We can therefore take
$b_i=\sigma/\kappa_i-A\in(0,3.3)$ in Lemma~\ref{fi8:tree}.
Substitute both bounds into \eqref{fi8:cost} using $H_i=Q_i-G_i$.
One obtains
\begin{equation}\label{fi8:one}
 2(F-F_0+\mathcal A_r(Z))+E\le
   \sum_i J_0(P,a_i,t_i,m_i,v_i)
\end{equation}
where the single-side function is
\begin{align*}
 J_0={}&-\log\sigma-1-A+\sigma-CL_{\rm tr}/A^2+(1-r^2)C^2/A\\
 &-\log V+AV-2r C Z+(1-A)G\\
 &+(A-1)(A/\sigma-1)\kappa+\sigma V(d+\ell)^2/\kappa .
\end{align*}
To verify the cancellation, before simplification each summand is
\begin{align*}
 &B-\log(D_i\det K)-2+B_i'/A-CL_{\rm tr}/A^2\\
 &\qquad +a_i'+2c_i Z+b_i B-A\alpha^2-D_i(\beta+d\alpha)^2 .
\end{align*}
Use $B+2d Z+d^2-(\beta+d\alpha)^2=\kappa+V(d+\ell)^2$,
and sum $-B_j'$ from $a_i'$ as $-B_i'$ across the pair.
The same constants $A,d,\sigma$ on the two sides yield a
separable expression even though $b_1,b_2$ and the raw
distributions can differ.

\subsection{An upper bound for the trial on each side}

\begin{lemma}[Computer assisted]\label{fi8:bound}
On $F\ge S$, the one-side trials $\mathcal B_i$ defined below
satisfy $2F+E\le\mathcal B_1+\mathcal B_2$ for all choices.
Each side admits a choice with $\mathcal B_i<.20021299$.
\end{lemma}
\begin{proof}
For any active tilt $s$ and precision $q>0$ and any inactive
tilt $h$ and precision $T>0$, define
\[
 \begin{aligned}
 B_+&=\log\Phi(s/\sqrt q)+\tfrac12(s^2/q+q-1-\log q-t^2)-s a,\\
 B_-&=\log\Phi(t\sqrt T-h/\sqrt T)
           -\tfrac12\log T+\frac{h^2}{2T}-h m+
                      \tfrac12(T-1)(v+m^2).
 \end{aligned}
\]
Apply the entropy inequality against the positive ray of density
proportional to $\exp(s U-qU^2/2)$ and the score ray of density
proportional to $\exp(hY-TY^2/2)$ below $t$. In the first
inequality $\mathbb E[U^2\mid J=1]\le1$. Thus, with $\mathrm H$
the binary entropy, the formula above for $F_0-\mathcal A_r(Z)$
is bounded above by the sum of $\mathrm H(P)+P B_++(1-P)B_-$
over the two sides. Combining with \eqref{fi8:one} gives
\[
 2F+E\le\sum_i \mathcal B_i,\qquad
 \mathcal B=2[\mathrm H(P)+P B_++(1-P)B_-]+J_0 .
\]
The four tilts and precisions may be chosen independently on
each side, and separately in every parameter box.

The program \texttt{code/finite/certify.cpp} bounds $\mathcal B$
on the full rectangular ranges of \eqref{fi8:box} for
$(P,a,t,m,v)$, dropping the final restriction on $t-m$ in
this calculation. At a box center it chooses parameters by
an approximate fit to the active mean and the inactive mean
and variance. These choices are then held fixed throughout
the box. Accuracy of the fit plays no role. The program uses
both direct interval substitution and the upper endpoint of
\[
 \mathcal B(x_0)+\sum_{k=1}^5
       (\partial_k\mathcal B)(\mathcal X)\,(\mathcal X_k-x_{0k})
\]
for box $\mathcal X$ centered at $x_0$. For the derivative
calculation use $\eta=t-(1-P)(t-m)/V$ and
$(P-\alpha^2)/V=1-(1-P)/V$. Unless the smaller bound is below
the target with slack, split the coordinate with largest product
of argument and derivative widths. Closed children share their
binary midpoint. The calculation terminated with $671{,}158$
leaves, maximum depth $55$, and every upper endpoint below
$.20021299$. The comparison in the code uses a binary threshold
with absolute rounding error below $10^{-15}$, and the largest
recorded endpoint was below $.20021298999$.

The arithmetic assumptions are IEEE binary64 with nearest
rounding, gradual underflow and correctly rounded elementary
operations and square roots, with contraction and reassociation
disabled. Each elementary interval endpoint $x$ is expanded by
$2^{-48}|x|+10^{-30}$, including decimal inputs. For logs on
$(.02,8)$ the program uses the binary exponent and the odd
series through degree $23$ in the variable $(m-1)/(m+1)$ of absolute
value below $.172$, where $m$ is the rescaled mantissa. The remainder bound
$2(.172)^{25}/(25(1-.172^2))$ and the rounding error are covered
by $10^{-12}$. For $\Phi,\varphi$ it integrates or evaluates
the exponential series through order $48$ at $-x^2/2$, checking
$|x|\le2.7$. The alternating tail on this range is bounded by
$3.645^{49}/49!$ before the density or integral prefactor.
Bounding all absolute series terms by their sum $e^{3.645}$,
the relative rounding factor for each monomial is at most
$300u/(1-300u)$ with $u=2^{-53}$. This covers forming $x^2/2$,
the nested divisions, products and additions and the constant
$(2\pi)^{-1/2}$. Including the final addition to $1/2$,
the allowance $2\cdot10^{-12}$ is sufficient. All essential
bounds are checked before rounding for display.
\end{proof}
\subsection{A joint localization of the raw moments}\label{loc10:sec}
We now retain additional information about the raw moments in the one-side calculation.
Within this subsection let $P$ denote the common activity, $a$ the active
mean of $\sqrt{P}X$, $t$ the tie, and $m,v$ the inactive score
mean and variance. Put
\[
 S_0=1-P,\; g=t-m,\; \alpha=\sqrt{P}a,\; V=1-\alpha^2,
 \; D=S_0g,\; \beta=t-D,\quad
 \kappa=S_0[v+(1-S_0/V)g^2].
\]
Define
\[
 u=(P,\alpha,\beta,\kappa,t)^\top-
 (.342595,.460391,-.107585,.468175,.594088)^\top
\]
and use the symmetric matrix
\[
 H=10^{-3}\begin{pmatrix}
 21714&-16638&-6633&-3903&6633\\
 -16638&18159&3613&3079&-3270\\
 -6633&3613&5475&2612&-4008\\
 -3903&3079&2612&3096&-2612\\
 6633&-3270&-4008&-2612&4008
 \end{pmatrix}.
\]
This matrix is positive definite by rational elimination. The choice was motivated by the Hessian of the optimized trial near its numerical maximum. Only the displayed entries matter.

\begin{lemma}[Computer assisted]\label{loc10:ellipsoid}
For every pair with $F\ge S$
there are choices of the ray parameters on each side with
$\mathcal B_i+.70u_i^\top H u_i<.20022$. In particular
\[
 .70\sum_i u_i^\top H u_i+E<.004186158,
\]
where $E$ includes all the errors in Lemma~\ref{fi8:tree}.
\end{lemma}
\begin{proof}
Lemma~\ref{fi8:bound} gives
$2F+E\le\mathcal B_1+\mathcal B_2$ independently of the ray trials.
Since either side admits a trial below $.20021299$, every trial on
the opposite side is above $l_{\min}=2(.198126921)-.20021299$.

Use the same $A,d,\sigma,C$ and $w=(A-1)(A/\sigma-1)$. Put
\[
 c_0=-\log\sigma-1-A+\sigma-CAd/A^2+(1-r^2)C^2/A,\qquad
 \ell=\alpha D/V.
\]
On the inactive ray integrate over the positive slack, with tilt $h$ and precision $T$.
This is the preceding score trial with tilt $Tt-h$. For the active ray
take tilt $s$ and precision $q$ on $\sqrt P X$. Set
\begin{align*}
 B_a&=\log\Phi(s/\sqrt q)+(s^2/q+q-1-\log q)/2-sa,\\
 B_v&=\log\Phi(h/\sqrt T)+(h^2/T-\log T)/2-hg+T(v+g^2)/2 .
\end{align*}
Substitution gives the trial
\begin{align*}
 \mathcal B={}&2[-P\log P-S_0\log S_0+P B_a+S_0 B_v]
   +c_0-\log V+A V\\
 &-2rC\alpha(\beta+D)-A\beta^2-A V\ell^2
   +(w-1)\kappa+\sigma V(d+\ell)^2/\kappa.
\end{align*}
Indeed $G=\beta^2+V\ell^2$ and the stored score second moment is
$G+\kappa$. All terms except the two involving $\beta$ now depend
only on $(P,a,g,v)$.

Let $\beta_0=-.107585$. With $f=0$ or $.70$, maximize
$\mathcal B+f u^\top H u$ over $\beta$ without constraints.
Evaluate at $\beta_0$ and add
\[
 \frac{[-rC\alpha-A\beta_0+.343 f(\alpha-.460391)]^2}
      {A-1.467 f}.
\]
Indeed a displacement of $\beta$ adds the same amount to $t$.
The third and fifth columns of $H$ sum to
$(0,.343,1.467,0,0)^\top$, giving this square exactly.
The two maxima are denoted by $U_0,U_{.70}$.

The interval program \path{code/local/reduced.cpp} checks
$U_0<l_{\min}$ or $U_{.70}<.20022$ on the rectangle from \eqref{fi8:box}
\[
 [.298,.403]\times[.744,.827]\times[.80,1.32]\times[.345,.70].
\]
The first alternative is impossible for a law with $F\ge S$.
The program uses the interval arithmetic of Lemma~\ref{fi8:bound}. At each box center
it selects trial constants using approximate solutions of the two
truncated normal moment equations. The interval enclosures of these
constants are held fixed on the box. The program uses the better of
direct interval substitution and the value at the midpoint plus
the interval gradient on the box applied to the centered box. To
verify the differentiated expressions, use
$\kappa=S_0v+(1/S_0-1/V)D^2$ and
$\ell=\alpha D/V$ before differentiating $D=S_0g$.
If both tests fail to decide, split at the midpoint maximizing the
product of the coordinate width with the width of the corresponding
derivative of $U_{.70}$. The children overlap at the midpoint.
The check ends with $1{,}121{,}123$ leaves at maximum depth 37.
The separate \path{code/local/sanity.cpp} compares both eliminations
with the trial of Lemma~\ref{fi8:bound} and checks the analytic gradients against
central differences at 5,000 points. This diagnostic plays no role
in the interval implication. Finally sum the two trial bounds and
use $F\ge S>.198126921$.
\end{proof}
\subsection{Entering the path at the affine endpoint}\label{loc10:start}

Take $E_i=E_i(0)$ from \eqref{path10:realize} and return to the
stationary vectors $a,D$ in that construction.
Write $L=A_0\bar e$, $B_0=A_0 B$, $C_0=A_0 C$. Thus
$E_i=L+B_0Z_{i,1}+C_0 Z_{i,3}$.
Denote the scalar tree constants by $A,d,\sigma,C_{\rm tr}=Ad/(1+r)$.
Put
\[
 c_0=-\tau^2 C_{\rm tr}/A,\quad N=B_0-r C_0/\tau,\quad
 G=c_0 N,\quad H_0=rB_0+\tau C_0,\quad Q=(I-LL^\top)^{-1}.
\]
Write $X_i,Y_i$ for the raw strategy and score, with the moment
notation of Lemma~\ref{loc10:ellipsoid}. Put
\[
 x_i=\mathbb E[E_i X_i],\quad b_i=\mathbb E[E_iY_i]-B_0 x_j,\quad
 W_i=\mathbb E[Z_{i,1} X_i],\quad l_i=(1-|x_i|^2)^{1/2}.
\]
Here $j=3-i$. Pairing the tower identity with $E_i$ gives
$b_i=\mathbb E[Z_{j,2} X_j]$, since the projection of the
first forward image is $B_0 x_j$.
The displacement coordinates are
\begin{align*}
 v_i&=(x_i/l_i-a,\ b_i/l_j-D,\ t_i/l_j-\nu),\\
 z_i&=(\alpha_i t_i-x_j^\top W_i-x_i^\top b_i)/(l_i l_j),\\
 X_+&=((v_1+v_2)/2,\ P-p),\qquad
 X_-=((v_1-v_2)/2,\ -r(z_1-z_2)/(2(1-r))).
\end{align*}
Here $\alpha_i=\mathbb E X_i$ denotes the \emph{raw} mean.
The expression for $z_i$ follows from $X_i Y_i=t_iX_i$.
Let $m_0$ be the six-vector and $\mathsf M,\mathsf E$
the block diagonal matrices of \path{code/local/metric.py}, in the
order even, odd, with all listed integers multiplied by $10^{-6}$.
In particular
\[
 m_0=10^{-6}(-87574,-26961,20667,-82942,-37657,2074)^\top .
\]
Write $\|x\|_J=(x^\top Jx)^{1/2}$.

\begin{proposition}[Computer assisted]\label{loc10:entry}
Any full law
with $F\ge S$ satisfies
\[
 \|(X_+-m_0,X_-)\|_{\mathsf M}<.106,\qquad
 \|(X_+-m_0,X_-)\|_{\mathsf E}<.196 .
\]
\end{proposition}
Only the first bound is used below; the second is recorded for comparison.
\begin{proof}
By \eqref{ub9:forward}, the children of a parent with
coefficients $(x,y)$ and incoming coefficient $p'$ have strategy
coefficients
\[
 x_1=r(y-p')+c_0 x+e',\qquad
 x_2=\tau(y-p')-r(c_0 x+e')/\tau .
\]
At a nonroot vertex the score error is
$f'=y+d x-(A\kappa_i/\sigma)p'$.
Project the errors $e'$ at parents on side $j$ onto $E_j$ and
call the result $\epsilon_i$. Pair the errors $f'$ at nonroots
on side $i$ with $E_i-L$ and call the two inner products $F_i$.
The errors are square summable by Lemma~\ref{loc10:ellipsoid}.
The Gram matrices are $I$ and $I-LL^\top$. Thus Bessel's inequality gives
\begin{equation}\label{loc10:budget}
 \sum_i\left[.70u_i^\top H u_i+
 \frac A{\tau^2}|\epsilon_i|^2+
 \frac{\sigma}{\kappa_i} F_i^\top Q F_i\right]
 <b_*:=.004186158 .
\end{equation}
The positive definiteness of $I-LL^\top$ follows from the
two-dimensional interval calculation. In the projection of the
incoming coefficients only first children contribute, giving $B_0 x_j$.
For the first identity below use $y-p'$ projected on $E_j$, which gives $b_j$. For the second use the affine expansion of $E_i$ to combine both child projections. For the third subtract the root contribution from the score error. This gives
\begin{align}
 W_i&=r b_j+c_0 x_j+\epsilon_i,\notag\\
 x_i&=L\alpha_i+Gx_j+H_0 b_j+N\epsilon_i,\label{loc10:lin}\\
 b_i&=L(\beta_i+d\alpha_i)-d x_i+
              (A\kappa_i/\sigma-1)B_0 x_j+F_i.\notag
\end{align}

\paragraph{Quadratic bounds with two scalar parameters.}
Use subscript $*$ for the center of the raw variables in
Lemma~\ref{loc10:ellipsoid}. Define $x_*,b_{\rm cen}$ as
the common solution of \eqref{loc10:lin} at that center and zero
errors. Write $\delta b_i=b_i-b_{\rm cen}$ and take all other
differences $\delta$ from the corresponding centers.
Take a seventeen-vector $v$ consisting of $\delta P$ and
$(\delta\alpha_i,\delta\beta_i,\delta\kappa_i,\delta t_i,\epsilon_i,
\delta b_i)$ on the two sides. Then $\delta x_i$ is linear in $v$
by solving the middle equation using $(I-G^2)^{-1}$. Set
\[
 T_i=\delta b_i+d\,\delta x_i+(1-A\kappa_*/\sigma)B_0\delta x_j
 -L(\delta\beta_i+d\,\delta\alpha_i)
 -(A/\sigma)B_0 x_*\,\delta\kappa_i .
\]
Since $F_i=T_i-(A/\sigma)\delta\kappa_i B_0\delta x_j$,
the last term on each side of \eqref{loc10:budget} is at least
\[
 \frac{\sigma}{\kappa_*}
 \left[(1-h_i/\kappa_*)T_i^\top Q T_i
       -2(A/\sigma)h_i T_i^\top Q B_0\delta x_j\right],
 \qquad h_i=\delta\kappa_i .
\]
This is the tangent inequality for a quadratic divided by a positive
scalar at $(T_i,\kappa_*)$. Call the resulting left side
$v^\top J(h)v$. Holding the two parameters $h_i$ separate makes $J$
affine in them. The raw ellipsoid gives
$|h_i|<.084$ and $|\delta\alpha_i|<.052$. For each of these two coordinates $k$ with proposed bound $a_k$, the code checks $ .70 H-(b_*/a_k^2)e_ke_k^\top\succ0$ with $e_k$ the corresponding unit vector.
At the four endpoint combinations $h_i=\pm.084$ the program checks
the matrix inequalities
\[
 v^\top J(h)v >
 b_* (\delta x_{i,k}/d_k)^2,\qquad (d_1,d_2)=(.076,.063),
 \quad v\ne0 .
\]
They hold on the box by affinity, giving $|\delta x_{i,k}|<d_k$
and $.767<l_i<.876$.

\paragraph{A finite set of matrix comparisons.}
Let $l_*=\sqrt{1-|x_*|^2}$ and use the exact secant
\[
 L_i'=1/l_i-1/l_*=\omega_i(x_i+x_*)^\top\delta x_i,\qquad
 \omega_i=\frac{1}{l_i l_*(l_i+l_*)}.
\]
With $\lambda_i=1/l_i$ the displacement of $v_i$ from its center is
\[
 (\lambda_i\delta x_i+x_*L_i',\
   \lambda_j\delta b_i+b_{\rm cen}L_j',\
   \lambda_j\delta t_i+t_* L_j').
\]
Also $z_1-z_2=\lambda_1\lambda_2(R_1-R_2)$ with
\begin{align*}
 R_i={}&t_*\,\delta\alpha_i+\alpha_i\,\delta t_i
 -(1-r)(b_{\rm cen}^\top\delta x_i+x_i^\top\delta b_i)\\
 &+c_0(x_i+x_*)^\top\delta x_i+x_i^\top\epsilon_j.
\end{align*}
This follows by inserting the first line of \eqref{loc10:lin} and
subtracting the two numerators.

Treat the four entries of $x_i$, the two $\alpha_i$, and the four
scalars $\lambda_i,\omega_i$ as independent coefficients in their
enclosures just proved. The reciprocals and secants take their
endpoints at the two ends of the length interval. The displayed
expressions give $(X_+-m_0,X_-)=T(v,1)$ where $T$ is a matrix
separately affine in these ten coefficients. For each of the
$2^{10}$ corners and four choices of $h$ the program verifies
\[
 T^\top U T\prec R^2
 \operatorname{diag}\big((1-\xi)J(h)/b_*,\ \xi\big)
\]
for $(U,R,\xi)=(\mathsf M,.106,.05),(\mathsf E,.196,.08)$.
For each fixed vector this is a bound on a separately convex
squared norm by an affine expression. Indeed, the two factors $\lambda_1\lambda_2$ in the crossing multiply a difference independent of both lengths, and $L_i'$ is separately affine in $x_i$ and $\omega_i$. Hence the corner checks
suffice. Applying it to $(v,1)$ and using \eqref{loc10:budget}
proves the claim.

The program \path{code/local/project.cpp} uses the interval
operations of Lemma~\ref{fi8:bound} and the six stationary parameter enclosures in
\path{code/local/r2_anchor.txt}. It rescales the last coordinate
by 50 in the matrix test, subtracts the sums of off-diagonal
interval radii from the diagonal lower endpoints and checks
positive Schur pivots. The rescaling is a congruence. The
smallest certified pivots in the final checks exceed $.16$ and
$.13$, respectively.
\end{proof}

\section{A strict comparison on the stationary axes}\label{du9:sec}

We now work at the endpoint $t=1$ of the observation path,
with the stationary pair $e$ on each side. We return to the
residual coordinates of Section~\ref{path10:sec}, with
$L=\sqrt{\lambda+\theta^2}$ and $B=\mathbb E[eZ_1^\top]$.
The local estimate
will use a quadratic tilt of the strategy and retain the cost
from the symmetric part of the crossing. We give the metric and
the tail estimates explicitly since the terminal ellipsoid must
fit inside this particular neighborhood.

\subsection{The terminal metric}
Use $d=X_i-m$, $y=Y_i^0-g$, $A=y-\theta d$ and
$\Delta_i=\gamma_i-Z_1^\top\alpha_j$ as in
\eqref{mov10:div}, suppressing the side on $Z_1,Z_2$.
Let $p_*=\mathbb E_\pi J$ conditionally on these four fields. Put
\[
 b_0=-r/(1-r),\quad k_0=-r/(1+r),\quad
 \zeta=b_0(z_1-z_2)/2,\qquad u_1=v+\zeta,\quad u_2=v-\zeta .
\]
Use the half sums of $(\alpha_i,\beta_i,\gamma_i)$ followed
by $\delta$ as $X_+$ and the half differences followed by
$\zeta$ as $X_-$. For vector multipliers $U_i,G_i,H_i$ and
scalars $k_i,\ell_i$ define
\begin{align*}
 C_i'={}&(L^2-1)|\alpha_i|^2+|\beta_i|^2
 -2\theta\alpha_i^\top\beta_i-\gamma_i^2+v^2/k_0-\zeta^2/b_0\\
 &+2u_i\big(\mathbb E[m\Delta_i]-D^\top\alpha_i-a^\top\beta_i\big)\\
 &-2\big[U_i^\top\alpha_i+
 G_i^\top(\beta_i+B\alpha_j-\bar e\gamma_i)
       +H_i^\top\beta_j+k_i\delta\big],\\
 T_i={}&-\Delta_i A+u_i(\nu-c)d+
 U_i^\top e\,d+G_i^\top e\,y+H_i^\top Z_2\,d
       +k_i(J-p_*)+\ell_i(d^2-\mathbb E_\pi d^2).
\end{align*}
Take the rational matrices \texttt{plus} and \texttt{minus} in
\path{code/dual/matrices.py} divided by $10^4$.
Apply them to $X_+$ and $X_-$ respectively, in the order
$(U,G,H,k,\ell)$, with $v$ an extra final row in the even mode.
Add the two outputs on the first side and subtract the odd from
the even output on the second side. Define
\begin{equation}\label{du9:metric}
 \rho^2=-\frac{\delta^2}{2p}-\tfrac12\sum_i C_i'
       =X_+^\top M_+X_++X_-^\top M_-X_- .
\end{equation}
Even--odd cross terms vanish by invariance under interchanging
the sides. The positive definiteness of the blocks is checked below.

\begin{theorem}[Terminal comparison, computer assisted]\label{du9:ball}
For the stationary root at $r=-9/20$ and under the stated
covariance and arithmetic assumptions, every feasible pair with
$\rho\le .025$ satisfies
\[
                         F-S\le -.009\rho^2 .
\]
In this region $F\ge S$ forces the full pair of laws to coincide
with the stationary pair.
\end{theorem}

\begin{proof}
The symmetric crossing term is a negative square. Taking its
tangent gives
\[
 \mathcal A_r(z-z_*)\le
  u_1(z_1-z_*)+u_2(z_2-z_*)+v^2/k_0-\zeta^2/b_0 .
\]
For the competitor, the expectation of $d^2-\mathbb E_\pi d^2$
is $|\alpha_i|^2-\varepsilon_i$ by expanding against $m=e^\top a$.
Therefore the coefficient of the stored deficit after the tilt
is $\ell_i-L^2/2$. When this is negative, the conditional
exponential integral is finite and we may discard the deficit term.
Use \eqref{mov10:div}, \eqref{mov10:constraints} at $t=1$ and the
crossing identity following them. The conditional entropy inequality
with $\mathcal W_i=T_i+u_i\Delta_i d$ then gives
\begin{align}
 F-S\le{}&P\log(P/p)-P+p \notag\\
 &+\sum_i\left[
 \tfrac12 C_i'-u_i\alpha_i^\top\beta_i-\ell_i|\alpha_i|^2
 +\mathbb E\log\mathbb E_\pi e^{\mathcal W_i}\right].
 \label{du9:trial}
\end{align}

\paragraph{Covariances and certified multiplier bounds.}
The quadratic forms use the stationary root box in
\path{code/dual/r2_anchor.txt}. For variances we use the
enclosure of the expected conditional covariance of
\[
             (cd,hd,md,\psi d,cA,hA,mA,\psi A,d^2,dA,A^2,J)
\]
from \cite[Section~37, Proposition~84]{payoff}.
Here the covariance is formed before averaging over the fields.
For clarity, the following identities implement an augmentation
for linear statistics.
Write $Z=\nu-Y_i^0$ and $U=Z^2-(\nu-c)Z-(1-J)$.
Integration by parts on the inactive ray gives
$\mathbb E_\pi[U f]=\mathbb E_\pi[Z\partial_Z f]$, so the
additional covariance row uses only moments of degree at most two.
Modulo functions of the fields,
\begin{align*}
 \nu d&=dA+\theta d^2+(c+\psi+2\theta m)d+m A,\\
 \nu y&=y^2+(c+2\psi+2\theta m)y+J-U .
\end{align*}
These follow from $X_i Z=0$ and the definition of $U$.
Regress $(Z_1,Z_2)$ on $(c,h)$ and add the independent Gaussian
residual variance using
$\mathbb E\mathbb E_\pi(d^2,dA,A^2)=(1,\chi,1-\lambda)$.

The program \path{code/dual/gen.py} uses polarization with
outward dyadic intervals followed by rational Schur elimination.
For a lower matrix bound it subtracts the row sums of the interval
radii from the midpoint diagonal. It verifies
\[
 \tfrac12 I\prec M_\pm\prec40I,\qquad
 \tfrac12\sum_i\mathbb E\mathbb E_\pi T_i^2\le .86\rho^2,\qquad
 |\delta|\le.35\rho,\quad |\zeta|\le.57\rho .
\]
In the respective mode norms the multiplier rows are bounded by
\[
 \begin{aligned}
 &(1,.85,1.65,1.17,.74,1.19,2.47,.20,.23),\\
 &(1.09,.85,1.66,1.27,.73,1.34,1.91,.24).
 \end{aligned}
\]
Cauchy--Schwarz gives $|u_i|\le.63\rho$ and
$|\ell_i|\le.32\rho<L^2/2$ in the asserted region.
Write $h_0=.025$. Then $P>.32$, and the Taylor error of
the activity term about $p$ is bounded by
$|\delta|^3/(6\cdot.32^2)\le h_0\delta^2$.

Suppose $\rho>0$. The program constructs a rational block
matrix $C$ from an approximate inverse Cholesky factor and
certifies $C^\top\operatorname{diag}(M_+,M_-)C\succeq I$.
We may write $(X_+,X_-)=\rho C\xi$ with $|\xi|\le1$.

\paragraph{A directional exponential estimate.}
To separate the two arguments of the conditional law, put
$\tau=\sqrt{1-r^2}$, $H=\sqrt{\mu-r^2w_1^2}$,
$a'=w_1\tau/H$ and $b'=w_2/H$. With independent standard
normal variables $s_1,\ldots,s_4$ take
\[
 Z_1=\binom{s_1}{r(b's_2-a's_3)+\tau s_4},\qquad
 Z_2=\binom{r s_1+\tau(a's_2+b's_3)}{b's_2-a's_3}.
\]
Then $c=s s_1$ and $h=r w_1s_1+Hs_2$. Given $s_1,s_2$ the
ray draw is independent of $s_3,s_4$. Let $V=L X_i$ on activity
and $V=\nu-Y_i^0$ otherwise. The conditional density for $V>0$
on each ray is proportional to $\exp(q' V-V^2/2)$ at the
respective locations $q'=(h+\theta(\nu-c))/L$ and $q'=\nu-c$.
Denote the normalizer by $J_0(q')$. The relative label weights
are their normalizers times $\sqrt p/L$ and one, respectively.

Freeze $u_i$ in the last term of $\mathcal W_i$ at
$\omega_i\in[-.63h_0,.63h_0]$, keeping its earlier occurrence
in $T_i$ linear in the displacements. Conditional on $s_1,s_2$,
label and $V$, the variable $\mathcal W_i/\rho$ is Gaussian with
mean $m_0=\xi^\top a_0$ and variance
$v_0=\xi^\top B_0B_0^\top\xi$. Here $a_0$ and the two columns of
$B_0$ are the coefficient vectors of $1,s_3,s_4$. On side two the
last six entries of $\xi$ have their signs reversed. Put
\[
 A_0=|a_0|,\quad B_*=\|B_0\|_{\rm F},\quad \sigma=h_0 B_*,
 \quad D_*=(A_0+h_0B_*^2)\exp(h_0 A_0+h_0^2B_*^2/2).
\]
Integrating over $s_3,s_4$ and expanding gives
\begin{align*}
 e^{\rho m_0+\rho^2v_0/2}
 &\le1+\rho m_0+\tfrac12\rho^2(m_0^2+v_0)\\
 &\quad+\tfrac16\rho^3D_*\big[(1+\sigma)m_0^2+
                        (3+\sigma+\sigma^2)v_0\big].
\end{align*}
Indeed the third derivative is the exponential times
$(m_0+\rho v_0)[(m_0+\rho v_0)^2+3v_0]$.
Use $(m_0+\rho v_0)^2\le(1+\sigma)(m_0^2+\sigma v_0)$.
For the coefficient of $\rho^3/6$ charge $9(m_0^2+v_0)$ plus
the quadratic form with matrix
\[
 [D_*(1+\sigma)-9]_+a_0a_0^\top+
 [D_*(3+\sigma+\sigma^2)-9]_+ B_0B_0^\top .
\]
The matrix retains the directions of the excess over the basic
second-moment charge.

\paragraph{Interval integral.}
On $|s_1|,|s_2|\le10$, $0\le V\le32$, the program
\path{code/dual/tower.cpp} computes a matrix upper bound for
the integrated excess before the sign reversal.
It uses $320^2$ squares of side $1/16$, both labels and $384$
intervals of length $1/12$ for $V$. Evaluate the density
exponent as $((q')^2-(V-q')^2)/2$, raising any upper endpoint
below $-580$ to $-580$. All scalar weights, including the densities,
may be replaced by their upper endpoints before multiplying the
positive semidefinite outer products. Enclose the remaining signed
entries over the entire cell, including the full interval for
$\omega_i$. The normalizers and exponential bounds are evaluated
by the same interval operations as in the lower calculation.
Add the row sums of the interval radii to the midpoint diagonal.
This gives a common matrix majorant for every frozen parameter.
Average the majorant with its conjugate by
$\operatorname{diag}(I_6,-I_6)$ to obtain $R_*$.

\paragraph{Uniform tail bounds.}
Write $R$ for the Euclidean norm of the four independent normals
and $D_0=1+R$. On either label we may couple $V$ to a further
independent standard normal $N$ so that $V\le(q')_++|N|$.
For $q'\le0$ this follows from the decreasing likelihood ratio
relative to a half normal. For positive $q'$ the probability that
$V>q'+x$, $x\ge0$, is $(1-\Phi(x))/\Phi(q')\le2(1-\Phi(x))$.
Use this domination conditionally on the fields and the label,
with the same distribution of $N$ for every conditioning value.

The two positive parts of the locations are bounded by $.60 R$
and $.77+.76R$, by substitution of the stationary root intervals.
Indeed the active location has negative constant and linear
coefficient of norm $\sqrt{\mu+\theta^2q-2\theta r\eta}/L<.60$.
Since $1/L<2.12$, the coupling and the conditional first moments
give
\[
 |d|\le3D_0+2.2|N|,\qquad |y|\le2D_0+|N|,\qquad
 |e|\le8D_0,\qquad \mathbb E_\pi d^2\le28D_0^2 .
\]
For the first two bounds take the maximum of the two nonnegative
quantities whose difference is being estimated. For the third use
$m\le2.12+1.272R$ and
$|\psi|\le1.27+1.07R$. To see the latter, put $B'=\nu-c$.
Then $B'-\mathbb E_\pi(\nu-Y_i^0)$ lies between
$\min(B',0)-1$ and $B'$, and $0\le-\theta m\le .236m$.
Use also $\nu<.764$, $s>.756$, $|\eta|/q<.061$ and $w_2>.193$.
The fourth bound follows by squaring the first.

The multiplier row bounds and $|\Delta_i|\le2\rho D_0$ now give
\begin{align}
 |\mathcal W_i|/\rho
 &\le25D_0|d|+30D_0|y|+3.2+
                   .32(d^2+\mathbb E_\pi d^2)\notag\\
 &\le800D_0^2+10N^2 .\label{du9:dom}
\end{align}
For instance the bounds on $|U_i|,|G_i|,|H_i|,|k_i|$ are
$(2,3,2.1,3.2)\rho$ by Cauchy--Schwarz. For the last line one
can use $90D_0|N|\le270D_0^2+7.5N^2$.

First take $10^{-6}\le\rho\le h_0$. On the complement of the
field square the conditional logarithm is at most
$20D_0^2+\log\sqrt2\le41(1+R^2)$ by \eqref{du9:dom}.
This event requires $R>10$. Using the density $R^3e^{-R^2/2}/2$,
both sides together cost at most
\[
                41\cdot10510\,e^{-50}<10^{-16}.
\]
On the field square use $\log x\le x-1$ and conditional centering.
For $V>32$ the program checks over $1/V\in[0,1/32]$ that
\[
 q'/V+h_0 A_0/V^2+h_0^2 B_*^2/(2V^2)\le .44 .
\]
It evaluates $a_0/V^2,B_0/V$ as polynomials in $1/V$.
The density prefactor including both normal densities is below
$20$. Since $1+\rho m_0+\rho^2(m_0^2+v_0)/2\ge0$, the remaining
excess over this polynomial on both labels and sides is at most
\[
    4\cdot400\cdot20\int_{32}^\infty e^{-.06V^2}\,dV<10^{-21}.
\]
Thus the total omitted contribution is less than $.0002\rho^2$.

For $0<\rho<10^{-6}$ apply $\log x\le x-1$ and conditional
centering on the entire space. Both omitted regions imply
$R_5=(R^2+N^2)^{1/2}>10$, since $V\le .77+.76R+|N|$.
On this event $|\mathcal W_i|\le1000\rho R_5^2$
by \eqref{du9:dom}. Bound the excess over the quadratic by
$\mathcal W_i^2e^{|\mathcal W_i|}/2$. The density of $R_5$
is bounded by $x^4e^{-x^2/2}$ at $x>0$, so both sides cost at most
\[
 10^6\rho^2\int_{10}^\infty x^8e^{-.499x^2}\,dx
 \le \rho^2\frac{10^{13}e^{-49.9}}{.998-.07}
 < 3\cdot10^{-9}\rho^2 .
\]
The integral estimate follows by integration by parts.
In both ranges the omitted cost is therefore bounded by a fixed
fraction of $\rho^2$, even arbitrarily close to the origin.

\paragraph{The final matrix check.}
Write $\xi^\top\mathcal V(\omega_1,\omega_2)\xi$ for the
second moment of the two frozen tilts $\mathcal W_i/\rho$,
averaged over sides and the entire space.
In the covariance calculation the frozen term adds
$\omega_i\gamma_i d$ and changes the four Gaussian coefficients
of $d$ by $(-\omega_i\alpha_j,0)$ before division by $\rho$.
Define $J_*(\omega_1,\omega_2)$ by
\[
  \xi^\top J_*\xi=
  \rho^{-2}\left[h_0\delta^2+\sum_i
    \big(.32h_0|\alpha_i|^2-\omega_i\alpha_i^\top\beta_i\big)\right].
\]
All second moments and their extra factor $9$ can be charged on
the whole space by nonnegativity. With $\omega_i=u_i$ the bound
\eqref{du9:trial} becomes
\[
 F-S\le -\rho^2+.0002\rho^2
 +\rho^2\xi^\top\left[(1+3h_0)\mathcal V+
                J_*+(h_0/3)R_*\right]\xi .
\]
Indeed summing the quadratic terms over the two sides gives
$\rho^2\mathcal V$ in matrix form. The cubic terms cost at most
$\rho^3(3\mathcal V+R_*/3)$. The displayed bracket is convex
in the frozen pair in quadratic form order, since $\mathcal V$
is an average of squares of affine forms and $J_*$ is affine.
At all four corners the program certifies the bracket below
$.99 I$ by rational Schur elimination, with the smallest
remaining pivot above $.063$. Since $|\xi|\le1$ this gives
the claimed inequality for every positive $\rho\le h_0$.

\paragraph{Equality on the full spaces.}
At $\rho=0$ all displacements in $X_+,X_-$ vanish. In
\eqref{mov10:div} the crossing is then a nonpositive symmetric
square and the only other terms are the negatives of the
divergences and the deficit charges. Thus $F\le F_E\le S$.
Equality forces both deficits and both conditional divergences
to vanish. The laws given the four observed fields are $\pi$.

To pass to the full laws, append the ordered original axes,
orthogonalizing at each step as in
\cite[Sections~43.3 and~43.5]{payoff}. Whenever the old
conditional laws are $\pi$, the strategy and score residuals
have zero old conditional mean, hence zero pairing with
each new axis measurable in the old fields.
The projection updates therefore leave the lengths and the
residuals unchanged. The objective loss equals the sum of
the two conditional mutual informations with the fresh
Gaussian images. Each step is nonincreasing, and the objective
at the initial and limiting spaces equals $S$. Thus these
mutual informations vanish at every step, so the conditional
laws remain $\pi$. Martingale convergence on the exhausting
fields proves equality of the full conditional laws, in the
same normalization. This proof imposes no spectral restriction
on a competitor.
\end{proof}
\section{The moving ellipsoids}\label{ell10:sec}
\subsection{The path in twelve dimensions}

At each time use the moments of Section~\ref{path10:sec} in the
residual normalization. Form the column $X(t)=(X_+,X_-)$ from
the five half sums followed by $\delta$ and the five half
differences followed by $\zeta=-r(z_1-z_2)/(2(1-r))$. The five
entries on side $i$ are $(\alpha_i,\beta_i,\gamma_i)$ in that
order. Proposition~\ref{loc10:entry} constrains $X(0)$.
We will use the following family of closed ellipsoids
\[
 \mathcal E_t=\{c_t+A_t^{\rm phys}\xi:\ |\xi|\le1\}.
\]
The data include affine choices of all multipliers that will be
used on the boundary. They may vary with both time and the point.

The array \path{code/barrier/knots.npy} is part of the statement
of the certificate. Its $33\times2\times15\times13$ binary64
entries are exact dyadics. The first index $j$ gives time $j/32$.
Interpolate every entry linearly between successive knots.
The second index specifies the even or odd mode. Each row acts
on $(1,\xi^\top)^\top$, and its meaning is as follows.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Rows & Even mode & Odd mode\\
\midrule
$0,1$ & half sum of $\alpha_i$ & half difference of $\alpha_i$\\
$2,3$ & half sum of $\beta_i$ & half difference of $\beta_i$\\
$4$ & half sum of $\gamma_i$ & half difference of $\gamma_i$\\
$5$ & $\delta$ & $\zeta$\\
$6$--$11$ & half sums of $U_i,G_i,H_i$ & half differences of $U_i,G_i,H_i$\\
$12,13$ & half sums of $k_i,f_i$ & half differences of $k_i,f_i$\\
$14$ & $v$ & $\zeta$ repeated\\
\bottomrule
\end{tabular}
\end{center}
For paired quantities the two sides are obtained by addition
and subtraction. The difference always takes side one first.
The first six rows of each mode define $c_t,A_t^{\rm phys}$.
The last row ensures $u_1=v+\zeta$ and $u_2=v-\zeta$ exactly.
No feasibility is asserted for every point of the ellipsoid.

The trial matrices were chosen by examining the quadratic
comparison at each time, solving for the auxiliary multipliers
and adjusting the trial near the affine end against quartic tests.
A useful guide to the scale was $.106(1-t)^{3/2}+.004t$.
Only the saved arrays and their specified linear interpolation
are used in the proof. No optimality or accuracy of this search
enters the certificate.
\subsection{Invertibility and the two endpoint inclusions}\label{loc10:ends}

Let $c_t+A_t^{\rm phys}\xi$ denote the physical coordinates
$(X_+,X_-)$ of the interpolated affine map for $|\xi|\le1$.
At each of the 33 knots take rows 0 through 5 from each mode,
even before odd, using zero-based indices. Column 0 gives the
center and columns 1 through 12 give the matrix. These matrices
are upper triangular with every diagonal entry above $.0014$.
Linear interpolation preserves both properties, so the inverse
map depends continuously on $t$.

Write $m=(m_0,0)$ and use $\mathsf M$ from
Proposition~\ref{loc10:entry}. The initial data satisfy
\[
 \|c_0-m\|_{\mathsf M}<10^{-12},\qquad
 (A_0^{\rm phys})^\top\mathsf M A_0^{\rm phys}\succ .106002^2 I .
\]
Consequently the closed $\mathsf M$-ball about $m$ of radius
$.106$ lies in the interior of the initial ellipsoid, by the
triangle inequality. For the last knot let $G_{\mathrm{end}}$ be the form
$\rho^2$ of \eqref{du9:metric}. The terminal checks give
\[
 c_1=0,\qquad
 (A_1^{\rm phys})^\top G_{\mathrm{end}} A_1^{\rm phys}\prec .010^2 I .
\]
Thus every point of the closed final ellipsoid satisfies
$\rho<.010<.025$.
Theorem~\ref{du9:ball} therefore gives $F\le S$ there.

For reproduction, \path{code/local/ends.py} reads each physical
coefficient as its exact dyadic rational. It reconstructs $G_{\mathrm{end}}$
by interval polarization using the archived anchor and
multiplier tables. It increases each midpoint diagonal by the sum
of the corresponding row's interval radii, which dominates the
interval error in quadratic form order. The matrix comparisons
then use rational Schur elimination.
\section{A bound for every boundary point}\label{upper10:sec}
\subsection{Rescaling the active ray}\label{g10:sec}

Use the moving axes and the notation of \eqref{mov10:div}. In every
set of four Gaussian fields put $B=\nu-c$ and $A=(h+\theta B)/L$.
Write $D_P=P\log(P/p)-P+p$, $k_0=-r/(1+r)$, $b_0=-r/(1-r)$,
$\zeta=b_0(z_1-z_2)/2$ and $u_1=v+\zeta,\ u_2=v-\zeta$ with
free scalar $v$. The vector $w$ in this subsection is the
stationary coefficient in $h=w^\top Z_2$.

\begin{proposition}[Active rescaling]\label{g10:prop}
Choose $q_i'=1+f_i>0$, vectors $U_i,G_i,H_i$ of length two and
scalars $k_i$. Define the conditional tilts
\begin{equation}\label{g10:xy}
 x_i=L^{-1}\left[\frac{\theta+u_i}{q_i'}(B+\Delta_i)
                 -\theta B+U_i^\top e_t+H_i^\top Z_2\right],
 \qquad y_i=\Delta_i-G_i^\top e_t .
\end{equation}
For $(x,y,k)$ let $\mathcal L(x,y,k)$ be the conditional log
moment generating function under $\pi$ of
$x L X+y(\nu-Y^0)+kJ$, after subtracting its conditional mean.
The full objective $F$ satisfies
\begin{equation}\label{g10:bound}
 F-S\le D_P+v^2/k_0-\zeta^2/b_0
       +\sum_{i=1}^2\left(C_i+\mathbb E\mathcal L(x_i,y_i,k_i)\right),
\end{equation}
where, for $j=3-i$,
\begin{align*}
 C_i={}&\tfrac12\left[(L^2-1)|\alpha_i|^2+|\beta_i|^2
                  -2\theta\alpha_i^\top\beta_i-\gamma_i^2\right]\\
 &+u_i\left(\mathbb E[m\Delta_i]-D^\top\alpha_i-a^\top\beta_i
             -\alpha_i^\top\beta_i\right)\\
 &-P\log q_i'+\tfrac12 L^2((q_i')^2-1)(1+|a_i|^2)\\
 &-\frac{f_i}{q_i'}\left[L^2(1+q)-p+u_i\mathbb E[m B]
                    +(\theta+u_i)\mathbb E[m\Delta_i]\right]\\
 &-U_i^\top(q_i'a_i-M_t a)
   -G_i^\top\big(\beta_i+B_t\alpha_j-\bar e_t\gamma_i+(I-M_t)D\big)\\
 &-\left(H_i+\frac{f_i}{q_i'}w\right)^\top(q_i'D_j-D)-k_i\delta .
\end{align*}
Here $\mathbb E[m Z_1]=\chi a+r w$ and
$\nu\mathbb E m=(1+r)(\chi+\chi q+\eta)$.
\end{proposition}

\begin{proof}
In \eqref{mov10:div} complete the square in the mean crossing as
in Theorem~\ref{du9:ball}, to bound $\mathcal A_r(z-z_*)$ above by
$v^2/k_0-\zeta^2/b_0+\sum_i u_i(z_i-z_*)$. Use
\[
 z_i-z_*=\mathbb E[(B+\Delta_i)(X_i-m)]+\mathbb E[m\Delta_i]
              -D^\top\alpha_i-a^\top\beta_i-\alpha_i^\top\beta_i .
\]
Change the strategy variable on the active ray to $\widetilde X_i=q_i'X_i$,
keeping the score unchanged. The divergence $\widetilde K_i$ of this
new pair from the same reference law satisfies
\[
 -K_i=-\widetilde K_i-P\log q_i'
       -f_i\mathbb E[X_i(h+\theta B)]
       +\tfrac12 L^2((q_i')^2-1)\mathbb E X_i^2 .
\]
This follows by change of variables on the active ray, whose
reference log density has linear coefficient $h+\theta B$
and quadratic coefficient $-L^2/2$. The total deficit term is
$-L^2(q_i')^2\varepsilon_i/2\le0$. The linear terms in $X_i$
in the preceding two displays and the term
$\theta\Delta_i(X_i-m)$ combine to
\[
 \left[\frac{\theta+u_i}{q_i'}(B+\Delta_i)
         -\theta B-\frac{f_i}{q_i'}h\right](\widetilde X_i-m)
       -\frac{f_i}{q_i'}m[(\theta+u_i)(B+\Delta_i)+h].
\]
On the active ray, integration of the derivative of the product of
$X$ with the reference density gives
$\mathbb E[m(h+\theta B)]=L^2(1+q)-p$.

Finally the three vector statistics $e_t(\widetilde X_i-m)$,
$e_t(Y_i^0-g)$ and $Z_2(\widetilde X_i-m)$ have expectations
$q_i'a_i-M_t a$, $\beta_i+B_t\alpha_j-\bar e_t\gamma_i+(I-M_t)D$
and $q_i'D_j-D$, respectively. For the last one use
$\mathbb E[Z_2 m]=D$, by the stationary Gaussian identities.
Insert their multipliers $U_i,G_i,H_i+f_i w/q_i'$ along with the
centered activity multiplier $k_i$. The added multiple of $w$
cancels the term in $h$ in the linear tilt. The conditional entropy
inequality with $\widetilde K_i$ now gives \eqref{g10:bound}.
\end{proof}

\subsection{A global fourth-order upper bound for the two rays}

For a real location $s$ set
\[
 J_0(s)=\int_0^\infty e^{s v-v^2/2}\,dv,\qquad
 j(s)=\log J_0(s),\qquad d(s)=1/J_0(s).
\]
We first record scalar bounds that do not depend on the fields.

\begin{lemma}[Computer assisted]\label{g10:scalar}
On the entire real line, $0<j''\le1$, $|j'''|\le .30$ and
$j^{(4)}\le .12$.
\end{lemma}
\begin{proof}
The derivatives through order four are the cumulants of the
normalized positive ray. With $m_s=j'(s)$, $v_s=j''(s)$ and
$g_s=j'''(s)$, integration by parts and differentiation give
\[
 m_s=s+d,\quad v_s=1-m_s d,\quad
 g_s=d(m_s^2-v_s),\quad
 j^{(4)}(s)=d(2m_s v_s-g_s)-m_s g_s .
\]
Here $d=d(s)$. Positivity of the variance and mean gives the
first bound. For $s\le-8$ the ray is stochastically dominated
by an exponential of rate $|s|$, by a decreasing density ratio.
Its $k$th moment is therefore at most $k!/|s|^k$.
For the absolute third central moment use
$|v-m_s|^3\le v^3+m_s^3$ and for the fourth cumulant use
$(v-m_s)^4\le v^4+m_s^4$ and discard the subtracted variance
square. The resulting bounds are $7/8^3$ and $25/8^4$.
For $s\ge8$ use $d\le e^{-s^2/2}$ and $m_s\le s+1$.
The displayed formulas then bound $|g_s|$ by
$((s+1)^2+1)e^{-s^2/2}$ and $|j^{(4)}(s)|$ by
$[2(s+1)+(s+2)((s+1)^2+1)]e^{-s^2/2}$.
Both bounds decrease there and are below $10^{-9}$ at $8$.

For $-8\le s\le 8$ the program \path{code/gauge/ray.cpp} evaluates the
four displayed formulas on $524{,}288$ closed intervals of
length $2^{-15}$, using outward interval operations as in Section~\ref{cert:elem}. The largest absolute
third derivative enclosure is below $.295744$ and the largest
upper endpoint for the fourth derivative is below $.114989$.
\end{proof}

\begin{proposition}[A signed cubic bound, computer assisted]\label{g10:four}
Put $P_*=\mathbb E_\pi J$, $V=P_*(1-P_*)$,
$\mu_A=j'(A)$, $v_A=j''(A)$, $d_A=j'''(A)$, and similarly for
$B$. Define $\ell=k+\mu_A x-\mu_B y$. For every real $x,y,k$
and every value of the fields,
\[
 \mathcal L(x,y,k)\le \tfrac12 H_2+\tfrac16 H_3+R_4 ,
\]
where
\begin{align*}
 H_2={}&P_*v_A x^2+(1-P_*)v_B y^2+V\ell^2,\\
 H_3={}&P_*d_A x^3+(1-P_*)d_B y^3
  +3V\ell(v_A x^2-v_B y^2)+V(1-2P_*)\ell^3,\\
 R_4={}&\frac{P_*x^4+(1-P_*)y^4}{200}
 +\frac{V}{40}\left[x^4+y^4+\ell^2(x^2+y^2)\right]\\
 &+\frac{x^4+y^4}{32}+.0241\,\ell^2(x^2+y^2)
       +\frac{\ell^4}{576}.
\end{align*}
\end{proposition}
\begin{proof}
Conditional on the active label, $LX$ has location $A$ on the
positive Gaussian ray. On the other label $\nu-Y^0$ has location
$B$. Define
\[
 D_A=j(A+x)-j(A)-\mu_A x,\qquad
 D_B=j(B+y)-j(B)-\mu_B y,\qquad
 b(u)=\log(1-P_*+P_*e^u)-P_* u .
\]
Conditioning on the label gives the exact expression
\[
 \mathcal L=P_*D_A+(1-P_*)D_B+b(\ell+D_A-D_B).
\]
By Lemma~\ref{g10:scalar},
\[
 0\le D_A\le x^2/2,\qquad
 |D_A-v_A x^2/2|\le |x|^3/20,\qquad
 D_A\le v_A x^2/2+d_A x^3/6+x^4/200 ,
\]
and the same bounds hold with $B,y$. Thus for $D'=D_A-D_B$
we have $(D')^2\le(x^4+y^4)/4$.

Write $p_u=P_*e^u/(1-P_*+P_*e^u)$ and $v_u=p_u(1-p_u)$.
The second through fourth derivatives of $b$ are $v_u$,
$v_u(1-2p_u)$ and $v_u(1-6v_u)$. Their respective upper,
absolute and upper bounds are $1/4$, $1/(6\sqrt3)$ and $1/24$.
Consequently
\begin{align*}
 b(\ell+D')&\le b(\ell)+b'(\ell)D'+(D')^2/8,\\
 b(\ell)&\le V\ell^2/2+V(1-2P_*)\ell^3/6+\ell^4/576,\\
 b'(\ell)D'&\le V\ell(v_A x^2-v_B y^2)/2
 +V|\ell|(|x|^3+|y|^3)/20
 +\ell^2(x^2+y^2)/(24\sqrt3).
\end{align*}
Use $2|\ell x^3|\le x^4+\ell^2x^2$ and its counterpart for $y$,
and $1/(24\sqrt3)<.0241$. Collecting the terms proves the claim.
The estimate needs no tail cutoff and retains the sign of the
entire degree-three contribution.
\end{proof}

\paragraph{A tighter bound using the ray variances.}
For constants $\epsilon,C>0$ suppose $T_A\ge x^2$ and $T_B\ge y^2$.
In Proposition~\ref{g10:four}, for each $(u,s)=(x,A),(y,B)$
one may replace the two terms
$u^4/32+.0241\,\ell^2u^2$ of $R_4$ by
\begin{equation}\label{g10:refine}
 \frac{(1+\epsilon)v_s^2 u^4}{32}
 +\frac{(1+1/\epsilon)T_s u^4}{3200}
 +.0241\,\ell^2u^2
          \left(v_s+\frac{C+T_s/C}{20}\right).
\end{equation}
Indeed $0\le D_s\le u^2(v_s+|u|/10)/2$ by the third derivative
bound. For $(D')^2/8$ first use $(D_A-D_B)^2\le D_A^2+D_B^2$,
then square this new estimate using
$(a+b)^2\le(1+\epsilon)a^2+(1+1/\epsilon)b^2$.
For the error in replacing $b'(\ell)$ by $V\ell$, use
$|D'|\le D_A+D_B$ and $|u|\le(C+T_s/C)/2$ in that estimate.
This gives \eqref{g10:refine} without any sign restrictions on
the tilts.

In particular, for an affine tilt $u=r_0+\sum_{j=1}^{12}r_j\xi_j$
on $|\xi|\le1$, whose coefficients can depend on the four fields,
one can take
\[
 T_s=\tfrac52 r_0^2+\tfrac53\sum_{j=1}^{12}r_j^2
\]
by weighted Cauchy--Schwarz since $2/5+3/5=1$. Thus the bound
is still quartic in $\xi$. Its evaluation can use moments of
field functions through degree six.
\subsection{Four polynomial tests on a sphere}\label{cor10:sec}

Fix the path parameter $t$. Use the half sums of
$(\alpha_i,\beta_i,\gamma_i)$ followed by $\delta$ as the six even
coordinates, and the half differences followed by $\zeta$ as the
six odd coordinates. The differences take side one first. Suppose
these twelve coordinates and the multipliers $v,U_i,G_i,H_i,k_i,f_i$
are affine functions of $\xi\in\mathbb R^{12}$ on $|\xi|=1$.
For example, an ellipsoid boundary is represented by an affine
map of this sphere. The calculation below also allows a nonzero
constant in every affine function.

For $\ell(\xi)=\ell_0+\ell_1^\top\xi$ write
$\ell^-=\ell_0-|\ell_1|$, $\ell^+=\ell_0+|\ell_1|$.
Use upper bounds $d_0$ on $|\delta|$ and $F_i$ on $|f_i|$
over the sphere, obtained from these endpoints. Require
$d_0<p$ and $F_i<1$. Define
\[
 N=\mathbb E[mB],\qquad
 d_i=\mathbb E[m\Delta_i]=\gamma_i\mathbb E m
             -(\chi a+r w)^\top\alpha_j,\qquad
 h_i=u_i-\theta f_i,\qquad \omega_i=\frac{h_i}{1+f_i}.
\]
Here $h_i$ is a displacement, distinct from the field $h$.
The two constants
\begin{equation}\label{cor10:end}
 \omega_i^-=\frac{\min(0,h_i^-)}{1-F_i},\qquad
 \omega_i^+=\frac{\max(0,h_i^+)}{1-F_i}
\end{equation}
enclose $\omega_i$ even if $h_i$ has a fixed sign.

\begin{lemma}[Computer assisted]\label{cor10:four}
For each of the four pairs
$(\Omega_1,\Omega_2)\in\{\omega_1^-,\omega_1^+\}
\times\{\omega_2^-,\omega_2^+\}$ use
\begin{align}
 x_i(\Omega_i)
 &=\frac{\theta\Delta_i+h_iB+U_i^\top e_t+H_i^\top Z_2
             +\Omega_i(\Delta_i-f_i B)}{L},\notag\\
 y_i&=\Delta_i-G_i^\top e_t .\label{cor10:tilt}
\end{align}
Write $\mathcal P_i(\Omega_i)$ for the polynomial upper bound on
$\mathcal L(x_i(\Omega_i),y_i,k_i)$ of
Proposition~\ref{g10:four}, with the refinement
\eqref{g10:refine}. Each bound may be constructed separately at
its endpoint. Put
\begin{align*}
 Q_0={}&\frac{\delta^2}{2p}-\frac{\delta^3}{6p^2}
      +\frac{\delta^4}{12p^3(1-d_0/p)}
      -(1+1/r)v^2-(1-1/r)\zeta^2 .
\end{align*}
On side $i$ let $J_t=I-M_t$ and define
\begin{align*}
 Q_{i1}={}&-U_i^\top J_t a-G_i^\top J_t D,\\
 Q_{i2}={}&\tfrac12\big((L^2-1)|\alpha_i|^2+|\beta_i|^2
                    -2\theta\alpha_i^\top\beta_i-\gamma_i^2\big)
            +u_i(d_i-D^\top\alpha_i-a^\top\beta_i)\\
 &+\tfrac12 p f_i^2-\delta f_i
       +\tfrac12 L^2\big((1+q)f_i^2+4f_i a^\top\alpha_i\big)
       -f_i(w^\top\beta_j+\theta d_i+N h_i)\\
 &-U_i^\top(\alpha_i+f_i a)
       -G_i^\top(\beta_i+B_t\alpha_j-\bar e_t\gamma_i)
       -H_i^\top(\beta_j+f_iD)-k_i\delta,\\
 Q_{i3}={}&-u_i\alpha_i^\top\beta_i+
       (\delta/2-p f_i/3) f_i^2
       +L^2(f_i|\alpha_i|^2+f_i^2 a^\top\alpha_i)
       -f_i(U_i^\top\alpha_i+H_i^\top\beta_j),\\
 Q_{i4}={}&-\delta f_i^3/3+
          \frac{(p+d_0)f_i^4}{4(1-F_i)}
          +\tfrac12 L^2 f_i^2|\alpha_i|^2 .
\end{align*}
Then $F-S$ is at most the maximum, over those four pairs, of
\begin{equation}\label{cor10:poly}
 Q_0+\sum_{i=1}^2\left[\sum_{l=1}^4 Q_{il}
       -\Omega_i f_i(d_i-f_i N)+\mathbb E\mathcal P_i(\Omega_i)\right].
\end{equation}
These are polynomials of degree at most four in $\xi$.
\end{lemma}

\begin{proof}
First rewrite the exact upper test in \eqref{g10:bound}, without
yet bounding its logarithms. Set
$H_0=L^2(1+q)-p=\theta N+w^\top D$, using
$\mathbb E[mZ_2]=D$ and the active integration identity in the
proof of Proposition~\ref{g10:prop}. The two terms of $C_i$
involving division by $q_i'$ combine as
\begin{align*}
 &-\frac{f_i}{1+f_i}
      \left[H_0+u_iN+(\theta+u_i)d_i+
                      w^\top((1+f_i)D_j-D)\right]\\
 &\qquad=-f_i\left(H_0+w^\top\beta_j+\theta d_i+N h_i\right)
                -\omega_i f_i(d_i-f_i N).
\end{align*}
Indeed $u_i=h_i+\theta f_i$ and
$\theta+u_i=(1+f_i)(\theta+\omega_i)$.
The same substitutions in \eqref{g10:xy} give exactly
$x_i=x_i(\omega_i)$ in \eqref{cor10:tilt}.

Now hold $\xi$ fixed and regard the two occurrences of each
$\omega_i$ in this rewritten test as a common independent
variable $\Omega_i$. Its contribution is affine plus the
conditional log moment generating function of an affine tilt.
The latter is convex by H\"older's inequality and remains convex
after integration. Finiteness follows from the positive ray
precisions and the finite second moments of the field
coefficients. Hence the maximum at the four corners bounds
the value at $(\omega_1,\omega_2)$. This step precedes every
Taylor estimate. In particular it requires no convexity of the
polynomials chosen at the endpoints.

For the remaining scalar terms use the absolutely convergent
series of the logarithm. In $D_P$ the term of degree $n\ge2$
is $(-1)^n\delta^n/(n(n-1)p^{n-1})$. Summing absolute bounds
from degree four onwards gives the quartic term of
$Q_0$, namely $\delta^4/(12p^3(1-d_0/p))$. For the other
logarithm use
\[
 -(p+\delta)\log(1+f_i)
 \le (p+\delta)(-f_i+f_i^2/2-f_i^3/3)
       +\frac{(p+d_0)f_i^4}{4(1-F_i)} .
\]
The terms $-p f_i+L^2(1+q)f_i-f_i H_0$ cancel. Expanding
$|a_i|^2=q+2a^\top\alpha_i+|\alpha_i|^2$ gives the displayed
$Q_{il}$. The crossing coefficients follow from
$1/k_0=-(1+1/r)$ and $1/b_0=1-1/r$.
At each fixed endpoint the tilts are affine in $\xi$.
Apply the fourth-order estimate there, with the field-dependent
square bounds in \eqref{g10:refine} fixed across the sphere.
This proves \eqref{cor10:poly}.
\end{proof}

For a tensor implementation let $\widehat\xi=(1,\xi^\top)^\top$.
In \eqref{cor10:poly}, a product of $l$ affine forms is represented
by the tensor product of their coefficient rows, padded by $4-l$
copies of the first coordinate row. Averaging the tensor over
all permutations of its four indices does not change its
contraction against $\widehat\xi^{\otimes 4}$. The two mode rows
for $\delta,\zeta$ are used separately, while the other two-sided
quantities are recovered by adding the odd rows to the even rows
for side one and subtracting them for side two. In particular
$u_1=v+\zeta$ and $u_2=v-\zeta$ have no further factor of two.
\subsection{Validated stationary moment table}\label{mom10:tab}

Here $x,y$ are independent standard normal coordinates. Write
$s,t,\nu,\lambda,\chi,\eta$ for the six coordinates of the stationary root box,
$\theta=-.45\chi$, $L^2=\lambda+\theta^2$,
$p=\lambda(1+s^2-t^2)-\theta(\chi+2\eta)$ and set
\[
 B=\nu-sx,\qquad h=(-.45\eta/s)x+
       \sqrt{\lambda t^2-(.45\eta/s)^2}\,y,\qquad
 A=(h+\theta B)/L .
\]
Use the following scalar notation only within this subsection.
Set $J(u)=\int_0^\infty \exp(uz-z^2/2)\,dz$,
$r_A=1/J(A)$, $r_B=1/J(B)$ and
\begin{align*}
 P&=\frac{\sqrt p\,J(A)}{\sqrt p\,J(A)+LJ(B)},&
 a&=A+r_A,& b&=B+r_B,& V&=P(1-P),\\
 v&=1-a r_A,& w&=1-b r_B,&
 d_A&=r_A(a^2-v),& d_B&=r_B(b^2-w),\\
 m&=Pa/L,&\psi&=B-(1-P)b-\theta m .
\end{align*}
Thus $P$ in this table is the conditional activity.
For $R_j$ take the list $a^i b^k$, $i+k\le j$, first increasing
$i$ and for each $i$ increasing $k$, including zero exponents.
The list of 58 factors in order is
\begin{gather*}
 Pv,\ (1-P)w,\ VR_2,\ Pd_A,\ (1-P)d_B,\ VvR_1,\ VwR_1,\\
 V(1-2P)R_3,\ P,\ 1-P,\ V,\ R_4,\ v^2,\ w^2,\ vR_2,\ wR_2 .
\end{gather*}
For each factor we integrate its product with all 70 monomials of
degree four in $(1,x,y,m/s,5\psi)$. A second table uses the
six factors $R_2$ with all 210 monomials of degree six.
Each record gives the factor index, four or six nondecreasing
feature indices (all zero based), and two bounds.
The $4{,}060$ quartic and $1{,}260$ sextic intervals from
\path{code/moments/table.cpp} have widths below $2.08\cdot10^{-8}$
and $3.19\cdot10^{-7}$, respectively. To include independent
standard normal features we replace their factors by ones in
the table lookup and multiply by their individual moments.
The moments of orders zero through six are $1,0,1,0,3,0,15$.

\paragraph{Integration rule.}
Use composite midpoints with spacings $1/74,1/32$ over $[-13,13]^2$.
The normal densities enter the sum without renormalization.
The same rule is used for the six stationary equations below.
The following bounds hold on the entire original root enclosure.
There $|A|<11.4$, $|B|<10.7$, and $A$ has coefficients in
$x,y$ bounded by $.421,.418$ respectively in absolute value.
Shift one variable at a time into the complex plane, by imaginary
distance at most $.17$ for $x$, $.40$ for $y$. Thus the respective
bounds on $(|\Im A|,|\Im B|)$ are $(.072,.129)$ and $(.168,0)$.

For real $z$, $(\log J)'(z)\in(0,1+z_+]$ and
$0<(\log J)''(z)\le1$, by the truncated normal formula.
At $z+i u$ divide $J$ by $J(z)\exp(iu(\log J)'(z))$.
The result is a centered characteristic function within $u^2/2$
of one. This follows by removing the constant and linear terms
from the complex exponential and bounding the remainder by
half the squared argument. Thus the two summands of the
denominator of $P$ differ in argument by at most
\[
 12.4|\Im A|+11.7|\Im B|+.03<2.45 .
\]
Here the $.03$ bounds the two disk angles together.
Projection on the bisector gives $|P|,|1-P|<3.1$.
Also $|J'(z+i u)|\le J'(z)$ and the modulus ratio for $J$
is at least $1-u^2/2$. Hence $|a|<13$, $|b|<12$,
$|r_A|,|r_B|<25$. All integrands are analytic there.
The feature magnitudes are below $360$ and the 58 factors
below $2\cdot10^5$. The six factors $R_2$ have magnitudes
below $169$. Thus $5\cdot10^{17}$ bounds every product.
For the six equations a bound $10^5$ suffices by their formulas.

For a one-dimensional midpoint spacing $1/H$ and strip
height $d$, use the rectangular contour and the kernel
$(1+\exp(-2\pi i H z))^{-1}$ as in Section~\ref{cert:strip}.
Its residues give the midpoint sum. Removing one on the lower
half gives the desired integral by deformation. The remaining
kernels are bounded by $(\exp(2\pi H d)-1)^{-1}<5\cdot10^{-35}$
on the horizontal edges and by one on the two end segments,
since $13H$ is an integer. The complex normal density is bounded
by one, and by $e^{-13^2/2}$ on the end segments.
Replace the two integrals successively, charging at most 26 for
the other coordinate. For a product bound $M$, the total error is at most
\[
  2\cdot26 M\big(52\cdot5\cdot10^{-35}+1.6e^{-13^2/2}\big).
\]
For the real Gaussian tail, with $R^2=x^2+y^2$ we have
$|A|,|B|\le1+R$, $a,b\le 2+R$, $0<v,w\le1$.
The features are bounded by $15(2+R)$ and each factor by
$5(2+R)^4$, with the sharper $(2+R)^2$ for $R_2$.
A majorant for all products and all six equations
is $2\cdot10^7(2+R)^8$. Its integral on $R\ge13$ is below
$2\cdot10^{-20}$ by expanding the power, or by
$(2+R)^8\le(15/13)^8 R^8$ and integration by parts.
The program allows $10^{-12}$ for integration and tails in the
table, and $2\cdot10^{-16}$ in each stationary equation.

\paragraph{Root refinement.}
Use \cite[Section~36]{payoff} with $(X,Y)=(y,-x)$. Set $u=Pa$,
$z=(1-P)b$, $d=\theta/L$ and $\mathcal R=uz-d(P+Au-u^2)$.
The stationary equations equate
\[
 \mathbb E (u^2,\psi^2,z+du,P,\mathcal R,u\psi)
   =(L^2s^2,\lambda t^2,\nu,p,L\chi,L\eta).
\]
Let $D$ be the difference with the expectation replaced by the
discrete sum, and $c$ the center of the original box. Its root
parameter $x_*$ satisfies
\[
  M(x_*-c)\in-D(c)+[-2\cdot10^{-16},2\cdot10^{-16}]^6 ,
 \qquad M=\int_0^1 D'(c+u(x_*-c))\,du .
\]
Interval differentiation of the discrete sum on the original box
encloses $M$, using $J'(A)=1+AJ(A)$ and the same identity at $B$.
Only the values of the quadrature error enter this argument.
Interval elimination with sign-checked pivots gives intervals of
width below $3.3\cdot10^{-11}$ in every coordinate. Intersect with
the original box and use the result in the table. The existence
and identification of the root are supplied by the computer-assisted
\cite[Theorem~82]{payoff}.

\paragraph{Arithmetic.}
The table uses the interval arithmetic of Section~\ref{cert:elem} with the same binary64 assumptions. To reduce rounding losses in the mesh data and ray
coefficients we also use round-to-nearest arithmetic with at least
64 significand bits, inflating endpoints by $2^{-60}$ times the
absolute value plus $10^{-250}$. Normalizing constants use
$\sqrt{\pi/2}$ to 31 decimals with this inflation. For the
exponential we divide the input by 256, use the degree-24
Taylor polynomial with allowance $10^{-26}$ on $[-.65,.65]$,
then square eight times. At grid centers $j/128\in[-16,16]$
we compute $J$ by its series through degree 48 when $|u|<1$,
allowing $10^{-26}$ for the remainder. Indeed the coefficients
start with $\sqrt{\pi/2},1$ and satisfy $c_j=c_{j-2}/j$ thereafter,
so the first omitted terms and their geometric bounds suffice.
For $u\le-1$ use the ratios of successive ray moments,
$R_j=j/(|u|+R_{j+1})$, $R_{1025}\in[0,1025]$ and
$J(u)=1/(|u|+R_1)$ by integration by parts.
For $u\ge1$ use $J(u)=\sqrt{2\pi}\exp(u^2/2)-J(-u)$.

From each center $u$ use its degree-15 Taylor polynomial to
the right, with coefficients $c_0=J(u)$, $c_1=1+uJ(u)$,
$c_k=(u c_{k-1}+c_{k-2})/k$. The remaining terms up to
distance $1/128$ sum to at most
$32^{-16}J(u+1/4)<80\cdot32^{-16}J(u)$
by positivity and the log derivative bound. The program checks
that all stored coefficients are nonnegative and that the sum
of their absolute errors weighted by $(1/128)^k$ is below
$10^{-14}J(u)$ at each center. Subtraction of the dyadic center
from its binary64 argument is exact by the factor-two rule
except possibly in the cell adjacent to zero on the negative
side. In this cell the error is at most $2^{-59}$, absorbed
by the same log derivative bound. Horner evaluation of the positive
polynomial uses at most 30 rounded operations. The relative
allowance $4\cdot10^{-14}$ covers evaluation, coefficient errors
and truncation. The final intervals include root, quadrature
and rounding errors.

\section{Certifying a quartic on a sphere}\label{sos10:sec}

A polynomial of degree at most four in twelve variables can be
written as $Q[x]=\langle Q,x^{\otimes4}\rangle$ with
$x=(1,\xi)$, by supplying each monomial of degree $j$ with
$x_0^{4-j}$. We need an upper bound valid for every $|\xi|=1$.
The test below allows errors both in the coefficients of the
polynomial and in a proposed sum of squares. The coefficients of
$Q$ need not be symmetric.

Use $n=13$ coordinates including $x_0$ and $d=n(n+1)/2=91$.
Let $z$ collect the products $x_i x_j$ for $0\le i\le j<n$
in lexicographic order, and put
\[
 R(x)=x_0^2-\sum_{i=1}^{n-1}x_i^2.
\]
For a quartic $D$ let $D_\alpha$ denote its coefficient after
grouping all monomials with the same sorted list $\alpha$ of four
indices. Write $w_\alpha$ for the number of distinct permutations of
that list. The symmetric tensor representing $D$ has entries
$D_\alpha/w_\alpha$ on each such group. Consequently
\begin{equation}\label{sos10:norm}
 |D(x)|\le 4\left(\sum_\alpha D_\alpha^2/w_\alpha\right)^{1/2}
 \quad\text{when }x=(1,\xi),\quad |\xi|=1,
\end{equation}
since $|x|^2=2$ and $\|x^{\otimes4}\|_{\rm F}=4$.

\begin{lemma}[Integer test for the sphere]\label{sos10:test}
Let $\widehat Q$ be a binary64 tensor, with entries interpreted
exactly, and suppose $\|Q-\widehat Q\|_{\rm F}\le e$.
Choose $h=2^k$, $0\le k\le90$ integral, and round $h^2\widehat Q$
entrywise to the nearest integer tensor $U$. For any integer $a$,
$d$ by $d$ integer matrix $C$ and integer $d$-vector $b$, form
\begin{align*}
 D(x)&=U[x]+a x_0^4+|Cz|^2+R(x)b^\top z,\\
 N&=\sum_\alpha (24/w_\alpha)D_\alpha^2,\qquad
 L=4\left(1+\left\lfloor\sqrt{\lfloor N/24\rfloor}\right\rfloor\right)
         +2n^2 .
\end{align*}
Let $\underline m$ be any lower bound on $(a-L)/h^2$.
For every $|\xi|=1$,
\[
 Q[(1,\xi)]\le -\underline m+4e.
\]
In particular, if the upper bound to be tested is $Q[x]+b_0$,
with $b_0$ an additional uniform allowance, the strict negativity
test passes when
\begin{equation}\label{sos10:pass}
                  \underline m>4e+b_0 .
\end{equation}
\end{lemma}
\begin{proof}
Every $w_\alpha$ divides $24$. The integer inside the parentheses
in $L$ exceeds $\sqrt{N/24}$. By \eqref{sos10:norm} this accounts
for the entire polynomial residual. The entries of
$h^2\widehat Q-U$ have absolute value at most $1/2$, so their
Frobenius norm is at most $n^2/2$, accounting for the last term
in $L$. On the sphere $R(x)=0$ and $|Cz|^2\ge0$. Hence
$h^2\widehat Q[x]\le L-a$. A final application of
Cauchy--Schwarz bounds the change to $Q[x]$ by $4e$.
\end{proof}

\paragraph{Arithmetic of the replay.}
The routine \texttt{check\_int} in \path{code/barrier/verify.py}
uses trial values for the constant, a square factor
and a multiplier. Its integer check scales the factor by $h$ and
the other two by $h^2$, then rounds to nearest to obtain $C,a,b$.
It checks that the entries of $C$ have magnitude at most $2^{25}$
and that $U,a,b$ have magnitudes at most $2^{54}$. Multiplication
of finite binary64 inputs by these nonnegative powers of two is
exact within range. The check rejects overflows and nonfinite
values. Rounding of the trial values is free because the lemma
allows arbitrary integers $a,C,b$.

The program computes $C^\top C$ and all $D_\alpha$ with signed
64-bit integers. Each product sum has absolute sum bounded by
$91\cdot 2^{50}$. For a given $\alpha$ at most $24$ entries
each of the Gram matrix and $U$ contribute, together with the
constant and at most $13$ terms from $R(x)b^\top z$. Thus the
absolute sum at every stage is bounded by
\[
 24\cdot91\cdot2^{50}+(24+1+13)\cdot2^{54}<2^{62}.
\]
The operations giving $N,L$ and $a-L$ use arbitrary precision
integers, including integer square root. The program converts
$a-L$ to nearest binary64, rescales by $2^{-2k}$ and takes one
representable step toward $-\infty$ to obtain $\underline m$.
The magnitude of any nonzero exact quotient is at least $2^{-180}$.
The preceding bounds and the $1{,}820$ possible sorted lists
also keep the quotient far below overflow. The rescaling is
therefore exact, and the last step covers conversion rounding.

\paragraph{Finding and storing the trial matrices.}
The search uses $y=(s,\xi)$ with $s>0$. In the vector of quadratic
monomials of $y$, multiply off-diagonal products by $\sqrt2$.
The squared norm of the resulting vector is $(1+s^2)^2$ on the
sphere. A Gram matrix representing $-\widehat Q[x]$ there with
smallest eigenvalue $\lambda$ suggests the margin
$\lambda(1+s^2)^2$. The search alternates eigenvalue clipping
with projection onto the affine space of Gram representations,
using extrapolation. If the polynomial is invariant under a
joint sign change of the final six coordinates, the two parity
classes of the quadratic monomials can be treated separately.

For the projection, symmetrize the four tensor indices. On the
cone $y^\top T y=0$, $T=\operatorname{diag}(-s^{-2},1,\ldots,1)$,
one is free to add the symmetrization of $T\otimes M$ for any
symmetric $M$. Contracting this symmetrization against $T$ on
two indices gives
\[
 \tfrac16\big(\|T\|_{\rm F}^2M+2T^2M+2MT^2+
                      \langle T,M\rangle T\big).
\]
Thus orthogonal removal of this freedom involves a diagonal
linear system with a rank-one correction. To construct the
trial factor, subtract a trial eigenvalue times the identity
from the Gram matrix and take a Cholesky factor, restoring
the monomial weights and the scale $s$. Fit the multiplier by
least squares in the norm of \eqref{sos10:norm}.

The array file \path{code/barrier/proof.npz} stores a constant,
a square factor and a multiplier for each test. Factors are in
binary32 and the other two arrays in binary64. Every stored number
is interpreted exactly. The routine \texttt{check\_int} tests the
full tensor including any coefficients omitted in the search.
The inequality \eqref{sos10:pass} is independent of the accuracy of
the search, matrix factorizations and least-squares fits.

\paragraph{Second integer calculation.}
For all tests \path{code/barrier/independent.py} uses $h=2^{48}$
and ordinary unbounded integers, multiplying out the squares row
by row. It sorts each individual product into a four-index list.
With $E$ the computed upper allowance for $4e$, it checks
\[
 A'=a-2n^2-h^2(E+1/200000)>0,\qquad 24(A')^2>16N
\]
by rational arithmetic. This compares the unrounded square root
directly. It proves $Q[x]<-5\cdot10^{-6}$ by the same argument.
This calculation shares the coefficient enclosures with the first
check. It independently tests the integer polynomial comparison.
\section{A uniform bound on the moving boundary}\label{it10:sec}

\begin{proposition}[Boundary exclusion, computer assisted]\label{it10:boundary}
Under the preceding arithmetic assumptions and those below, for
any $0\le t\le1$ and any full law in the comparison of
Section~\ref{path10:sec}, the condition $X(t)\in\partial\mathcal E_t$
implies
\[
                         F-S<-5\cdot10^{-6}.
\]
\end{proposition}

\begin{proof}
We give the coefficient construction, the continuous interpolation
test and its error bounds. The arrays and executable comparisons
are in \path{code/barrier/}. There are no samples of possible
competitors in the acceptance test.

\paragraph{Gaussian coordinates.}
In the notation of Section~\ref{path10:sec} put
$H=\sqrt{\mu-r^2 w_1^2}$, $a'=w_1\tau/H$, $b'=w_2/H$.
Using four independent standard normals $x,y,z_3,z_4$, take
\[
 Z_1=\binom{x}{r(b'y-a'z_3)+\tau z_4},\qquad
 Z_2=\binom{rx+\tau(a'y+b'z_3)}{b'y-a'z_3}.
\]
Since $(a')^2+(b')^2=1$, the covariances are correct and
$w^\top Z_2=rw_1x+Hy$. Thus $m,\psi$ depend on just $x,y$.
With $Z_3=(Z_2-rZ_1)/\tau$, the vectors $Z_1,Z_2,e_t$ are linear
in the seven features $\sigma=(1,x,y,m/s,5\psi,z_3,z_4)^\top$.

\paragraph{Moment contractions.}
Fix a corner of Lemma~\ref{cor10:four} and one of the two sides.
The affine tilts have the form $x_i=\sigma^\top M_x\widehat\xi$,
$y_i=\sigma^\top M_y\widehat\xi$ and $k_i=M_k\widehat\xi$.
Use \eqref{g10:refine} with $\epsilon=7/10$, $C=7/5$.
For example, the majorant $T_A$ for $x_i^2$ is
\[
 T_A=\sigma^\top M_x
       \operatorname{diag}(5/2,5/3,\ldots,5/3) M_x^\top\sigma.
\]
The seven-by-seven middle product contracts two indices of the
sixth-order table. All remaining products use the fourth-order
table of Section~\ref{mom10:tab}. In the zero-based indexing
of that table the six factors of $R_2$ within $R_4$ are
$29,30,31,34,35,38$.

More explicitly, in \path{tube.py} the function \texttt{tensor}
forms the fixed terms of the polynomial in sixteen coordinates
corresponding to the seven coefficients of each tilt, the activity
multiplier and a constant. Powers of $\ell$ are expanded by the
multinomial formula for $k+\mu_A x_i-\mu_B y_i$. A lower-degree
term is padded with constants. The function \texttt{newt}
adds both variance refinements after the sixth-order contraction.
Acting in each slot by the stacked rows of $M_x,M_y,M_k$ and the
constant row gives the thirteen-coordinate tensor. Add the scalar
terms of \eqref{cor10:poly} by outer products of their rows.
This implements the complete polynomial inequality.

\subsection*{Covering the continuum}
Divide $[0,1]$ into the $128$ \emph{closed} intervals
$I_d=[d/128,(d+1)/128]$. None crosses a knot in its interior.
Write $t=(2d+1+u)/256$ with $|u|\le1$. If $d=4j+l$, the weights
on knots $j,j+1$ are $1-h,h$ with $h=(2l+1+u)/8$. For every
scalar or array keep an entrywise enclosure
\[
           X=X_0+uX_1+\Delta_X,\qquad |\Delta_X|\le R_X .
\]
The root parameters have centers
\[
 (.75689526137,.48312408085,.76304775750,
   .16978387792,.52413578897,-.03465272999)
\]
and radii $10^{-10}$, containing the refined box of
Section~\ref{mom10:tab}. The moment tables use their own enclosures
at the same root. Their use as separate intervals requires no
independence. For $G=I-(1-t^2)R$, $d_G=\sqrt{\det G}$ the
two-dimensional inverse square root is evaluated by
\[
 A_t=\frac{\operatorname{adj}(G+d_G I)}
                 {d_G\sqrt{\operatorname{tr}G+2d_G}} .
\]

Take a uniform enclosure for each affine scalar row $b$ acting
on $\widehat\xi$. The extreme values of the linear part in $u$
occur at $u=\pm1$ for each $\xi$. Evaluate both resulting rows by
their constant plus or minus the Euclidean norm of their last
twelve entries and enlarge by the constant and tail norm of the
radius row. Include zero. This gives $d_0,F_i$ and the numerator
bounds in \eqref{cor10:end} on the entire cell. The replay checks
$d_0<.30<p$ and $F_i<.75$. Using these fixed corner choices
throughout each cell is valid by the convexity argument in
Lemma~\ref{cor10:four}.

Let $Q_0',Q_1',R_Q$ be the resulting tensor arrays for one
corner. At $u=\pm1$ test the binary64 arrays $\widehat Q_\pm$
formed as $Q_0'\pm Q_1'$. Write $\operatorname{Sym}$ for the
average of the 24 index permutations. After including the endpoint
addition errors in $R_Q'$, a uniform cost for the residual is
\[
 E\ \ge\ 4\|\operatorname{Sym} R_Q'\|_{\rm F}.
\]
Indeed the symmetric part of the true error is bounded entrywise
in magnitude by this symmetrized nonnegative radius. At any $u$
the tensor contraction is bounded by the convex combination of
the two endpoint contractions, with weights $(1\mp u)/2$,
plus $E$. Crucially, the endpoint tests concern a linear
enclosure of the entire cell. Direct tests at the physical
endpoints alone would leave the interior undecided.

\subsection*{Arithmetic bounds}
The following details specify the numerical hypothesis in addition
to that of the inherited interval code. Use IEEE binary64 rounding
to nearest with gradual underflow, correctly rounded elementary
arithmetic and square roots, and conventional dot products formed
by products and sums or fused multiply-adds. All arrays and
integer conversions must be within range. Put $\varepsilon=2\cdot10^{-13}$
and $\delta_0=10^{-250}$. In \path{tube.py}, padding a nonnegative
radius $r'$ means evaluating $(1+\varepsilon)r'+\delta_0$.
For addition, sum the radii plus $\varepsilon$ times the sum of
the magnitudes of all four center and linear coefficients, and
pad. For a product, including an outer product or a matrix product,
the center and slope are $X_0Y_0,\ X_1Y_0+X_0Y_1$. With
$B_X=|X_0|+|X_1|$ and $B_Y$ analogous, pad
\[
 |X_1||Y_1|+R_X B_Y+(B_X+R_X)R_Y+\varepsilon B_X B_Y .
\]
Here each product uses the same index contractions as the intended
product. The first three terms follow by expansion with $|u|\le1$.

For a positive scalar argument set $d=|X_1|+R_X$ rounded up and
use a positive lower bound $l$ for $X_0-d$, obtained by a
relative reduction $\varepsilon$ and subtraction of $\delta_0$.
The code requires $l>10^{-6}$. For the reciprocal and square root
use center $f(X_0)$, slope $f'(X_0)X_1$, and padded radius
\[
 |f'(X_0)|R_X+C d^2+
 \varepsilon\big(|f(X_0)|+|f'(X_0)X_1|\big),
 \quad C=\begin{cases}
 (X_0^2 l)^{-1}&\text{reciprocal},\\
 1/(8l^{3/2})&\text{square root}.
 \end{cases}
\]
These follow respectively from the exact division remainder
and Taylor's theorem. In all products the contracted dimension
is at most 49. With unit roundoff $2^{-53}$, the bound
$k2^{-53}/(1-k2^{-53})$ for $k\le 500$ is below
$5.6\cdot10^{-14}$. This covers the separate center and slope
sums, and the nonnegative radius operations within each update,
including the extra sums in the matrix product rule. The
coefficient $\varepsilon$ covers center and slope errors, and
the final padding covers rounding in the radius. Subnormal
errors are covered by the absolute padding.

For the fixed coefficient tensor each table midpoint receives
an extra $\varepsilon$ times its magnitude before propagation
of the table radius. The fixed linear combinations are applied
again with absolute coefficients to those radii and an extra
$\varepsilon$ times each input magnitude. This covers decimal
reading, normal moment factors, multinomial coefficients, the
short sums and symmetrization. The row norms above use an extra
$\varepsilon$ times the center and slope norms and twice the
combined allowance, with an absolute guard $10^{-100}$. For the
final tensor use
\[
 R_Q'=R_Q+\varepsilon(|Q_0'|+|Q_1'|)+\delta_0,\quad
 E=4.00000001\|\operatorname{Sym}R_Q'\|_{\rm F}+10^{-100},
\]
with the scalar additions applied entrywise where appropriate.
The factor covers addition and the norm of $13^4=28{,}561$
entries, even allowing $60{,}000$ successive roundings in
the sum of squares. The absolute guard also covers underflow
in that sum.

\paragraph{Acceptance.}
For every cell, every corner and both signs we tested
Lemma~\ref{sos10:test}. The smallest computed $\underline m-E$
was above $5.17\cdot10^{-6}$. It occurred at $d=127$, the corner $(\omega_1^-,\omega_2^-)$ and the positive interpolation endpoint.
The smallest ratio $\underline m/E$ exceeded $2.97$.
The separate integer calculation proved a strict margin
$1/200000$ for every test. The file \path{results/ledger.txt}
gives all $1{,}024$ rows. The interpolation argument and
\eqref{cor10:poly} give the claimed bound.
\end{proof}
\clearpage
\groupmark{IV \quad Identification and consequences}
\section{First contact and consequences for the count}\label{cl10:sec}

\begin{proof}[Proof of Theorem~\ref{in10:global}]
Fix any feasible pair of full tower laws with $F\ge S$.
All projections below are taken on this one pair. In particular
its value $F$ is fixed. By Proposition~\ref{path10:exist} and the
continuity in Section~\ref{path10:sec}, the displacement $X(t)$
is continuous. The matrices in Section~\ref{loc10:ends} are
invertible throughout. Thus the scalar
\[
                 d(t)=\left|(A_t^{\rm phys})^{-1}(X(t)-c_t)\right|
\]
is continuous, including at all knots.

Proposition~\ref{loc10:entry} and the initial inclusion give
$d(0)<1$. If $d(t')\ge1$ for some $t'$, the intermediate value theorem gives $t\le t'$ with $d(t)=1$, so $X(t)\in\partial\mathcal E_t$ and Proposition~\ref{it10:boundary} gives $F<S$, a contradiction. Hence $d(t)<1$ for all $t\in[0,1]$. At time one the terminal inclusion
gives $\rho<.010$ on the stationary observations.
Theorem~\ref{du9:ball} now yields
\[
                       0\le F-S\le-.009\rho^2 .
\]
Its equality statement identifies the full pair. Conversely
\cite[Proposition~97]{payoff} gives the stationary law of value $S$.
For its stability hypothesis, the map at time one in
\eqref{path10:bound} is the derivative covariance map of \cite{payoff}
in the basis $e=P_0(m,\psi)^\top$. Indeed input covariance $K$
induces the covariance displayed in the proof of
Proposition~\ref{path10:exist} with $W$ replaced by $K$.
Conjugating by the invertible change between $(\psi,m)$ and $e$
gives exactly the map in that proposition. Positivity and the bound on $W$
therefore give spectral radius at most $.95$.
\end{proof}

\paragraph{What the argument requires at the boundary.}
The preceding stability check concerns the stationary reference.
No spectral inequality on the competitor is invoked. The observed
law may be asymmetric, may have a positive stored second moment
deficit and need only have the second moments in Section~\ref{in10:var}. Conditional
entropy at a superlevel law is finite by the second moment bounds
and $F\ge S$. Conditioning on fewer fields preserves finiteness.
The moments through order six integrated in Section~\ref{mom10:tab}
are those of known Gaussian functions. In particular there is
no requirement of a sixth moment of a competing strategy or score.
The argument uses neither continuity of conditional entropy in
$t$ nor any choice of a maximizing competitor as a function of $t$.

\begin{proof}[Proof of Theorem~\ref{in10:count}]
If $\Pr\{L_n(r_0)>S+\epsilon\}$ stayed bounded away from zero on
a subsequence, the upper transfer of Section~\ref{in10:var} with all supports and ties allowed
would give a feasible law with $F\ge S+\epsilon$. This contradicts
Theorem~\ref{in10:global}. For the opposite tail, Theorem~\ref{cert:count}
gives $\Pr\{L_n(r_0)<S-\epsilon\}\to0$. The full replay for this
input covers all $6{,}993$ unordered pairs. Its largest upper
enclosure occurs at the zero-based pair $(42,39)$ and equals
$-0.000003150697563066121453$ to the recorded precision.
This is strictly below $-10^{-10}$.

Boundedness now gives $a_n(r_0)\to S$. For each prescribed
$r_n\to r_0$, interior equicontinuity in Section~\ref{in10:var} implies
$a_n(r_n)-a_n(r_0)\to0$. The deviation bounds there with $M=2$, uniform in $r$ near $r_0$, are summable, and Borel--Cantelli gives $L_n(r_n)-a_n(r_n)\to0$ almost surely.
Boundedness gives convergence in every finite $L^a$.
For the prescribed support sequence, use
Corollary~\ref{cert:band} with $M=2$ for each of a countable
sequence of tolerances decreasing to zero. Eventually both $r_n$
and $k_n/n$ belong to the corresponding bands. Borel--Cantelli
gives the lower limit $S$, and $Z_{n,k_n}(r_n)\le N_n(r_n)$
gives the upper limit. The probability-one event can depend on
the sequences. The last assertion follows from
Corollary~\ref{cl10:support} below.
\end{proof}

\subsection{The equilibria carrying the exponential rate}

The equality case yields a further conclusion at the fixed
correlation. Give both equilibrium strategies empirical quadratic
norm one, so a strategy vector $x$ has $\sum_j x_j^2=n$.
Take ties in the matrices $X/\sqrt n$ and
$(r_0X+\sqrt{1-r_0^2}Y)^\top/\sqrt n$ with these strategies,
as in Section~\ref{in10:var}. Let $k$ be the common support size. Put
\[
             v_*=(p,\nu/\sqrt{1+q},\nu/\sqrt{1+q}).
\]

\begin{corollary}[Computer assisted]\label{cl10:support}
For every fixed $\epsilon>0$, there exists $\delta>0$ such that
with probability tending to one the number of equilibria with
$\|(k/n,t_1,t_2)-v_*\|_\infty\ge\epsilon$ is less than
$\exp(n(S-\delta))$. Their proportion among all equilibria is
at most $\exp(-n\delta/2)$ with probability tending to one.
\end{corollary}
\begin{proof}
Use the indicated closed set as the restriction $D_n$ in
the upper transfer of Section~\ref{in10:var}. Suppose no such $\delta\in(0,S)$ exists. For
each sufficiently large integer $j$, failure at $\delta=1/j$
gives a feasible pair in the closed set with $F\ge S-1/j$.
The attainment conclusion for closed restrictions in \cite[Proposition~96]{payoff} then gives a pair of value at least $S$ in this set.
By Theorem~\ref{in10:global} this must be the stationary pair.
Its activity is $p$ and the squared norm of each conditional
strategy mean is $q$, so its raw triple is exactly $v_*$,
a contradiction. For the proportion use the lower tail in
Theorem~\ref{in10:count} with tolerance $\delta/2$.
\end{proof}

\section{Persistence near the certified correlation}\label{persist:sec}

The finite comparisons were made at one correlation. To extend their
conclusion we use strict local inequalities and sequential compactness of
superlevel sets of the two variational problems along correlations
tending to $r_0$, in the weak topologies named below. In this section
the stationary parameters vary along the branch of the
computer-assisted \cite[Theorem~82]{payoff}. Write
$S(r)=\mathcal S(r)$ and
\[
 v_*(r)=\big(p(r),\nu(r)/\sqrt{1+q(r)},\nu(r)/\sqrt{1+q(r)}\big).
\]

\begin{theorem}[Computer assisted]\label{persist:thm}
Under the inputs and arithmetic hypotheses of Theorem~\ref{in10:count},
together with \cite[Proposition~87 and the proofs of
Propositions~96--97]{payoff} at each correlation of the
neighborhood (computer assisted through \cite[Theorem~82]{payoff}),
there is an open interval $I\subset(-3/5,0)$ containing $r_0=-9/20$
on which the stationary pair uniquely maximizes the full tower
objective (up to null sets, in the realization of Section~\ref{in10:var} with
the polynomial basis in the independent coordinates), with value $S(r)$. For each fixed $r\in I$,
Corollary~\ref{cl10:support} holds with $S(r),v_*(r)$.
For every deterministic sequence of integers $k_n$ with $k_n/n\to p(r)$ and
every $\epsilon>0$, with probability tending to one the number
of equilibria with common support size $k_n$ lies between
$\exp(n(S(r)-\epsilon))$ and $\exp(n(S(r)+\epsilon))$.

The functions $a_n$ converge to $S$ uniformly on compact subintervals
of $I$. For every prescribed deterministic sequence $r_n\to r\in I$,
$L_n(r_n)\to S(r)$ almost surely. Throughout $I$ the limiting rate
satisfies $.05<S'<.31$ and $S''<-.036$, and the selected support
share satisfies $p'<-.003$.
\end{theorem}

\begin{proof}
Restrict first to a small closed neighborhood of $r_0$ in $(-3/5,0)$.
The stationary coordinates are continuous there, with $S>.091$,
$0<p<1/2$, nonsingular input covariance and positive ray precisions.
The last two properties hold with uniform lower bounds after reducing
the neighborhood. Realize the two input fields by a continuous linear
transformation of two independent standard normals. The conditional
label probabilities, ray densities and conditional moments vary
continuously with the parameter and fields. Given the label, the free
amplitude is stochastically bounded by $C(1+|Z|+|N|)$ with $Z$ the
standardized fields and $N$ a fresh standard normal. Indeed a normal
of location $t$ and unit variance conditioned to be positive is
dominated by $t_++|N|$. This gives a uniform exponential moment of
a positive multiple of the squared amplitude, also for the centered
variables by Jensen's inequality.

\paragraph{The lower comparison.}
Use the two-copy test of \cite[Proposition~86 and Section~39]{payoff}.
On each side let $\Pi_r$ be the joint law of the fields and two
conditionally independent sites, and let $\Gamma_i$ preserve its two
field-site marginals. Write $X,Y$ for the strategy and score centered
at their conditional means, with $\mathbb E X^2=1$. Set
\[
 D=(X,Y-r\chi X)^\top,\quad
 a_i=\mathbb E_{\Gamma_i} D^1(D^2)^\top,\quad
 u_i=(a_i)_{11},\quad
 \mathcal I_i=D_{\rm KL}(\Gamma_i\Vert\Pi_r).
\]
Here superscripts distinguish copies. Stack the two matrices as
$\mathbf a$. Denote the two-copy gain by $\mathcal G_r(\mathbf a)$.
Suppose there were $r_l\to r_0$ and couplings with $|u_i|<1$,
$\mathbf a\ne0$ and
\[
                 \mathcal I_1+\mathcal I_2-\mathcal G_{r_l}(\mathbf a)\le0 .
\]

First we exclude a boundary limit. Nonnegativity of the strategies
gives $u_i\ge-q(r_l)$, bounded away from $-1$ since $q(r_0)<1$.
After taking a subsequence, if $u_i\to1$, the raw strategies on side $i$ differ by $o(1)$
in $L^2$. On the opposite side $j$ the scores also differ by $o(1)$
in $L^2$. To check uniformity of this last assertion, use the
entropy identity in the proof of \cite[Proposition~87]{payoff}.
In its notation the cost is $S-\sum_i\mathfrak b_i$ plus nonnegative
terms, where $\mathfrak b_i$ is the entropy of the second label given
the fields and the first site. Since $\mathfrak b_i\le\log 2$,
all those terms are bounded. In particular the positive definite
quadratic form in $(d_1,d_2)$ and the squares of $b_i-r c_j$
bound $d_i,b_i$ uniformly, using $|c_j|\le\|Y\|_2$.
The conditional normal divergence $\mathfrak k_j$ bounds
$\mathbb E Z_j^2$ by testing with $Z_j^2/4$.
The second-moment identity for $Z_j$, together with the remaining
nonnegative square terms, now bounds
\[
        \mathbb E\left[(Y^2-u_iY^1)^2/(1-u_i^2)\right]
\]
on side $j$. This proves the score assertion because the conditional
means are common to the copies.

A label disagreement on either side then requires a large difference
of the indicated coordinates or a small positive amplitude on the
corresponding ray. The latter probability tends to zero as the
tolerance decreases, uniformly along the tail of the sequence, by
weak convergence of the one-site laws. The positive free amplitude
$x+\nu-y$ has no atom at zero, although $x$ and $\nu-y$
separately do.
Thus both $\mathfrak b_i$ tend to zero by the binary entropy bound on
the disagreement indicators. This contradicts $S>.091$.

Pass to a subsequence with interior limiting overlaps along which the
couplings, as probability measures on
$\mathbb R^2\times(\{0,1\}\times[0,\infty))^2$, converge weakly. Tightness
holds since the field-site marginals converge weakly as $r_l\to r_0$.
The integrands $D^1(D^2)^\top$ are continuous in the parameter, fields
and sites and are dominated by $C(|D^1|^2+|D^2|^2)$, which is uniformly
integrable by the exponential moment above. The limiting marginals are
the specified ones at $r_0$, all cross moments converge, and the gain
is continuous at these interior overlaps. Relative entropy is jointly
lower semicontinuous by its bounded continuous test formula. The
strict comparison at $r_0$ for every such coupling, established in the
proof of Theorem~\ref{cert:count}, therefore forces $\mathbf a\to0$.

For clarity, the test near zero in \cite[Section~39.2]{payoff}
has a common radius here. Let $\Sigma_r$ be block diagonal with
two copies of $\mathbb E[(\mathbb E_Z DD^\top)^{\otimes2}]$,
where the inner expectation conditions on the fields,
and let $Q_{1,r}$ be the quadratic part of the gain.
The signed stability test there gives
$\Sigma_{r_0}^{-1}-Q_{1,r_0}''\succ0$.
Both matrices vary continuously in $r$, as moments of the ray law and
a rational function of $r$ and such moments, without poles for $|r|<1$
\cite[(116) and Section~39.2]{payoff}. Tilting the product reference by
$\Sigma_r^{-1}\mathbf a$ gives
\[
 \mathcal I_1+\mathcal I_2-\mathcal G_r(\mathbf a)
 \ \ge\ \tfrac12\mathbf a^\top
   (\Sigma_r^{-1}-Q_{1,r}'')\mathbf a-O(|\mathbf a|^3).
\]
The remainder is uniform by the exponential moment above for the
product tilt and the smooth gain formula near zero.
In detail, write $\Lambda_r(\mathbf t)=\sum_i\log\mathbb E_{\Pi_r}
\exp\big(\langle \mathbf t_i,D^1(D^2)^\top\rangle\big)$. Since
$|D^1(D^2)^\top|\le(|D^1|^2+|D^2|^2)/2$ and
$\sup_r\mathbb E e^{\kappa|D|^2}<\infty$ for some $\kappa>0$ on the
neighborhood, $\Lambda_r$ is analytic on $|\mathbf t|<\kappa$, with
$\Lambda_r(0)=0$, $\nabla\Lambda_r(0)=0$ by conditional centering,
$\nabla^2\Lambda_r(0)=\Sigma_r$ and third derivatives bounded uniformly
in $r$ on $|\mathbf t|\le\kappa/2$. Relative entropy dominates
$\langle\mathbf t,\mathbf a\rangle-\Lambda_r(\mathbf t)$; with
$\mathbf t=\Sigma_r^{-1}\mathbf a$ this gives
$\mathcal I_1+\mathcal I_2\ge\tfrac12\mathbf a^\top\Sigma_r^{-1}\mathbf a
-C_1|\mathbf a|^3$ for $|\mathbf a|\le a_0$. The gain is real-analytic in $\mathbf a$ near zero: apart from the terms
$-\log s_i$, $s_i=(1-u_i^2)^{1/2}$, it is rational in $\mathbf a$, $s_1,s_2$
and finitely many marginal moments, which are continuous in $r$
\cite[Section~39.2]{payoff}, and its constant and linear terms vanish.
Hence $|\mathcal G_r(\mathbf a)-\tfrac12\mathbf a^\top Q_{1,r}''\mathbf a|
\le C_2|\mathbf a|^3$ for $|\mathbf a|\le a_0$, uniformly in $r$. If
$c$ is the least eigenvalue of $\Sigma_{r_0}^{-1}-Q_{1,r_0}''$, the
least eigenvalue at $r$ exceeds $c/2$ nearby, and the difference is at
least $\tfrac c4|\mathbf a|^2-(C_1+C_2)|\mathbf a|^3>0$ whenever
$0<|\mathbf a|<\min\{a_0,c/(4C_1+4C_2)\}$.
This contradicts
the proposed sequence. The lower transfer of
\cite[Propositions~85--86]{payoff} thus applies at each fixed
nearby correlation, including every indicated sequence of support sizes.

\paragraph{Compactness for the upper comparison.}
Use a common tower of independent Gaussian pairs and a fixed
polynomial basis in these independent coordinates. Keep $C_{i,1}$
fixed and set $C_{i,2}(r)=rC_{i,1}+\sqrt{1-r^2}\,U_{i,2}$,
with $U_{i,2}$ the independent second channel.
Then $T_{ij}(r)$ is continuous in operator norm. We claim that
along $r_l\to r_0$ any sequence of full competitors with
$F_{r_l}\ge S(r_l)$ has a subsequence whose unit raw laws and ties
converge weakly and in $\mathbb R^2$, respectively, to those of
the stationary pair at $r_0$.
Here a competitor is recorded, in the unit raw normalization, by its
two ties and the two joint laws of $(\omega,J,v)$ on
$\Omega_i\times\{0,1\}\times[0,\infty)$, where $\Omega_i=\mathbb R^{\mathbb N}$
carries the product Gaussian law of $(Z_{i,1,k},U_{i,2,k})_{k\ge1}$,
the same for every $r$. Convergence means weak convergence of these
laws and of the ties. Since the $\omega$-marginal is fixed,
$\mathbb E[f(\omega)\phi(J,v)]$ converges for bounded measurable $f$
and bounded continuous $\phi$. Only projected quantities enter below.
The unprojected crossing $\mathbb E[m_iT_{ij}m_j]$ need not converge.

Here are the details of compactness with this varying parameter.
Use the prefix objectives $F_K$, residual lengths $s_i^K$ and
normalized residual scores $W_i^K$ of
\cite[Proposition~96]{payoff}. The estimates
$F_K\ge F_{r_l}>.091$ and the final entropy bound in its proof
keep $P$ in a compact interior interval and bound
$\mathbb E(W_i^K)^2$ uniformly in $K,l$. At $K=0$ this bounds the
raw scores, hence the ties and the free-coordinate second moments.
Extract a weak limit, allowing loss of strategy second moment.
Pairings of raw strategies and scores with every fixed tower
$L^2$ function pass to the limit by bounded continuous approximation
and Cauchy--Schwarz, using the common field marginal. The same holds
for strongly convergent $L^2$ tests. Thus the tower mean equation
passes to the limit by operator norm continuity.

Every fixed prefix length remains positive. Its collapse would force
a raw strategy to equal a unit polynomial vanishing on the inactive
mass. Each prefix objective is upper semicontinuous in this passage.
Indeed the finite projection coefficients converge by the pairing
argument, mixed raw products reduce to tie times strategy, and the
squared score cost has the correct sign by lower semicontinuity.
For conditional entropy use relative entropy to a ray density
proportional to $\exp(-a v^2)$ and then send $a\downarrow0$ using
the bounded second moments. The conditioning fields are the same
independent prefix for every $r_l$. Thus every limiting $F_K$ is
at least $S(r_0)$, in particular the raw laws have densities at
$K=0$.

If a full residual length vanished at the limit, the corresponding
raw strategy would be a function of its fields by the unit moment
bound. The opposite raw score would likewise be a function of its
fields since the unnormalized score residual has norm at most a
constant times the vanishing prefix length. Both labels would then
be determined by their respective fields, since the free amplitudes
are positive almost surely. Their conditional binary entropies at
prefix $K$ would tend to zero, contradicting the bound of $F_K$ by
their sum. With both lengths positive, passage to the full objective
as in \cite[Section~43.3]{payoff} gives a feasible pair of value at
least $S(r_0)$. Theorem~\ref{in10:global} identifies it, proving
the claim.

\paragraph{Strictness on the varying stationary axes.}
The stationary axes can be taken continuous in $L^2$ in $r$ on the
same spaces. Indeed, at $t=1$ in \eqref{path10:bound} keep the
matrix $W$ fixed at $r_0$. The derivative moments vary continuously
by the ray bounds. Hence $\mathcal D_{e(r)}(W)\preceq .975W$ nearby.
The finite Gaussian smoothing iterates of Proposition~\ref{path10:exist}
are continuous in $r$ and the geometric error bound is uniform.
This also realizes the stationary competitors of value $S(r)$.
For the subsequence in the claim, the terminal displacement
$x=(X_+,X_-)$ computed at $r_l$ now tends to zero. Indeed the axes
and their Gaussian images converge strongly in $L^2$, the limiting
projected lengths are positive, and the mixed raw product again
reduces to tie times strategy.

Use the fixed rational multiplier matrices of Section~\ref{du9:sec}
at these varying parameters. For small $|x|$ the deficit coefficient
$\ell_i-L^2/2$ stays negative, so \eqref{du9:trial} applies.
Its quadratic upper bound is
\[
 F_r-S(r)\le -\rho_r^2+
       \tfrac12\sum_i\mathbb E\mathbb E_{\pi_r}T_i^2+O(|x|^3),
\]
where $\rho_r$ is defined by \eqref{du9:metric} at $r$.
For uniformity, $\mathcal W_i$ is conditionally centered and bounded
in the ray coupling by $C|x|(1+|Z|+|N|)^2$, now with four independent
field coordinates. Its difference from $T_i$ has the same bound
with $|x|^2$ in place of $|x|$. Apply $\log t\le t-1$ and the
exponential Taylor remainder to obtain the stated uniform error.
The quadratic coefficients are continuous by the same domination.
At $r_0$ the quadratic part is at most $-.14\rho_{r_0}^2$ with
$\rho_{r_0}^2\ge |x|^2/2$ by Theorem~\ref{du9:ball} and its proof.
Thus this quadratic part is at most $-.07|x|^2$ at $r_0$.
Continuity preserves the bound $-.035|x|^2$ on a neighborhood.
The uniform cubic remainder is absorbed by half of that margin for
sufficiently small $|x|$. At zero displacement the equality
argument of that theorem still applies. The two projected
divergences and stored deficits vanish, and appending the original
axes gives equality of the full laws with the stationary pair.

If uniqueness or maximality failed arbitrarily close to $r_0$,
we could take the sequence in the compactness claim with every pair
different from the stationary one at its own parameter. The local
comparison just proved rules this out.

\paragraph{Passage to the count.}
Intersect the two neighborhoods. For each fixed $r$ there,
\cite[Theorem~95 and Proposition~96]{payoff} give the upper
tail and the closed-set gap exactly as in
Corollary~\ref{cl10:support}. The prescribed-size lower bound
gives the opposite tail. Boundedness yields $a_n(r)\to S(r)$.
Equicontinuity from \cite[Theorems~1.1--1.2]{concentration} gives
uniform convergence on compact subintervals by a finite net. The
summable deviations there give the almost sure conclusion for each
prescribed sequence. The derivative signs follow from
\cite[Theorem~82]{payoff}.
\end{proof}

The proof gives no numerical lower bound on the length of $I$.
No finite computation is repeated at correlations other than $r_0$:
the certified constants of Theorem~\ref{du9:ball} and the comparisons of
Sections~\ref{lbd:sec}--\ref{it10:sec} enter only at $r_0$, and the
derivative bounds come from \cite[Theorem~82]{payoff}.
It separates an effective statement at $-9/20$ from an existence
statement about nearby correlations. Extending identification to
the full stationary branch would require global comparisons
away from this neighborhood. Whether the mean logarithm per action converges at every
correlation remains open.
\groupmark{V \quad Records and status}
\section*{Certificate index}
\phantomsection\addcontentsline{toc}{section}{Certificate index}
The file \path{results/ledger.txt} orders rows by cell $d$, corner
$k$ and sign $s$. Corners $0,1,2,3$ are $--,-+,+-,++$ in the
order of the sides in \eqref{cor10:end}. The sign $s\in\{-1,1\}$
selects the linear endpoint on the cell. The last three columns
are $\underline m$, $E$ and $\underline m-E$ in the units of $F$.
Each of the eight rows below summarizes $16$ cells and $128$
integer tests. The last column is the minimum of the ratios
computed separately for each test.

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Cells & Max. $10^6 E$ below & Min. $10^6(\underline m-E)$ above
& Min. $\underline m/E$ above\\
\midrule
$0$--$15$ & $210$ & $414$ & $2.97$\\
$16$--$31$ & $122$ & $395$ & $5.44$\\
$32$--$47$ & $80$ & $208$ & $4.61$\\
$48$--$63$ & $55$ & $194$ & $4.66$\\
$64$--$79$ & $38$ & $169$ & $7.55$\\
$80$--$95$ & $24$ & $71$ & $5.69$\\
$96$--$111$ & $14$ & $17$ & $3.51$\\
$112$--$127$ & $6$ & $5.17$ & $3.02$\\
\bottomrule
\end{tabular}
\end{center}
The strict boundary margin is needed only in the first-contact
argument. It is unrelated to the decimal width of the enclosure
of $S$. The independent check uses a common rational threshold
of $5\cdot10^{-6}$.

For a short boundary check run \texttt{bash replay.sh barrier}.
For the full calculation run \texttt{bash replay.sh full}.
The latter rebuilds the Gaussian moment tables and regenerates
the lower-bound integrals and maximization checks from the supplied source files. The file \path{README.md}
of the package gives the numerical environment and the witness
regeneration command.
\section{How this work was carried out}\label{sec:howdone}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, \mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the AI systems were used to derive and check the proofs, to write the programs, to run the computations and to draft the text. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, \mbox{Claude Fable~5.2}, which checked the arguments separately and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} All statement numbers of \cite{payoff} below are those of its version~1.2. \emph{Proved in the text without computer assistance:} Lemma~\ref{d7:enclosure}, an error bound for a routine under the arithmetic model of Section~\ref{cert:real}; Lemmas~\ref{fi8:info} and~\ref{fi8:tree}, which use the observation inequality of \cite[Section~43.5]{payoff}; Proposition~\ref{g10:prop}; Lemma~\ref{sos10:test}. \emph{Computer assisted in this text:} Proposition~\ref{cert:rule} (\texttt{strip.cpp}; \texttt{strip.log}); Proposition~\ref{cert:value} (\texttt{value.cpp}; \texttt{value.log}); Theorem~\ref{cert:thm} (\texttt{integrate.cpp}, \texttt{maximize.py}, \texttt{budget.py}, checked by \texttt{stress.py}; \texttt{integrals.csv}, \texttt{vertices.csv}, \texttt{budget.csv}); Proposition~\ref{path10:exist} (\texttt{path.py}; \texttt{path.log}); Lemma~\ref{fi8:bound} (\texttt{scalar/check.py}, \texttt{finite/certify.cpp}; \texttt{scalar.log}, \texttt{finite.log}); Lemma~\ref{loc10:ellipsoid} and Proposition~\ref{loc10:entry} (\texttt{reduced.cpp}, \texttt{project.cpp}, \texttt{metric.py}; \texttt{run.log}, \texttt{transfer.log}); Theorem~\ref{du9:ball} (\texttt{gen.py}, \texttt{matrices.py}, \texttt{tower.cpp}; \texttt{dual.log}); the two endpoint inclusions of Section~\ref{ell10:sec} (\texttt{ends.py} with \texttt{knots.npy}; \texttt{ends.log}); Lemma~\ref{g10:scalar} (\texttt{ray.cpp}; \texttt{ray.log}); Proposition~\ref{g10:four} and Lemma~\ref{cor10:four}, through the scalar bounds of Lemma~\ref{g10:scalar}; the moment table of Section~\ref{mom10:tab} (\texttt{table.cpp}; \texttt{cert.log}, \texttt{table.txt}, \texttt{sixth.txt}); Proposition~\ref{it10:boundary} (\texttt{tube.py}, \texttt{certify.py}, \texttt{verify.py}, \texttt{independent.py} with \texttt{proof.npz}; \texttt{ledger.txt}, \texttt{barrier.log}). Except Lemma~\ref{g10:scalar}, these rest on the root enclosure of the computer-assisted \cite[Theorem~82]{payoff}, directly or through the bound on $S$ of Proposition~\ref{cert:value}. Proposition~\ref{path10:exist}, Proposition~\ref{loc10:entry}, Theorem~\ref{du9:ball}, the endpoint inclusions, the moment table and Proposition~\ref{it10:boundary} also use the covariance enclosures made in the proof of the computer-assisted \cite[Proposition~84]{payoff}. \emph{Proved here given public statements of \cite{payoff}, several of them computer assisted:} Proposition~\ref{lbd:finite}, given Lemmas~105 and~106, Theorem~107, Propositions~108 and~109 and Section~50.1 there (Lemma~106, Theorem~107, Proposition~109 and Section~50.1 are computer assisted), with the grid coverage checked in exact rational arithmetic (\texttt{gridcheck.py}; \texttt{gridcheck.log}); Theorem~\ref{cert:count}, given Theorem~\ref{cert:thm}, Propositions~\ref{lbd:finite}, \ref{cert:rule} and~\ref{cert:value} and Propositions~85 and~86 there (Proposition~85 rests on the computer-assisted Theorem~82); Corollary~\ref{cert:band}, given Theorem~\ref{cert:count} and Theorem~18 and Corollary~20 there (both proved there without computer assistance); Theorem~\ref{in10:global}, given the computer-assisted results of Sections~\ref{path10:sec}--\ref{it10:sec}, the computer-assisted Proposition~110 there, the observation inequality of Section~43.5 there and Proposition~97 there; Corollary~\ref{cl10:support}, given Theorems~\ref{in10:global} and~\ref{cert:count} and Theorem~95 and Proposition~96 there (both proved there without computer assistance); Theorem~\ref{in10:count}, given Theorems~\ref{cert:count} and~\ref{in10:global}, Corollaries~\ref{cert:band} and~\ref{cl10:support}, Proposition~\ref{cert:value} and Theorems~18 and~95 and Corollary~20 there; Theorem~\ref{persist:thm}, given Theorems~\ref{in10:count}, \ref{in10:global}, \ref{cert:count} and~\ref{du9:ball} at $r_0$ only, Theorem~82, Propositions~85, 86, 87, 96 and~97, Sections~39.2 and~43.3 and Theorems~18 and~95 of \cite{payoff}, and Theorems~1.1 and~1.2 of \cite{concentration} (proved there without computer assistance); Theorem~\ref{persist:thm} gives no numerical length of its interval. Every statement above marked computer assisted in its title rests on a finite computation, here or in \cite{payoff}.

\textbf{Limits:} The payoffs are Gaussian, with one correlation within each cell and independence across cells. The typical rate is identified at the single correlation $r_0=-9/20$, along every deterministic sequence $r_n\to r_0$, and at each correlation of an open interval about $r_0$ whose length the proof does not give; the support-size statements along moving sequences are proved only for $r_n\to r_0$, and the support share at $r_0$ converges in probability, not almost surely. Elsewhere on the stationary branch of \cite{payoff} the identification is open, except on a neighborhood of $r=0$, where \cite[Theorem~3]{payoff} identifies the typical rate under its hypothesis (H), which consists of computer-assisted results of \cite{gaussian}. The value $S$ is known only through the enclosure $(.1981269210,.1981269238)$; the agreement with the replica-symmetric prediction of \cite{berg} rests on a floating-point evaluation and is not part of any proof. The almost sure statements hold for each prescribed sequence; no simultaneous event over all sequences is claimed. The computer-assisted steps are interval computations, rational and integer arithmetic and error bounds proved in the text; they are not formal proofs, and they hold under the arithmetic assumptions stated with them: IEEE-754 binary64 arithmetic with rounding to nearest, gradual underflow, correctly rounded elementary operations and square roots, no contraction or reassociation in the C++ programs, and enabled assertions (Sections~\ref{cert:real} and~\ref{fi8:sec}); for the moment table of Section~\ref{mom10:tab}, in addition, round-to-nearest arithmetic with at least 64 significand bits (a \texttt{long double} of that size, which some compilers and processors do not provide); and, for the boundary test of Section~\ref{it10:sec}, binary64 dot products formed by products and sums or by fused multiply-adds. The last permission and the exclusion of contraction concern different programs and do not conflict. The inputs taken from \cite{payoff} rest on its own certificates (GNU MPFR interval arithmetic and binary64 arithmetic). The saved records were produced on 64-bit Linux with GCC. A rerun on a second platform (Windows 11, Microsoft Visual C++ 2022 with strict floating point, Python 3.11) reproduced every record it could produce, except the allowance column of \texttt{ledger.txt}, which differed in its last digits (relative size at most $2.2\cdot10^{-15}$) while every certified margin agreed; two programs were not rerun there, \texttt{integrate.cpp} (it needs GMP) and \texttt{table.cpp} (it needs the 64-bit \texttt{long double}, and refuses to compile without it), and their outputs were only compared with independent floating-point quadrature at sample entries. Independent programs recomputed $S$ and $p$, the lower test $W$ at 18 pairs in exact rational arithmetic (including the five largest values) and sphere tests of Section~\ref{sos10:sec} without any rounding (72 tests in nine cells, including the smallest margin, by one program, and 17 tests by another); all agreed with the records. Both integer checks of Proposition~\ref{it10:boundary} use the same polynomial tensor, formed by \texttt{tube.py}; that program is therefore not checked by a second implementation, apart from a floating-point comparison at sample points. The proofs have not been checked by a proof assistant.

{\sloppy\textbf{Programs and saved outputs:} The programs and their saved outputs are at \url{\repourl}, in the folders \texttt{code} and \texttt{results}; the file \texttt{README.md} there gives the command for each program, the environment and the run times, and \texttt{replay.sh} runs them by target. The Certificate index above lists the records of the boundary test.\par}
\clearpage
\begingroup
\small
\phantomsection

\endgroup

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\setlength{\itemsep}{4pt}
\bibitem{payoff} T. Atashbar (2026). \emph{Payoff Correlation and the Typical Number of Nash Equilibria}. Version 1.4, 18 December. Preprint, not yet peer reviewed. \doi{10.5281/zenodo.25363143} (all versions); version 1.2, whose statement numbers are cited here: \doi{10.5281/zenodo.25366701}.
\bibitem{concentration} T. Atashbar (2026). \emph{Concentration of the Number of Nash Equilibria in Gaussian Bimatrix Games Across the Full Correlation Range}. Version 1.2, 18 December. Preprint, not yet peer reviewed. \doi{10.5281/zenodo.25365353} (all versions).
\bibitem{gaussian} T. Atashbar (2026). \emph{The Typical Number of Nash Equilibria in Gaussian Bimatrix Games}. Version 1.5, 18 December. Preprint, not yet peer reviewed. \doi{10.5281/zenodo.25341317} (all versions).
\bibitem{univ} T. Atashbar (2026). \emph{Finite-Variance Universality for the Typical Number of Nash Equilibria}. Version 1.3, 18 December. Preprint, not yet peer reviewed. \doi{10.5281/zenodo.25362771} (all versions).
\bibitem{dimension} T. Atashbar (2026). \emph{The Dimension Limit for the Number of Nash Equilibria in Gaussian Bimatrix Games}. Version 1.0, 18 December. Preprint, not yet peer reviewed. \doi{10.5281/zenodo.25400153} (all versions); version 1.0: \doi{10.5281/zenodo.25400154}.
\bibitem{berg} J. Berg (2000). Statistical mechanics of random two-player games. \emph{Physical Review E} 61, 2327--2339. \doi{10.1103/PhysRevE.61.2327}. \arxiv{cond-mat/9910357}.
\bibitem{be} J. Berg and A. Engel (1998). Matrix games, mixed strategies, and statistical mechanics. \emph{Physical Review Letters} 81, 4999--5002. \doi{10.1103/PhysRevLett.81.4999}. \arxiv{cond-mat/9809265}.
\bibitem{bw} J. Berg and M. Weigt (1999). Entropy and typical properties of Nash equilibria in two-player games. \emph{Europhysics Letters} 48, 129--135. \doi{10.1209/epl/i1999-00456-2}. \arxiv{cond-mat/9905076}.
\bibitem{mb} A. McLennan and J. Berg (2005). Asymptotic expected number of Nash equilibria of two-player normal form games. \emph{Games and Economic Behavior} 51, 264--295. \doi{10.1016/j.geb.2004.10.008}.
\bibitem{nash} J. F. Nash, Jr. (1950). Equilibrium points in $n$-person games. \emph{Proceedings of the National Academy of Sciences} 36, 48--49. \doi{10.1073/pnas.36.1.48}.
\bibitem{pre7} A. Pr\'ekopa (1973). \href{https://acta.bibl.u-szeged.hu/14411/}{On logarithmic concave measures and functions}. \emph{Acta Scientiarum Mathematicarum (Szeged)} 34, 335--343.
\bibitem{rs} Y. Rinott and M. Scarsini (2000). On the number of pure strategy Nash equilibria in random games. \emph{Games and Economic Behavior} 33, 274--293. \doi{10.1006/game.1999.0775}.
\end{thebibliography}
\end{document}